\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,hyperref}
\usepackage{pgfplots}\pgfplotsset{compat=1.18}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\title[$q$-Catalan coefficients are eventually unimodal]{The Carlitz--Riordan $q$-Catalan coefficients are eventually unimodal}
\author{Vamshi Jandhyala}
\begin{document}
\begin{abstract}
Let $b_n(j)$ be the number of Dyck paths of semilength $n$ with area $j$, equivalently the number of partitions
with $\binom n2-j$ cells fitting inside the staircase $(n-1,n-2,\dots,1)$. Winston and Kleitman (1983) and Stanton
(1990) conjectured that $j\mapsto b_n(j)$ is unimodal for every $n$. We prove this for all sufficiently large $n$.
The proof splits the area range into six pieces and controls an area-tilted law in each: by double counting,
a fixed-tilt saddle point, Airy asymptotics of a tilted Jacobi operator, a local limit theorem with derivatives
in the bulk, a product Bernoulli law combined with Hadamard's three-lines theorem at large area, and an injection
of Livingstone--Wagner type beyond half the maximal area. The proofs give no effective bound on the threshold; the conjecture remains
open for $400<n<n_0$. The elementary steps, including the uniform bound on the characteristic function of the
area, are formalised in Lean.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

A Dyck path of semilength $n$ is a lattice path from $(0,0)$ to $(2n,0)$ with steps $(1,1)$ and $(1,-1)$ that
never goes below the horizontal axis. Its \emph{area} is the number of whole unit squares (rotated by $45^\circ$)
between the path and the axis; it takes every value from $0$ to $N:=\binom n2$. Write $b_n(j)$ for the number of
Dyck paths of semilength $n$ with area $j$, and
\[
  B_n(q)=\sum_{j=0}^{N} b_n(j)\,q^j ,\qquad \sum_{n\ge0}B_n(q)z^n=\frac{1}{1-z\sum_{n\ge0}B_n(q)(qz)^n},
\]
the $q$-Catalan polynomials of Carlitz and Riordan \cite{CarlitzRiordan1964}. Complementing a path inside the
triangle above it shows that $a_n(k):=b_n(N-k)$ counts the partitions of $k$ whose Young diagram fits inside the
staircase $(n-1,n-2,\dots,1)$; equivalently $a_n$ is the rank sequence of the lattice of order ideals below the
staircase in Young's lattice.

For $n=4$ there are $C_4=14$ Dyck paths and $(b_4(0),\dots,b_4(6))=(1,3,3,3,2,1,1)$: one path of area $0$
(the zigzag $UDUDUDUD$), three of area $1$, and one of the maximal area $6$ ($UUUUDDDD$). For $n=100$ the
sequence already has $4951$ terms; Figure~\ref{fig:row} shows it.

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{axis}[width=12.5cm,height=5.2cm,xmin=0,xmax=4950,ymin=0,ymax=1.42,xlabel={area $j$},
  ylabel={$b_{100}(j)/\max b_{100}$},xtick={0,656,2475,4950},xticklabels={$0$,$656$,$N/2$,$N$},
  ytick={0,1},tick label style={font=\small},label style={font=\small}]
\addplot[very thick,black,mark=none] table[x=j,y=y,row sep=\\]{
j y\\
0 5.83229e-55\\
10 9.83287e-42\\
20 5.39055e-34\\
30 1.77145e-28\\
40 2.72932e-24\\
50 5.42704e-21\\
60 2.50926e-18\\
70 3.92528e-16\\
80 2.67736e-14\\
90 9.52508e-13\\
100 2.01452e-11\\
110 2.79377e-10\\
120 2.73859e-09\\
130 2.01184e-08\\
140 1.1601e-07\\
150 5.44958e-07\\
160 2.14916e-06\\
170 7.29339e-06\\
180 2.17372e-05\\
190 5.78729e-05\\
200 0.000139619\\
210 0.000308921\\
220 0.000633352\\
230 0.0012138\\
240 0.00219092\\
250 0.00374902\\
260 0.00611609\\
270 0.00955947\\
280 0.014377\\
290 0.0208844\\
300 0.0293996\\
310 0.0402257\\
320 0.0536342\\
330 0.0698498\\
340 0.089037\\
350 0.111291\\
360 0.136633\\
370 0.165005\\
380 0.196278\\
390 0.23025\\
400 0.266658\\
410 0.305188\\
420 0.34548\\
430 0.387148\\
440 0.429785\\
450 0.472973\\
460 0.516299\\
470 0.559359\\
480 0.601765\\
490 0.643155\\
500 0.683196\\
510 0.721587\\
520 0.758061\\
530 0.79239\\
540 0.82438\\
550 0.853874\\
560 0.880752\\
570 0.904925\\
580 0.926336\\
590 0.944958\\
600 0.96079\\
610 0.973855\\
620 0.984197\\
630 0.991878\\
640 0.996978\\
650 0.999587\\
660 0.99981\\
670 0.997757\\
680 0.993549\\
690 0.987309\\
700 0.979165\\
710 0.969247\\
720 0.957685\\
730 0.94461\\
740 0.93015\\
750 0.914431\\
760 0.897578\\
770 0.879712\\
780 0.860948\\
790 0.841398\\
800 0.821171\\
810 0.800369\\
820 0.77909\\
830 0.757427\\
840 0.735467\\
850 0.713294\\
860 0.690984\\
870 0.66861\\
880 0.64624\\
890 0.623936\\
900 0.601757\\
910 0.579755\\
920 0.55798\\
930 0.536476\\
940 0.515284\\
950 0.494439\\
960 0.473976\\
970 0.453923\\
980 0.434305\\
990 0.415145\\
1000 0.396461\\
1010 0.37827\\
1020 0.360586\\
1030 0.343418\\
1040 0.326776\\
1050 0.310665\\
1060 0.295088\\
1070 0.280048\\
1080 0.265545\\
1090 0.251576\\
1100 0.238139\\
1110 0.225227\\
1120 0.212837\\
1130 0.200959\\
1140 0.189585\\
1150 0.178707\\
1160 0.168314\\
1170 0.158395\\
1180 0.148939\\
1190 0.139932\\
1200 0.131364\\
1210 0.123221\\
1220 0.115489\\
1230 0.108155\\
1240 0.101206\\
1250 0.094628\\
1260 0.088407\\
1270 0.0825294\\
1280 0.0769816\\
1290 0.07175\\
1300 0.0668213\\
1310 0.0621823\\
1320 0.0578199\\
1330 0.0537215\\
1340 0.0498746\\
1350 0.046267\\
1360 0.042887\\
1370 0.039723\\
1380 0.0367639\\
1390 0.0339988\\
1400 0.0314174\\
1410 0.0290095\\
1420 0.0267654\\
1430 0.0246759\\
1440 0.022732\\
1450 0.0209251\\
1460 0.019247\\
1470 0.0176898\\
1480 0.0162462\\
1490 0.0149089\\
1500 0.0136711\\
1510 0.0125265\\
1520 0.011469\\
1530 0.0104926\\
1540 0.00959201\\
1550 0.008762\\
1560 0.00799767\\
1570 0.00729441\\
1580 0.0066479\\
1590 0.00605404\\
1600 0.005509\\
1610 0.00500918\\
1620 0.00455122\\
1630 0.00413195\\
1640 0.00374842\\
1650 0.00339789\\
1660 0.00307776\\
1670 0.00278565\\
1680 0.00251933\\
1690 0.00227671\\
1700 0.00205588\\
1710 0.00185503\\
1720 0.00167252\\
1730 0.00150679\\
1740 0.00135644\\
1750 0.00122015\\
1760 0.0010967\\
1770 0.00098498\\
1780 0.000883954\\
1790 0.000792673\\
1800 0.000710267\\
1810 0.000635932\\
1820 0.000568933\\
1830 0.000508596\\
1840 0.000454303\\
1850 0.000405489\\
1860 0.000361636\\
1870 0.000322273\\
1880 0.00028697\\
1890 0.000255332\\
1900 0.000227004\\
1910 0.00020166\\
1920 0.000179004\\
1930 0.000158767\\
1940 0.000140707\\
1950 0.000124602\\
1960 0.000110253\\
1970 9.7479e-05\\
1980 8.61161e-05\\
1990 7.6017e-05\\
2000 6.70485e-05\\
2010 5.90907e-05\\
2020 5.20356e-05\\
2030 4.5786e-05\\
2040 4.02545e-05\\
2050 3.53627e-05\\
2060 3.10403e-05\\
2070 2.7224e-05\\
2080 2.38576e-05\\
2090 2.08904e-05\\
2100 1.82774e-05\\
2110 1.59781e-05\\
2120 1.39566e-05\\
2130 1.21809e-05\\
2140 1.06223e-05\\
2150 9.25556e-06\\
2160 8.05798e-06\\
2170 7.00955e-06\\
2180 6.09246e-06\\
2190 5.29096e-06\\
2200 4.59106e-06\\
2210 3.98042e-06\\
2220 3.4481e-06\\
2230 2.98446e-06\\
2240 2.58099e-06\\
2250 2.23018e-06\\
2260 1.92542e-06\\
2270 1.66089e-06\\
2280 1.43149e-06\\
2290 1.23272e-06\\
2300 1.06064e-06\\
2310 9.11797e-07\\
2320 7.83169e-07\\
2330 6.72106e-07\\
2340 5.76294e-07\\
2350 4.93712e-07\\
2360 4.22596e-07\\
2370 3.61408e-07\\
2380 3.08808e-07\\
2390 2.63633e-07\\
2400 2.24868e-07\\
2410 1.91634e-07\\
2420 1.63167e-07\\
2430 1.38805e-07\\
2440 1.17976e-07\\
2450 1.00182e-07\\
2460 8.49961e-08\\
2470 7.20471e-08\\
2480 6.10158e-08\\
2490 5.16267e-08\\
2500 4.36427e-08\\
2510 3.68598e-08\\
2520 3.11027e-08\\
2530 2.62207e-08\\
2540 2.20846e-08\\
2550 1.85838e-08\\
2560 1.56234e-08\\
2570 1.31224e-08\\
2580 1.10115e-08\\
2590 9.23147e-09\\
2600 7.73192e-09\\
2610 6.46985e-09\\
2620 5.40866e-09\\
2630 4.51724e-09\\
2640 3.76913e-09\\
2650 3.14191e-09\\
2660 2.61655e-09\\
2670 2.17693e-09\\
2680 1.80942e-09\\
2690 1.50249e-09\\
2700 1.24641e-09\\
2710 1.03296e-09\\
2720 8.55225e-10\\
2730 7.07372e-10\\
2740 5.84499e-10\\
2750 4.82489e-10\\
2760 3.97885e-10\\
2770 3.27787e-10\\
2780 2.69766e-10\\
2790 2.21791e-10\\
2800 1.82162e-10\\
2810 1.49461e-10\\
2820 1.22505e-10\\
2830 1.00308e-10\\
2840 8.20472e-11\\
2850 6.70413e-11\\
2860 5.47227e-11\\
2870 4.46209e-11\\
2880 3.63455e-11\\
2890 2.95737e-11\\
2900 2.4038e-11\\
2910 1.95176e-11\\
2920 1.58303e-11\\
2930 1.28258e-11\\
2940 1.03803e-11\\
2950 8.39197e-12\\
2960 6.77707e-12\\
2970 5.46694e-12\\
2980 4.40521e-12\\
2990 3.54575e-12\\
3000 2.85079e-12\\
3010 2.28947e-12\\
3020 1.83661e-12\\
3030 1.47166e-12\\
3040 1.17789e-12\\
3050 9.41684e-13\\
3060 7.51981e-13\\
3070 5.99801e-13\\
3080 4.77863e-13\\
3090 3.8027e-13\\
3100 3.02254e-13\\
3110 2.3996e-13\\
3120 1.90279e-13\\
3130 1.50704e-13\\
3140 1.19217e-13\\
3150 9.41948e-14\\
3160 7.43343e-14\\
3170 5.85898e-14\\
3180 4.61235e-14\\
3190 3.62649e-14\\
3200 2.84781e-14\\
3210 2.23354e-14\\
3220 1.74957e-14\\
3230 1.36874e-14\\
3240 1.06945e-14\\
3250 8.34527e-15\\
3260 6.50375e-15\\
3270 5.06203e-15\\
3280 3.93478e-15\\
3290 3.05454e-15\\
3300 2.3681e-15\\
3310 1.83348e-15\\
3320 1.41766e-15\\
3330 1.09468e-15\\
3340 8.44134e-16\\
3350 6.50047e-16\\
3360 4.999e-16\\
3370 3.83903e-16\\
3380 2.94412e-16\\
3390 2.25467e-16\\
3400 1.72424e-16\\
3410 1.31673e-16\\
3420 1.00409e-16\\
3430 7.64587e-17\\
3440 5.81367e-17\\
3450 4.41408e-17\\
3460 3.3465e-17\\
3470 2.53337e-17\\
3480 1.91495e-17\\
3490 1.44532e-17\\
3500 1.08922e-17\\
3510 8.19598e-18\\
3520 6.15771e-18\\
3530 4.61917e-18\\
3540 3.45964e-18\\
3550 2.58711e-18\\
3560 1.93156e-18\\
3570 1.43982e-18\\
3580 1.07154e-18\\
3590 7.96161e-19\\
3600 5.90585e-19\\
3610 4.37367e-19\\
3620 3.23359e-19\\
3630 2.38668e-19\\
3640 1.75861e-19\\
3650 1.2936e-19\\
3660 9.49907e-20\\
3670 6.96316e-20\\
3680 5.0953e-20\\
3690 3.72189e-20\\
3700 2.71382e-20\\
3710 1.97522e-20\\
3720 1.43502e-20\\
3730 1.04065e-20\\
3740 7.53255e-21\\
3750 5.44211e-21\\
3760 3.92438e-21\\
3770 2.82453e-21\\
3780 2.029e-21\\
3790 1.4547e-21\\
3800 1.0409e-21\\
3810 7.43331e-22\\
3820 5.29765e-22\\
3830 3.76793e-22\\
3840 2.67443e-22\\
3850 1.89435e-22\\
3860 1.339e-22\\
3870 9.4445e-23\\
3880 6.64735e-23\\
3890 4.66851e-23\\
3900 3.27158e-23\\
3910 2.28757e-23\\
3920 1.59595e-23\\
3930 1.11091e-23\\
3940 7.71515e-24\\
3950 5.34567e-24\\
3960 3.69521e-24\\
3970 2.54827e-24\\
3980 1.7531e-24\\
3990 1.20312e-24\\
4000 8.23645e-25\\
4010 5.62453e-25\\
4020 3.83118e-25\\
4030 2.60295e-25\\
4040 1.76389e-25\\
4050 1.19215e-25\\
4060 8.03584e-26\\
4070 5.40203e-26\\
4080 3.62151e-26\\
4090 2.4211e-26\\
4100 1.61403e-26\\
4110 1.07291e-26\\
4120 7.11136e-27\\
4130 4.69959e-27\\
4140 3.09646e-27\\
4150 2.03399e-27\\
4160 1.33196e-27\\
4170 8.69496e-28\\
4180 5.65794e-28\\
4190 3.66979e-28\\
4200 2.37241e-28\\
4210 1.52856e-28\\
4220 9.81511e-29\\
4230 6.28057e-29\\
4240 4.00469e-29\\
4250 2.54435e-29\\
4260 1.61062e-29\\
4270 1.01576e-29\\
4280 6.38169e-30\\
4290 3.99391e-30\\
4300 2.48969e-30\\
4310 1.54576e-30\\
4320 9.55772e-31\\
4330 5.88496e-31\\
4340 3.60805e-31\\
4350 2.20242e-31\\
4360 1.3384e-31\\
4370 8.09628e-32\\
4380 4.87478e-32\\
4390 2.9211e-32\\
4400 1.74186e-32\\
4410 1.03347e-32\\
4420 6.10037e-33\\
4430 3.582e-33\\
4440 2.09193e-33\\
4450 1.21496e-33\\
4460 7.01626e-34\\
4470 4.02818e-34\\
4480 2.2988e-34\\
4490 1.30379e-34\\
4500 7.34763e-35\\
4510 4.11376e-35\\
4520 2.28768e-35\\
4530 1.26334e-35\\
4540 6.92659e-36\\
4550 3.76951e-36\\
4560 2.03567e-36\\
4570 1.09061e-36\\
4580 5.79486e-37\\
4590 3.05279e-37\\
4600 1.59399e-37\\
4610 8.24628e-38\\
4620 4.22521e-38\\
4630 2.14328e-38\\
4640 1.07587e-38\\
4650 5.34179e-39\\
4660 2.62201e-39\\
4670 1.27164e-39\\
4680 6.08985e-40\\
4690 2.87792e-40\\
4700 1.34111e-40\\
4710 6.15771e-41\\
4720 2.78328e-41\\
4730 1.23725e-41\\
4740 5.40314e-42\\
4750 2.31525e-42\\
4760 9.72124e-43\\
4770 3.99343e-43\\
4780 1.60218e-43\\
4790 6.26533e-44\\
4800 2.38253e-44\\
4810 8.78661e-45\\
4820 3.13267e-45\\
4830 1.07568e-45\\
4840 3.54115e-46\\
4850 1.11146e-46\\
4860 3.30307e-47\\
4870 9.21297e-48\\
4880 2.38422e-48\\
4890 5.63672e-49\\
4900 1.19111e-49\\
4910 2.17766e-50\\
4920 3.26842e-51\\
4930 3.65685e-52\\
4940 2.44956e-53\\
4950 5.83229e-55\\
};
\draw[dashed,gray] (axis cs:2475,0) -- (axis cs:2475,1.1);
\draw[|-|,thick,blue!70!black] (axis cs:0,1.3) -- (axis cs:330,1.3) node[right,font=\scriptsize]{increasing (Prop.~\ref{prop:v15}, Thms.~\ref{thm:linear}, \ref{thm:moderate})};
\draw[|-|,thick,green!50!black] (axis cs:330,1.12) -- (axis cs:1150,1.12) node[right,font=\scriptsize]{log-concave (Thm.~\ref{thm:bulk})};
\draw[|-|,thick,red!70!black] (axis cs:1150,0.5) -- node[above,font=\scriptsize]{decreasing (Thm.~\ref{thm:large})} (axis cs:2475,0.5);
\draw[|-|,thick,orange!80!black] (axis cs:2475,0.25) -- node[above,font=\scriptsize]{non-increasing (Thm.~\ref{thm:tail})} (axis cs:4950,0.25);
\end{axis}
\end{tikzpicture}
\caption{The row $b_{100}(j)$, normalised by its maximum $b_{100}(656)$, and the ranges of the proof. The break
at $N/2$ is exact; the other breaks ($\alpha n^{3/2}$, $\beta n^{3/2}$) are drawn only to indicate the scale, since
the constants in Theorems~\ref{thm:moderate}, \ref{thm:bulk} and~\ref{thm:large} are not explicit. The increasing
range combines Proposition~\ref{prop:v15} and Theorems~\ref{thm:linear} and~\ref{thm:moderate}.}\label{fig:row}
\end{figure}

Winston and Kleitman \cite{WinstonKleitman1983} conjectured that $j\mapsto b_n(j)$ is unimodal
for every $n$, and Stanton conjectured it again \cite[Conj.~2]{Stanton1990}, as the staircase case of his wider
conjecture \cite[Conj.~1]{Stanton1990} that every self-conjugate partition is unimodal, that is, has a unimodal rank
sequence of its principal ideal in Young's lattice. Both have been checked by computer for small $n$ (Stanton
reports the staircases $(m,m-1,\dots,1)$ with $m\le22$, that is $n\le23$; exact rows for $n\le 400$ were computed for this paper, Section~\ref{sec:assembly}). Partial
results cover other families of shapes \cite{Stanton1990,Zbarsky2015}. Ferrari \cite{Ferrari2012} decomposed
the Dyck lattice into saturated chains through an ECO construction as an approach to its rank-unimodality, without
reaching a proof. Kim and Pittel \cite{KimPittel2000} proved that the largest coefficient is
$O(4^nn^{-3})$, as Winston and Kleitman had conjectured. Takács \cite{Takacs1991} found its asymptotic
constant under an assumed local limit theorem, and Boldi and Vigna \cite{BoldiVigna2026} recently proved that
asymptotic through the local limit theorem of Denisov, Kolb and Wachtel \cite{DKW2015}, recording that
unimodality itself remains open.

\begin{theorem}\label{thm:main}
There is $n_0$ such that for every $n\ge n_0$ the sequence $(b_n(j))_{0\le j\le N}$ is unimodal. More precisely,
there are $0<\alpha<\beta$ such that for all large $n$: $b_n$ is strictly increasing on $[0,\alpha n^{3/2}]$,
log-concave on $[\alpha n^{3/2},\beta n^{3/2}]$, strictly decreasing on $[\beta n^{3/2},N/2]$, and
non-increasing on $[N/2,N]$.
\end{theorem}

The constant $n_0$ is not explicit: two steps use compactness arguments (Sections~\ref{sec:airy}
and~\ref{sec:bulk}). The conjecture for all $n$ therefore remains open; Section~\ref{sec:assembly} records what an
effective $n_0$ would require and the verified range $n\le 400$.

\subsection*{Structure of the proof}
The area of a uniform Dyck path lives on the scale $n^{3/2}$ (its law, rescaled, converges to the Airy
distribution \cite{Takacs1991,Janson2007}). The mode of $b_n$ is at $j\sim\sqrt2\,x^*n^{3/2}\approx0.796\,n^{3/2}$, where $x^*\approx0.5630$ is the mode of the Airy area density (Theorem~\ref{thm:bulk}); convergence is slow, and at $n=400$ the mode is $j=5790\approx0.724\,n^{3/2}$. The proof splits the
range of $j$ into six pieces, each handled by a different method.

\begin{center}
\begin{tabular}{lll}
range of $j$ & conclusion & method \\ \hline
$0\le j\le n/3$ & increasing & double counting on area words (Prop.~\ref{prop:v15}) \\
$n/3\le j\le Mn$ & increasing & fixed tilt $q\in(0,1)$, simple pole (Thm.~\ref{thm:linear}) \\
$Mn\le j\le \alpha n^{3/2}$ & increasing & Airy scaling of a tilted Jacobi operator (Thms.~\ref{thm:airy},~\ref{thm:moderate}) \\
$\alpha n^{3/2}\le j\le\beta n^{3/2}$ & log-concave & derivative local limit theorem (Thm.~\ref{thm:bulk}) \\
$\beta n^{3/2}\le j\le N/2$ & decreasing & product law, three-lines transfer (Thm.~\ref{thm:large}) \\
$N/2\le j\le N$ & non-increasing & Pouzet/Livingstone--Wagner injection (Thm.~\ref{thm:tail})
\end{tabular}
\end{center}

The common thread (Figure~\ref{fig:tilt}) is to tilt the area: weight each path by $e^{\pm sJ}$ with $s$ chosen so that the tilted mean is
$j$, and prove that the tilted law has adjacent probabilities in the ratio $e^{\mp s}(1+o(1))$ with an error
smaller than $s$. Different ranges of $s$ need different tools to control the tilted law at the scale of single
lattice steps.

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{axis}[width=12.5cm,height=5cm,xmin=0,xmax=3000,ymin=0,xlabel={area $j$},ylabel={$\mathbb P^{(s)}(J=j)$},
  tick label style={font=\small},label style={font=\small},legend style={font=\scriptsize},scaled y ticks=false,
  yticklabels={},ytick=\empty]
\addplot[thick,blue!70!black] table[x=j,y=y,row sep=\\]{
j y\\
0 2.8823e-53\\
10 3.97851e-40\\
20 1.78573e-32\\
30 4.80453e-27\\
40 6.06064e-23\\
50 9.86661e-20\\
60 3.73501e-17\\
70 4.78364e-15\\
80 2.67138e-13\\
90 7.78105e-12\\
100 1.34735e-10\\
110 1.52983e-09\\
120 1.22778e-08\\
130 7.38461e-08\\
140 3.48636e-07\\
150 1.34085e-06\\
160 4.32938e-06\\
170 1.2029e-05\\
180 2.93524e-05\\
190 6.39817e-05\\
200 0.000126376\\
210 0.000228934\\
220 0.000384281\\
230 0.000602964\\
240 0.000891073\\
250 0.00124838\\
260 0.00166741\\
270 0.00213375\\
280 0.00262736\\
290 0.00312475\\
300 0.00360142\\
310 0.00403438\\
320 0.0044041\\
330 0.00469593\\
340 0.00490081\\
350 0.00501533\\
360 0.0050412\\
370 0.00498447\\
380 0.00485438\\
390 0.00466233\\
400 0.00442078\\
410 0.0041424\\
420 0.00383928\\
430 0.00352245\\
440 0.00320154\\
450 0.0028846\\
460 0.00257805\\
470 0.00228677\\
480 0.00201418\\
490 0.0017625\\
500 0.00153285\\
510 0.00132551\\
520 0.0011401\\
530 0.000975702\\
540 0.000831087\\
550 0.000704781\\
560 0.000595189\\
570 0.000500674\\
580 0.000419616\\
590 0.000350459\\
600 0.000291739\\
610 0.000242104\\
620 0.000200323\\
630 0.00016529\\
640 0.000136024\\
650 0.000111659\\
660 9.14387e-05\\
670 7.471e-05\\
680 6.09094e-05\\
690 4.95552e-05\\
700 4.02377e-05\\
710 3.26101e-05\\
720 2.63804e-05\\
730 2.13036e-05\\
740 1.71749e-05\\
750 1.3824e-05\\
760 1.11095e-05\\
770 8.91467e-06\\
780 7.14303e-06\\
790 5.71542e-06\\
800 4.5669e-06\\
810 3.64434e-06\\
820 2.90441e-06\\
830 2.31181e-06\\
840 1.83787e-06\\
850 1.45936e-06\\
860 1.15745e-06\\
870 9.16956e-07\\
880 7.25622e-07\\
890 5.73585e-07\\
900 4.52918e-07\\
910 3.5726e-07\\
920 2.81514e-07\\
930 2.21601e-07\\
940 1.74265e-07\\
950 1.36905e-07\\
960 1.07449e-07\\
970 8.42498e-08\\
980 6.59968e-08\\
990 5.16498e-08\\
1000 4.03841e-08\\
1010 3.15467e-08\\
1020 2.46207e-08\\
1030 1.9198e-08\\
1040 1.49563e-08\\
1050 1.16415e-08\\
1060 9.05333e-09\\
1070 7.03446e-09\\
1080 5.46106e-09\\
1090 4.23594e-09\\
1100 3.28285e-09\\
1110 2.54205e-09\\
1120 1.96675e-09\\
1130 1.52038e-09\\
1140 1.17433e-09\\
1150 9.06294e-10\\
1160 6.98857e-10\\
1170 5.38456e-10\\
1180 4.14531e-10\\
1190 3.18867e-10\\
1200 2.4508e-10\\
1210 1.88216e-10\\
1220 1.44429e-10\\
1230 1.1074e-10\\
1240 8.48405e-11\\
1250 6.49467e-11\\
1260 4.96781e-11\\
1270 3.7969e-11\\
1280 2.89967e-11\\
1290 2.21271e-11\\
1300 1.68717e-11\\
1310 1.28544e-11\\
1320 9.78594e-12\\
1330 7.44414e-12\\
1340 5.65831e-12\\
1350 4.29754e-12\\
1360 3.26149e-12\\
1370 2.47328e-12\\
1380 1.8741e-12\\
1390 1.41898e-12\\
1400 1.07355e-12\\
1410 8.11587e-13\\
1420 6.13071e-13\\
1430 4.62755e-13\\
1440 3.49025e-13\\
1450 2.63043e-13\\
1460 1.98091e-13\\
1470 1.49062e-13\\
1480 1.12082e-13\\
1490 8.4211e-14\\
1500 6.32222e-14\\
1510 4.74283e-14\\
1520 3.55526e-14\\
1530 2.663e-14\\
1540 1.99315e-14\\
1550 1.49064e-14\\
1560 1.11397e-14\\
1570 8.31847e-15\\
1580 6.20695e-15\\
1590 4.62786e-15\\
1600 3.44785e-15\\
1610 2.56675e-15\\
1620 1.90935e-15\\
1630 1.41924e-15\\
1640 1.05412e-15\\
1650 7.82331e-16\\
1660 5.80174e-16\\
1670 4.29924e-16\\
1680 3.18339e-16\\
1690 2.35535e-16\\
1700 1.74134e-16\\
1710 1.28641e-16\\
1720 9.49598e-17\\
1730 7.00429e-17\\
1740 5.16242e-17\\
1750 3.80195e-17\\
1760 2.79784e-17\\
1770 2.05732e-17\\
1780 1.51163e-17\\
1790 1.10982e-17\\
1800 8.14179e-18\\
1810 5.96829e-18\\
1820 4.37161e-18\\
1830 3.19959e-18\\
1840 2.33996e-18\\
1850 1.70995e-18\\
1860 1.24858e-18\\
1870 9.10984e-19\\
1880 6.64145e-19\\
1890 4.83809e-19\\
1900 3.52163e-19\\
1910 2.56136e-19\\
1920 1.86146e-19\\
1930 1.35174e-19\\
1940 9.80822e-20\\
1950 7.11118e-20\\
1960 5.15167e-20\\
1970 3.72914e-20\\
1980 2.69726e-20\\
1990 1.94935e-20\\
2000 1.4077e-20\\
2010 1.01574e-20\\
2020 7.32325e-21\\
2030 5.27566e-21\\
2040 3.79752e-21\\
2050 2.73132e-21\\
2060 1.96287e-21\\
2070 1.40949e-21\\
2080 1.01129e-21\\
2090 7.25e-22\\
2100 5.19332e-22\\
2110 3.71704e-22\\
2120 2.65824e-22\\
2130 1.89948e-22\\
2140 1.35618e-22\\
2150 9.67475e-23\\
2160 6.89611e-23\\
2170 4.91144e-23\\
2180 3.49505e-23\\
2190 2.48505e-23\\
2200 1.76545e-23\\
2210 1.25318e-23\\
2220 8.88801e-24\\
2230 6.29843e-24\\
2240 4.45957e-24\\
2250 3.15491e-24\\
2260 2.23005e-24\\
2270 1.57497e-24\\
2280 1.11137e-24\\
2290 7.83566e-25\\
2300 5.51977e-25\\
2310 3.88502e-25\\
2320 2.73207e-25\\
2330 1.91962e-25\\
2340 1.3476e-25\\
2350 9.45219e-26\\
2360 6.62407e-26\\
2370 4.63808e-26\\
2380 3.24468e-26\\
2390 2.2679e-26\\
2400 1.58377e-26\\
2410 1.10504e-26\\
2420 7.70334e-27\\
2430 5.3653e-27\\
2440 3.73354e-27\\
2450 2.59574e-27\\
2460 1.80306e-27\\
2470 1.25132e-27\\
2480 8.67632e-28\\
2490 6.01048e-28\\
2500 4.15994e-28\\
2510 2.87654e-28\\
2520 1.98726e-28\\
2530 1.37165e-28\\
2540 9.45866e-29\\
2550 6.51651e-29\\
2560 4.48537e-29\\
2570 3.08444e-29\\
2580 2.11909e-29\\
2590 1.45451e-29\\
2600 9.97411e-30\\
2610 6.83317e-30\\
2620 4.67691e-30\\
2630 3.19803e-30\\
2640 2.1847e-30\\
2650 1.49103e-30\\
2660 1.01663e-30\\
2670 6.92498e-31\\
2680 4.71254e-31\\
2690 3.20383e-31\\
2700 2.176e-31\\
2710 1.47647e-31\\
2720 1.00083e-31\\
2730 6.77749e-32\\
2740 4.58507e-32\\
2750 3.09878e-32\\
2760 2.09219e-32\\
2770 1.41116e-32\\
2780 9.50853e-33\\
2790 6.40046e-33\\
2800 4.30394e-33\\
2810 2.89121e-33\\
2820 1.9402e-33\\
2830 1.30067e-33\\
2840 8.71038e-34\\
2850 5.82716e-34\\
2860 3.89424e-34\\
2870 2.59977e-34\\
2880 1.73376e-34\\
2890 1.155e-34\\
2900 7.6863e-35\\
2910 5.10961e-35\\
2920 3.39306e-35\\
2930 2.25076e-35\\
2940 1.4914e-35\\
2950 9.87163e-36\\
2960 6.52693e-36\\
2970 4.31074e-36\\
2980 2.84391e-36\\
2990 1.87412e-36\\
3000 1.23366e-36\\
3010 8.11161e-37\\
3020 5.32758e-37\\
3030 3.49512e-37\\
3040 2.29034e-37\\
3050 1.49914e-37\\
3060 9.80132e-38\\
3070 6.40067e-38\\
3080 4.17506e-38\\
3090 2.72015e-38\\
3100 1.77016e-38\\
3110 1.15059e-38\\
3120 7.4699e-39\\
3130 4.84384e-39\\
3140 3.13721e-39\\
3150 2.02943e-39\\
3160 1.31123e-39\\
3170 8.46159e-40\\
3180 5.45372e-40\\
3190 3.51074e-40\\
3200 2.25717e-40\\
3210 1.4494e-40\\
3220 9.29539e-41\\
3230 5.95385e-41\\
3240 3.80869e-41\\
3250 2.43332e-41\\
3260 1.55261e-41\\
3270 9.89385e-42\\
3280 6.29654e-42\\
3290 4.00193e-42\\
3300 2.54017e-42\\
3310 1.61021e-42\\
3320 1.01934e-42\\
3330 6.44427e-43\\
3340 4.06855e-43\\
3350 2.56516e-43\\
3360 1.61508e-43\\
3370 1.01548e-43\\
3380 6.376e-44\\
3390 3.99776e-44\\
3400 2.50307e-44\\
3410 1.56499e-44\\
3420 9.77082e-45\\
3430 6.09151e-45\\
3440 3.79219e-45\\
3450 2.35733e-45\\
3460 1.46323e-45\\
3470 9.06904e-46\\
3480 5.61258e-46\\
3490 3.46825e-46\\
3500 2.13993e-46\\
3510 1.31834e-46\\
3520 8.10937e-47\\
3530 4.98051e-47\\
3540 3.05409e-47\\
3550 1.86985e-47\\
3560 1.14299e-47\\
3570 6.97561e-48\\
3580 4.25033e-48\\
3590 2.58557e-48\\
3600 1.57029e-48\\
3610 9.52103e-49\\
3620 5.76321e-49\\
3630 3.4827e-49\\
3640 2.10102e-49\\
3650 1.26532e-49\\
3660 7.60719e-50\\
3670 4.56553e-50\\
3680 2.73524e-50\\
3690 1.6358e-50\\
3700 9.76538e-51\\
3710 5.81921e-51\\
3720 3.46137e-51\\
3730 2.05511e-51\\
3740 1.21791e-51\\
3750 7.20412e-52\\
3760 4.2533e-52\\
3770 2.50635e-52\\
3780 1.47407e-52\\
3790 8.65269e-53\\
3800 5.06907e-53\\
3810 2.96376e-53\\
3820 1.72936e-53\\
3830 1.00704e-53\\
3840 5.85215e-54\\
3850 3.39379e-54\\
3860 1.96402e-54\\
3870 1.13419e-54\\
3880 6.53577e-55\\
3890 3.75809e-55\\
3900 2.15619e-55\\
3910 1.23437e-55\\
3920 7.05068e-56\\
3930 4.01821e-56\\
3940 2.28475e-56\\
3950 1.2961e-56\\
3960 7.33528e-57\\
3970 4.14155e-57\\
3980 2.33273e-57\\
3990 1.31072e-57\\
4000 7.34651e-58\\
4010 4.10741e-58\\
4020 2.29064e-58\\
4030 1.27418e-58\\
4040 7.06929e-59\\
4050 3.91181e-59\\
4060 2.15883e-59\\
4070 1.18819e-59\\
4080 6.52168e-60\\
4090 3.56964e-60\\
4100 1.94833e-60\\
4110 1.06037e-60\\
4120 5.75423e-61\\
4130 3.1134e-61\\
4140 1.67951e-61\\
4150 9.03248e-62\\
4160 4.84272e-62\\
4170 2.58826e-62\\
4180 1.37892e-62\\
4190 7.32256e-63\\
4200 3.87573e-63\\
4210 2.0445e-63\\
4220 1.07483e-63\\
4230 5.631e-64\\
4240 2.93965e-64\\
4250 1.52913e-64\\
4260 7.92507e-65\\
4270 4.09205e-65\\
4280 2.10488e-65\\
4290 1.07853e-65\\
4300 5.50453e-66\\
4310 2.79807e-66\\
4320 1.41648e-66\\
4330 7.14071e-67\\
4340 3.58435e-67\\
4350 1.79135e-67\\
4360 8.91264e-68\\
4370 4.41415e-68\\
4380 2.176e-68\\
4390 1.06756e-68\\
4400 5.21192e-69\\
4410 2.53178e-69\\
4420 1.22356e-69\\
4430 5.88212e-70\\
4440 2.81253e-70\\
4450 1.33738e-70\\
4460 6.32321e-71\\
4470 2.97223e-71\\
4480 1.38872e-71\\
4490 6.44855e-72\\
4500 2.97539e-72\\
4510 1.36388e-72\\
4520 6.20974e-73\\
4530 2.80764e-73\\
4540 1.26032e-73\\
4550 5.61548e-74\\
4560 2.48285e-74\\
4570 1.08906e-74\\
4580 4.73771e-75\\
4590 2.04344e-75\\
4600 8.73561e-76\\
4610 3.70004e-76\\
4620 1.55216e-76\\
4630 6.44629e-77\\
4640 2.64931e-77\\
4650 1.07696e-77\\
4660 4.32802e-78\\
4670 1.71853e-78\\
4680 6.73818e-79\\
4690 2.60709e-79\\
4700 9.94682e-80\\
4710 3.7392e-80\\
4720 1.38375e-80\\
4730 5.03615e-81\\
4740 1.80065e-81\\
4750 6.31717e-82\\
4760 2.17163e-82\\
4770 7.30386e-83\\
4780 2.39916e-83\\
4790 7.68126e-84\\
4800 2.39148e-84\\
4810 7.22091e-85\\
4820 2.10779e-85\\
4830 5.92562e-86\\
4840 1.59712e-86\\
4850 4.10419e-87\\
4860 9.98605e-88\\
4870 2.28043e-88\\
4880 4.83176e-89\\
4890 9.35246e-90\\
4900 1.61805e-90\\
4910 2.42199e-91\\
4920 2.97619e-92\\
4930 2.72628e-93\\
4940 1.49518e-94\\
4950 2.91464e-96\\
}; \addlegendentry{$s=-0.02$}
\addplot[thick,black] table[x=j,y=y,row sep=\\]{
j y\\
0 1.11542e-57\\
10 1.88053e-44\\
20 1.03094e-36\\
30 3.38789e-31\\
40 5.21982e-27\\
50 1.03792e-23\\
60 4.79895e-21\\
70 7.50709e-19\\
80 5.12044e-17\\
90 1.82167e-15\\
100 3.85275e-14\\
110 5.34307e-13\\
120 5.23755e-12\\
130 3.84764e-11\\
140 2.2187e-10\\
150 1.04223e-09\\
160 4.11026e-09\\
170 1.39486e-08\\
180 4.15723e-08\\
190 1.10682e-07\\
200 2.6702e-07\\
210 5.90811e-07\\
220 1.21128e-06\\
230 2.32138e-06\\
240 4.19013e-06\\
250 7.16999e-06\\
260 1.1697e-05\\
270 1.82825e-05\\
280 2.7496e-05\\
290 3.99414e-05\\
300 5.62266e-05\\
310 7.69315e-05\\
320 0.000102575\\
330 0.000133588\\
340 0.000170283\\
350 0.000212844\\
360 0.00026131\\
370 0.000315572\\
380 0.000375381\\
390 0.000440353\\
400 0.000509984\\
410 0.000583671\\
420 0.00066073\\
430 0.00074042\\
440 0.000821962\\
450 0.00090456\\
460 0.000987421\\
470 0.00106977\\
480 0.00115087\\
490 0.00123003\\
500 0.00130661\\
510 0.00138003\\
520 0.00144979\\
530 0.00151544\\
540 0.00157662\\
550 0.00163303\\
560 0.00168444\\
570 0.00173067\\
580 0.00177161\\
590 0.00180723\\
600 0.00183751\\
610 0.00186249\\
620 0.00188227\\
630 0.00189696\\
640 0.00190672\\
650 0.00191171\\
660 0.00191213\\
670 0.00190821\\
680 0.00190016\\
690 0.00188823\\
700 0.00187265\\
710 0.00185368\\
720 0.00183157\\
730 0.00180656\\
740 0.00177891\\
750 0.00174885\\
760 0.00171662\\
770 0.00168245\\
780 0.00164656\\
790 0.00160917\\
800 0.00157049\\
810 0.0015307\\
820 0.00149001\\
830 0.00144858\\
840 0.00140658\\
850 0.00136417\\
860 0.0013215\\
870 0.00127871\\
880 0.00123593\\
890 0.00119328\\
900 0.00115086\\
910 0.00110878\\
920 0.00106713\\
930 0.00102601\\
940 0.000985478\\
950 0.000945614\\
960 0.000906478\\
970 0.000868126\\
980 0.000830607\\
990 0.000793963\\
1000 0.00075823\\
1010 0.000723441\\
1020 0.000689619\\
1030 0.000656786\\
1040 0.000624958\\
1050 0.000594145\\
1060 0.000564355\\
1070 0.000535591\\
1080 0.000507854\\
1090 0.000481139\\
1100 0.000455439\\
1110 0.000430747\\
1120 0.00040705\\
1130 0.000384333\\
1140 0.000362582\\
1150 0.000341777\\
1160 0.0003219\\
1170 0.00030293\\
1180 0.000284844\\
1190 0.00026762\\
1200 0.000251233\\
1210 0.000235659\\
1220 0.000220872\\
1230 0.000206846\\
1240 0.000193556\\
1250 0.000180976\\
1260 0.000169078\\
1270 0.000157837\\
1280 0.000147227\\
1290 0.000137222\\
1300 0.000127796\\
1310 0.000118923\\
1320 0.00011058\\
1330 0.000102742\\
1340 9.5385e-05\\
1350 8.84855e-05\\
1360 8.20213e-05\\
1370 7.59701e-05\\
1380 7.03108e-05\\
1390 6.50226e-05\\
1400 6.00856e-05\\
1410 5.54805e-05\\
1420 5.11888e-05\\
1430 4.71926e-05\\
1440 4.34749e-05\\
1450 4.00192e-05\\
1460 3.68098e-05\\
1470 3.38318e-05\\
1480 3.10708e-05\\
1490 2.85132e-05\\
1500 2.6146e-05\\
1510 2.3957e-05\\
1520 2.19343e-05\\
1530 2.00671e-05\\
1540 1.83447e-05\\
1550 1.67573e-05\\
1560 1.52955e-05\\
1570 1.39505e-05\\
1580 1.27141e-05\\
1590 1.15783e-05\\
1600 1.05359e-05\\
1610 9.58004e-06\\
1620 8.70419e-06\\
1630 7.90234e-06\\
1640 7.16885e-06\\
1650 6.49845e-06\\
1660 5.88621e-06\\
1670 5.32756e-06\\
1680 4.81821e-06\\
1690 4.35421e-06\\
1700 3.93186e-06\\
1710 3.54774e-06\\
1720 3.19868e-06\\
1730 2.88174e-06\\
1740 2.59419e-06\\
1750 2.33353e-06\\
1760 2.09744e-06\\
1770 1.88377e-06\\
1780 1.69056e-06\\
1790 1.51599e-06\\
1800 1.35838e-06\\
1810 1.21622e-06\\
1820 1.08808e-06\\
1830 9.72689e-07\\
1840 8.68854e-07\\
1850 7.75496e-07\\
1860 6.91628e-07\\
1870 6.16347e-07\\
1880 5.48828e-07\\
1890 4.88322e-07\\
1900 4.34145e-07\\
1910 3.85674e-07\\
1920 3.42344e-07\\
1930 3.03642e-07\\
1940 2.69102e-07\\
1950 2.38302e-07\\
1960 2.10859e-07\\
1970 1.86428e-07\\
1980 1.64697e-07\\
1990 1.45382e-07\\
2000 1.2823e-07\\
2010 1.13011e-07\\
2020 9.9518e-08\\
2030 8.75656e-08\\
2040 7.69867e-08\\
2050 6.76311e-08\\
2060 5.93644e-08\\
2070 5.20659e-08\\
2080 4.56276e-08\\
2090 3.99529e-08\\
2100 3.49554e-08\\
2110 3.05581e-08\\
2120 2.6692e-08\\
2130 2.32959e-08\\
2140 2.03152e-08\\
2150 1.77012e-08\\
2160 1.54109e-08\\
2170 1.34057e-08\\
2180 1.16518e-08\\
2190 1.01189e-08\\
2200 8.78039e-09\\
2210 7.61254e-09\\
2220 6.59448e-09\\
2230 5.70778e-09\\
2240 4.93614e-09\\
2250 4.26521e-09\\
2260 3.68235e-09\\
2270 3.17645e-09\\
2280 2.73772e-09\\
2290 2.35757e-09\\
2300 2.02847e-09\\
2310 1.74381e-09\\
2320 1.49781e-09\\
2330 1.2854e-09\\
2340 1.10216e-09\\
2350 9.44223e-10\\
2360 8.08213e-10\\
2370 6.91191e-10\\
2380 5.90595e-10\\
2390 5.04197e-10\\
2400 4.3006e-10\\
2410 3.66499e-10\\
2420 3.12056e-10\\
2430 2.65465e-10\\
2440 2.25628e-10\\
2450 1.91598e-10\\
2460 1.62555e-10\\
2470 1.3779e-10\\
2480 1.16692e-10\\
2490 9.87359e-11\\
2500 8.34666e-11\\
2510 7.04943e-11\\
2520 5.94838e-11\\
2530 5.01469e-11\\
2540 4.22367e-11\\
2550 3.55414e-11\\
2560 2.98797e-11\\
2570 2.50966e-11\\
2580 2.10594e-11\\
2590 1.76552e-11\\
2600 1.47873e-11\\
2610 1.23736e-11\\
2620 1.03441e-11\\
2630 8.6392e-12\\
2640 7.20845e-12\\
2650 6.00889e-12\\
2660 5.00414e-12\\
2670 4.16337e-12\\
2680 3.46051e-12\\
2690 2.87351e-12\\
2700 2.38376e-12\\
2710 1.97554e-12\\
2720 1.63562e-12\\
2730 1.35285e-12\\
2740 1.11785e-12\\
2750 9.2276e-13\\
2760 7.60954e-13\\
2770 6.26891e-13\\
2780 5.15926e-13\\
2790 4.24174e-13\\
2800 3.48384e-13\\
2810 2.85845e-13\\
2820 2.34291e-13\\
2830 1.91838e-13\\
2840 1.56915e-13\\
2850 1.28216e-13\\
2860 1.04657e-13\\
2870 8.53373e-14\\
2880 6.95108e-14\\
2890 5.65595e-14\\
2900 4.59725e-14\\
2910 3.73274e-14\\
2920 3.02754e-14\\
2930 2.45293e-14\\
2940 1.98523e-14\\
2950 1.60496e-14\\
2960 1.29611e-14\\
2970 1.04555e-14\\
2980 8.42495e-15\\
2990 6.78123e-15\\
3000 5.45212e-15\\
3010 4.37861e-15\\
3020 3.51251e-15\\
3030 2.81455e-15\\
3040 2.25271e-15\\
3050 1.80097e-15\\
3060 1.43816e-15\\
3070 1.14712e-15\\
3080 9.13911e-16\\
3090 7.27265e-16\\
3100 5.78059e-16\\
3110 4.58923e-16\\
3120 3.63908e-16\\
3130 2.88221e-16\\
3140 2.28002e-16\\
3150 1.80147e-16\\
3160 1.42164e-16\\
3170 1.12053e-16\\
3180 8.8211e-17\\
3190 6.93565e-17\\
3200 5.44644e-17\\
3210 4.27165e-17\\
3220 3.34605e-17\\
3230 2.61771e-17\\
3240 2.04531e-17\\
3250 1.59603e-17\\
3260 1.24384e-17\\
3270 9.68111e-18\\
3280 7.52525e-18\\
3290 5.8418e-18\\
3300 4.52898e-18\\
3310 3.50653e-18\\
3320 2.71128e-18\\
3330 2.09357e-18\\
3340 1.6144e-18\\
3350 1.24321e-18\\
3360 9.56056e-19\\
3370 7.34213e-19\\
3380 5.63062e-19\\
3390 4.31204e-19\\
3400 3.2976e-19\\
3410 2.51824e-19\\
3420 1.92032e-19\\
3430 1.46227e-19\\
3440 1.11186e-19\\
3450 8.44191e-20\\
3460 6.40017e-20\\
3470 4.84506e-20\\
3480 3.66235e-20\\
3490 2.76418e-20\\
3500 2.08312e-20\\
3510 1.56748e-20\\
3520 1.17766e-20\\
3530 8.83416e-21\\
3540 6.61656e-21\\
3550 4.94784e-21\\
3560 3.69411e-21\\
3570 2.75365e-21\\
3580 2.04931e-21\\
3590 1.52266e-21\\
3600 1.12949e-21\\
3610 8.36463e-22\\
3620 6.18424e-22\\
3630 4.56453e-22\\
3640 3.36333e-22\\
3650 2.474e-22\\
3660 1.81669e-22\\
3670 1.3317e-22\\
3680 9.74475e-23\\
3690 7.11811e-23\\
3700 5.19018e-23\\
3710 3.7776e-23\\
3720 2.74447e-23\\
3730 1.99023e-23\\
3740 1.4406e-23\\
3750 1.0408e-23\\
3760 7.50537e-24\\
3770 5.4019e-24\\
3780 3.88046e-24\\
3790 2.78211e-24\\
3800 1.99072e-24\\
3810 1.42162e-24\\
3820 1.01317e-24\\
3830 7.20615e-25\\
3840 5.11484e-25\\
3850 3.62294e-25\\
3860 2.56083e-25\\
3870 1.80626e-25\\
3880 1.2713e-25\\
3890 8.92851e-26\\
3900 6.25688e-26\\
3910 4.37497e-26\\
3920 3.05225e-26\\
3930 2.12461e-26\\
3940 1.47552e-26\\
3950 1.02236e-26\\
3960 7.06709e-27\\
3970 4.87356e-27\\
3980 3.35279e-27\\
3990 2.30096e-27\\
4000 1.57522e-27\\
4010 1.07569e-27\\
4020 7.32713e-28\\
4030 4.97814e-28\\
4040 3.37342e-28\\
4050 2.27998e-28\\
4060 1.53685e-28\\
4070 1.03314e-28\\
4080 6.92613e-29\\
4090 4.63035e-29\\
4100 3.08682e-29\\
4110 2.05194e-29\\
4120 1.36005e-29\\
4130 8.98795e-30\\
4140 5.92197e-30\\
4150 3.89e-30\\
4160 2.54736e-30\\
4170 1.66291e-30\\
4180 1.08208e-30\\
4190 7.01845e-31\\
4200 4.53723e-31\\
4210 2.92337e-31\\
4220 1.87714e-31\\
4230 1.20116e-31\\
4240 7.65895e-32\\
4250 4.86605e-32\\
4260 3.08031e-32\\
4270 1.94263e-32\\
4280 1.2205e-32\\
4290 7.63834e-33\\
4300 4.76153e-33\\
4310 2.95627e-33\\
4320 1.82791e-33\\
4330 1.1255e-33\\
4340 6.90038e-34\\
4350 4.21212e-34\\
4360 2.55968e-34\\
4370 1.54841e-34\\
4380 9.323e-35\\
4390 5.5866e-35\\
4400 3.3313e-35\\
4410 1.97652e-35\\
4420 1.16669e-35\\
4430 6.85056e-36\\
4440 4.00082e-36\\
4450 2.32361e-36\\
4460 1.34186e-36\\
4470 7.70388e-37\\
4480 4.39644e-37\\
4490 2.49349e-37\\
4500 1.40523e-37\\
4510 7.86756e-38\\
4520 4.37518e-38\\
4530 2.41614e-38\\
4540 1.32471e-38\\
4550 7.20918e-39\\
4560 3.89321e-39\\
4570 2.08578e-39\\
4580 1.10827e-39\\
4590 5.83845e-40\\
4600 3.0485e-40\\
4610 1.5771e-40\\
4620 8.08069e-41\\
4630 4.09902e-41\\
4640 2.0576e-41\\
4650 1.02162e-41\\
4660 5.01459e-42\\
4670 2.432e-42\\
4680 1.16468e-42\\
4690 5.50402e-43\\
4700 2.56488e-43\\
4710 1.17766e-43\\
4720 5.32302e-44\\
4730 2.36623e-44\\
4740 1.03335e-44\\
4750 4.42791e-45\\
4760 1.85918e-45\\
4770 7.63743e-46\\
4780 3.06417e-46\\
4790 1.19824e-46\\
4800 4.55658e-47\\
4810 1.68044e-47\\
4820 5.99123e-48\\
4830 2.05723e-48\\
4840 6.77245e-49\\
4850 2.12566e-49\\
4860 6.31711e-50\\
4870 1.76198e-50\\
4880 4.55982e-51\\
4890 1.07802e-51\\
4900 2.27799e-52\\
4910 4.16477e-53\\
4920 6.25084e-54\\
4930 6.99371e-55\\
4940 4.68478e-56\\
4950 1.11542e-57\\
}; \addlegendentry{$s=0$}
\addplot[thick,green!50!black] table[x=j,y=y,row sep=\\]{
j y\\
0 3.52723e-59\\
10 6.18937e-46\\
20 3.5316e-38\\
30 1.20792e-32\\
40 1.93703e-28\\
50 4.00881e-25\\
60 1.92917e-22\\
70 3.141e-20\\
80 2.22985e-18\\
90 8.25675e-17\\
100 1.81753e-15\\
110 2.62346e-14\\
120 2.6766e-13\\
130 2.04654e-12\\
140 1.22828e-11\\
150 6.00529e-11\\
160 2.46497e-10\\
170 8.7065e-10\\
180 2.70078e-09\\
190 7.48399e-09\\
200 1.8792e-08\\
210 4.32762e-08\\
220 9.23461e-08\\
230 1.84201e-07\\
240 3.46054e-07\\
250 6.1632e-07\\
260 1.04649e-06\\
270 1.70242e-06\\
280 2.66485e-06\\
290 4.02901e-06\\
300 5.90322e-06\\
310 8.40664e-06\\
320 1.16663e-05\\
330 1.58135e-05\\
340 2.098e-05\\
350 2.7294e-05\\
360 3.48765e-05\\
370 4.38378e-05\\
380 5.42743e-05\\
390 6.62664e-05\\
400 7.98768e-05\\
410 9.5149e-05\\
420 0.000112107\\
430 0.000130755\\
440 0.000151079\\
450 0.000173046\\
460 0.000196606\\
470 0.000221696\\
480 0.000248237\\
490 0.000276138\\
500 0.000305301\\
510 0.000335617\\
520 0.00036697\\
530 0.000399243\\
540 0.000432312\\
550 0.000466054\\
560 0.000500343\\
570 0.000535055\\
580 0.000570067\\
590 0.00060526\\
600 0.000640515\\
610 0.00067572\\
620 0.000710766\\
630 0.000745546\\
640 0.000779962\\
650 0.000813918\\
660 0.000847323\\
670 0.000880092\\
680 0.000912146\\
690 0.000943409\\
700 0.000973811\\
710 0.00100329\\
720 0.00103178\\
730 0.00105922\\
740 0.00108557\\
750 0.00111078\\
760 0.00113481\\
770 0.00115761\\
780 0.00117915\\
790 0.00119941\\
800 0.00121834\\
810 0.00123594\\
820 0.00125218\\
830 0.00126705\\
840 0.00128052\\
850 0.0012926\\
860 0.00130327\\
870 0.00131254\\
880 0.0013204\\
890 0.00132685\\
900 0.00133191\\
910 0.00133558\\
920 0.00133788\\
930 0.00133881\\
940 0.00133841\\
950 0.00133668\\
960 0.00133365\\
970 0.00132935\\
980 0.0013238\\
990 0.00131704\\
1000 0.0013091\\
1010 0.00130001\\
1020 0.00128981\\
1030 0.00127853\\
1040 0.00126622\\
1050 0.00125292\\
1060 0.00123867\\
1070 0.00122351\\
1080 0.00120749\\
1090 0.00119066\\
1100 0.00117306\\
1110 0.00115474\\
1120 0.00113574\\
1130 0.00111612\\
1140 0.00109593\\
1150 0.0010752\\
1160 0.001054\\
1170 0.00103237\\
1180 0.00101035\\
1190 0.000987993\\
1200 0.000965348\\
1210 0.000942459\\
1220 0.000919371\\
1230 0.000896128\\
1240 0.000872774\\
1250 0.000849349\\
1260 0.000825895\\
1270 0.000802452\\
1280 0.000779056\\
1290 0.000755746\\
1300 0.000732556\\
1310 0.000709519\\
1320 0.000686667\\
1330 0.000664032\\
1340 0.000641641\\
1350 0.000619521\\
1360 0.000597698\\
1370 0.000576196\\
1380 0.000555036\\
1390 0.000534238\\
1400 0.000513822\\
1410 0.000493804\\
1420 0.0004742\\
1430 0.000455022\\
1440 0.000436283\\
1450 0.000417994\\
1460 0.000400163\\
1470 0.000382798\\
1480 0.000365905\\
1490 0.000349489\\
1500 0.000333554\\
1510 0.0003181\\
1520 0.00030313\\
1530 0.000288642\\
1540 0.000274636\\
1550 0.00026111\\
1560 0.000248059\\
1570 0.00023548\\
1580 0.000223367\\
1590 0.000211715\\
1600 0.000200517\\
1610 0.000189766\\
1620 0.000179453\\
1630 0.00016957\\
1640 0.000160109\\
1650 0.000151059\\
1660 0.000142411\\
1670 0.000134156\\
1680 0.000126281\\
1690 0.000118777\\
1700 0.000111633\\
1710 0.000104838\\
1720 9.83808e-05\\
1730 9.22498e-05\\
1740 8.64341e-05\\
1750 8.09224e-05\\
1760 7.57035e-05\\
1770 7.07663e-05\\
1780 6.60998e-05\\
1790 6.16931e-05\\
1800 5.75355e-05\\
1810 5.36163e-05\\
1820 4.99251e-05\\
1830 4.64518e-05\\
1840 4.31864e-05\\
1850 4.01192e-05\\
1860 3.72406e-05\\
1870 3.45415e-05\\
1880 3.20129e-05\\
1890 2.9646e-05\\
1900 2.74326e-05\\
1910 2.53643e-05\\
1920 2.34335e-05\\
1930 2.16326e-05\\
1940 1.99543e-05\\
1950 1.83915e-05\\
1960 1.69377e-05\\
1970 1.55864e-05\\
1980 1.43315e-05\\
1990 1.31671e-05\\
2000 1.20876e-05\\
2010 1.10877e-05\\
2020 1.01624e-05\\
2030 9.30676e-06\\
2040 8.51632e-06\\
2050 7.78672e-06\\
2060 7.11387e-06\\
2070 6.49389e-06\\
2080 5.92313e-06\\
2090 5.39814e-06\\
2100 4.91566e-06\\
2110 4.47265e-06\\
2120 4.06623e-06\\
2130 3.6937e-06\\
2140 3.35255e-06\\
2150 3.04039e-06\\
2160 2.75502e-06\\
2170 2.49437e-06\\
2180 2.2565e-06\\
2190 2.03961e-06\\
2200 1.84204e-06\\
2210 1.66221e-06\\
2220 1.49868e-06\\
2230 1.3501e-06\\
2240 1.21523e-06\\
2250 1.09291e-06\\
2260 9.82067e-07\\
2270 8.81717e-07\\
2280 7.90947e-07\\
2290 7.08916e-07\\
2300 6.34849e-07\\
2310 5.68033e-07\\
2320 5.07811e-07\\
2330 4.53583e-07\\
2340 4.04795e-07\\
2350 3.60941e-07\\
2360 3.21558e-07\\
2370 2.86222e-07\\
2380 2.54546e-07\\
2390 2.26177e-07\\
2400 2.00793e-07\\
2410 1.78101e-07\\
2420 1.57833e-07\\
2430 1.39747e-07\\
2440 1.23623e-07\\
2450 1.09262e-07\\
2460 9.6483e-08\\
2470 8.51217e-08\\
2480 7.50305e-08\\
2490 6.60757e-08\\
2500 5.81368e-08\\
2510 5.11051e-08\\
2520 4.48828e-08\\
2530 3.9382e-08\\
2540 3.45236e-08\\
2550 3.02365e-08\\
2560 2.64573e-08\\
2570 2.31289e-08\\
2580 2.02003e-08\\
2590 1.76261e-08\\
2600 1.53654e-08\\
2610 1.33821e-08\\
2620 1.16437e-08\\
2630 1.01215e-08\\
2640 8.78992e-09\\
2650 7.62622e-09\\
2660 6.61022e-09\\
2670 5.72405e-09\\
2680 4.95188e-09\\
2690 4.27972e-09\\
2700 3.69518e-09\\
2710 3.18736e-09\\
2720 2.74662e-09\\
2730 2.36449e-09\\
2740 2.03351e-09\\
2750 1.74711e-09\\
2760 1.49956e-09\\
2770 1.28578e-09\\
2780 1.10138e-09\\
2790 9.42462e-10\\
2800 8.05657e-10\\
2810 6.88008e-10\\
2820 5.86937e-10\\
2830 5.00198e-10\\
2840 4.25837e-10\\
2850 3.62154e-10\\
2860 3.07674e-10\\
2870 2.61116e-10\\
2880 2.2137e-10\\
2890 1.87475e-10\\
2900 1.58602e-10\\
2910 1.34032e-10\\
2920 1.13147e-10\\
2930 9.54137e-11\\
2940 8.03726e-11\\
2950 6.7629e-11\\
2960 5.68438e-11\\
2970 4.77262e-11\\
2980 4.00268e-11\\
2990 3.35323e-11\\
3000 2.80603e-11\\
3010 2.3455e-11\\
3020 1.95834e-11\\
3030 1.63324e-11\\
3040 1.36057e-11\\
3050 1.13212e-11\\
3060 9.40948e-12\\
3070 7.81156e-12\\
3080 6.47747e-12\\
3090 5.36496e-12\\
3100 4.43831e-12\\
3110 3.66738e-12\\
3120 3.02677e-12\\
3130 2.49509e-12\\
3140 2.05433e-12\\
3150 1.6894e-12\\
3160 1.3876e-12\\
3170 1.13834e-12\\
3180 9.327e-13\\
3190 7.6327e-13\\
3200 6.23843e-13\\
3210 5.09249e-13\\
3220 4.15183e-13\\
3230 3.38065e-13\\
3240 2.74922e-13\\
3250 2.23287e-13\\
3260 1.81116e-13\\
3270 1.4672e-13\\
3280 1.18702e-13\\
3290 9.59082e-14\\
3300 7.73893e-14\\
3310 6.23634e-14\\
3320 5.01878e-14\\
3330 4.03351e-14\\
3340 3.23728e-14\\
3350 2.59469e-14\\
3360 2.0768e-14\\
3370 1.65999e-14\\
3380 1.32499e-14\\
3390 1.05611e-14\\
3400 8.40614e-15\\
3410 6.68139e-15\\
3420 5.30294e-15\\
3430 4.20282e-15\\
3440 3.32611e-15\\
3450 2.62844e-15\\
3460 2.07406e-15\\
3470 1.63418e-15\\
3480 1.28568e-15\\
3490 1.00997e-15\\
3500 7.92194e-16\\
3510 6.20425e-16\\
3520 4.85154e-16\\
3530 3.78788e-16\\
3540 2.95281e-16\\
3550 2.29821e-16\\
3560 1.7859e-16\\
3570 1.38557e-16\\
3580 1.07324e-16\\
3590 8.29973e-17\\
3600 6.40792e-17\\
3610 4.93915e-17\\
3620 3.8007e-17\\
3630 2.91975e-17\\
3640 2.23919e-17\\
3650 1.71432e-17\\
3660 1.31023e-17\\
3670 9.99641e-18\\
3680 7.6134e-18\\
3690 5.78821e-18\\
3700 4.39272e-18\\
3710 3.32766e-18\\
3720 2.51625e-18\\
3730 1.8992e-18\\
3740 1.43081e-18\\
3750 1.07592e-18\\
3760 8.07522e-19\\
3770 6.04924e-19\\
3780 4.52282e-19\\
3790 3.37499e-19\\
3800 2.51351e-19\\
3810 1.86821e-19\\
3820 1.38579e-19\\
3830 1.02586e-19\\
3840 7.5786e-20\\
3850 5.58714e-20\\
3860 4.11037e-20\\
3870 3.01753e-20\\
3880 2.21051e-20\\
3890 1.61583e-20\\
3900 1.17854e-20\\
3910 8.57698e-21\\
3920 6.22803e-21\\
3930 4.51214e-21\\
3940 3.26152e-21\\
3950 2.35206e-21\\
3960 1.69223e-21\\
3970 1.21461e-21\\
3980 8.69698e-22\\
3990 6.21216e-22\\
4000 4.42635e-22\\
4010 3.14604e-22\\
4020 2.2304e-22\\
4030 1.5772e-22\\
4040 1.11241e-22\\
4050 7.8252e-23\\
4060 5.48995e-23\\
4070 3.84118e-23\\
4080 2.68022e-23\\
4090 1.86494e-23\\
4100 1.294e-23\\
4110 8.95279e-24\\
4120 6.17618e-24\\
4130 4.24814e-24\\
4140 2.91324e-24\\
4150 1.99174e-24\\
4160 1.35752e-24\\
4170 9.22346e-25\\
4180 6.24678e-25\\
4190 4.21707e-25\\
4200 2.83747e-25\\
4210 1.90282e-25\\
4220 1.27169e-25\\
4230 8.46946e-26\\
4240 5.62079e-26\\
4250 3.71686e-26\\
4260 2.44887e-26\\
4270 1.60744e-26\\
4280 1.05112e-26\\
4290 6.84677e-27\\
4300 4.44227e-27\\
4310 2.87061e-27\\
4320 1.84738e-27\\
4330 1.18391e-27\\
4340 7.55472e-28\\
4350 4.79974e-28\\
4360 3.03581e-28\\
4370 1.91138e-28\\
4380 1.19781e-28\\
4390 7.47054e-29\\
4400 4.63649e-29\\
4410 2.86318e-29\\
4420 1.75904e-29\\
4430 1.07502e-29\\
4440 6.53449e-30\\
4450 3.95002e-30\\
4460 2.37418e-30\\
4470 1.41869e-30\\
4480 8.4266e-31\\
4490 4.97427e-31\\
4500 2.91771e-31\\
4510 1.70022e-31\\
4520 9.84087e-32\\
4530 5.65629e-32\\
4540 3.22776e-32\\
4550 1.82826e-32\\
4560 1.02762e-32\\
4570 5.73015e-33\\
4580 3.16893e-33\\
4590 1.73755e-33\\
4600 9.44275e-34\\
4610 5.08443e-34\\
4620 2.71147e-34\\
4630 1.43155e-34\\
4640 7.47929e-35\\
4650 3.86508e-35\\
4660 1.9746e-35\\
4670 9.9673e-36\\
4680 4.96814e-36\\
4690 2.44364e-36\\
4700 1.18521e-36\\
4710 5.66397e-37\\
4720 2.66459e-37\\
4730 1.23283e-37\\
4740 5.60355e-38\\
4750 2.49912e-38\\
4760 1.09215e-38\\
4770 4.6696e-39\\
4780 1.94992e-39\\
4790 7.93635e-40\\
4800 3.14113e-40\\
4810 1.20571e-40\\
4820 4.47411e-41\\
4830 1.59899e-41\\
4840 5.47873e-42\\
4850 1.78978e-42\\
4860 5.53601e-43\\
4870 1.60713e-43\\
4880 4.32882e-44\\
4890 1.06517e-44\\
4900 2.3427e-45\\
4910 4.45788e-46\\
4920 6.96381e-47\\
4930 8.10939e-48\\
4940 5.65382e-49\\
4950 1.40108e-50\\
}; \addlegendentry{$s=0.004$}
\addplot[thick,red!70!black] table[x=j,y=y,row sep=\\]{
j y\\
0 3.62595e-64\\
10 6.89252e-51\\
20 4.26036e-43\\
30 1.57854e-37\\
40 2.74219e-33\\
50 6.14783e-30\\
60 3.20494e-27\\
70 5.65276e-25\\
80 4.34722e-23\\
90 1.74377e-21\\
100 4.15821e-20\\
110 6.50191e-19\\
120 7.18611e-18\\
130 5.95216e-17\\
140 3.86985e-16\\
150 2.04963e-15\\
160 9.11373e-15\\
170 3.48716e-14\\
180 1.17182e-13\\
190 3.51762e-13\\
200 9.56824e-13\\
210 2.387e-12\\
220 5.51778e-12\\
230 1.19229e-11\\
240 2.42648e-11\\
250 4.68148e-11\\
260 8.61102e-11\\
270 1.51751e-10\\
280 2.57324e-10\\
290 4.21454e-10\\
300 6.68935e-10\\
310 1.03196e-09\\
320 1.55137e-09\\
330 2.278e-09\\
340 3.27397e-09\\
350 4.61402e-09\\
360 6.38689e-09\\
370 8.69657e-09\\
380 1.16637e-08\\
390 1.5427e-08\\
400 2.01443e-08\\
410 2.59943e-08\\
420 3.3178e-08\\
430 4.19198e-08\\
440 5.24696e-08\\
450 6.51042e-08\\
460 8.01289e-08\\
470 9.78799e-08\\
480 1.18726e-07\\
490 1.4307e-07\\
500 1.71354e-07\\
510 2.04058e-07\\
520 2.41704e-07\\
530 2.84862e-07\\
540 3.34147e-07\\
550 3.90229e-07\\
560 4.53832e-07\\
570 5.25737e-07\\
580 6.06793e-07\\
590 6.9791e-07\\
600 8.00076e-07\\
610 9.14349e-07\\
620 1.04187e-06\\
630 1.18388e-06\\
640 1.34168e-06\\
650 1.5167e-06\\
660 1.71046e-06\\
670 1.92457e-06\\
680 2.1608e-06\\
690 2.42099e-06\\
700 2.70715e-06\\
710 3.02138e-06\\
720 3.36596e-06\\
730 3.7433e-06\\
740 4.15595e-06\\
750 4.60663e-06\\
760 5.09824e-06\\
770 5.63383e-06\\
780 6.21663e-06\\
790 6.85008e-06\\
800 7.53777e-06\\
810 8.28352e-06\\
820 9.09133e-06\\
830 9.96543e-06\\
840 1.09102e-05\\
850 1.19304e-05\\
860 1.30307e-05\\
870 1.42164e-05\\
880 1.54927e-05\\
890 1.6865e-05\\
900 1.83393e-05\\
910 1.99215e-05\\
920 2.16178e-05\\
930 2.34347e-05\\
940 2.53788e-05\\
950 2.7457e-05\\
960 2.96764e-05\\
970 3.20444e-05\\
980 3.45685e-05\\
990 3.72563e-05\\
1000 4.01159e-05\\
1010 4.31552e-05\\
1020 4.63826e-05\\
1030 4.98064e-05\\
1040 5.34352e-05\\
1050 5.72776e-05\\
1060 6.13423e-05\\
1070 6.56381e-05\\
1080 7.01741e-05\\
1090 7.49589e-05\\
1100 8.00017e-05\\
1110 8.53112e-05\\
1120 9.08964e-05\\
1130 9.67659e-05\\
1140 0.000102929\\
1150 0.000109393\\
1160 0.000116167\\
1170 0.000123259\\
1180 0.000130677\\
1190 0.000138429\\
1200 0.000146521\\
1210 0.000154961\\
1220 0.000163754\\
1230 0.000172908\\
1240 0.000182428\\
1250 0.000192318\\
1260 0.000202582\\
1270 0.000213225\\
1280 0.00022425\\
1290 0.000235658\\
1300 0.000247452\\
1310 0.000259632\\
1320 0.000272198\\
1330 0.000285148\\
1340 0.000298481\\
1350 0.000312194\\
1360 0.000326283\\
1370 0.000340742\\
1380 0.000355566\\
1390 0.000370747\\
1400 0.000386277\\
1410 0.000402147\\
1420 0.000418345\\
1430 0.00043486\\
1440 0.000451678\\
1450 0.000468785\\
1460 0.000486166\\
1470 0.000503803\\
1480 0.000521679\\
1490 0.000539774\\
1500 0.000558068\\
1510 0.000576539\\
1520 0.000595165\\
1530 0.000613921\\
1540 0.000632782\\
1550 0.000651723\\
1560 0.000670715\\
1570 0.000689732\\
1580 0.000708745\\
1590 0.000727723\\
1600 0.000746636\\
1610 0.000765453\\
1620 0.000784142\\
1630 0.00080267\\
1640 0.000821006\\
1650 0.000839116\\
1660 0.000856966\\
1670 0.000874522\\
1680 0.000891752\\
1690 0.000908621\\
1700 0.000925097\\
1710 0.000941145\\
1720 0.000956732\\
1730 0.000971828\\
1740 0.000986398\\
1750 0.00100041\\
1760 0.00101384\\
1770 0.00102666\\
1780 0.00103882\\
1790 0.00105032\\
1800 0.00106112\\
1810 0.0010712\\
1820 0.00108053\\
1830 0.00108909\\
1840 0.00109686\\
1850 0.00110382\\
1860 0.00110996\\
1870 0.00111526\\
1880 0.0011197\\
1890 0.00112328\\
1900 0.00112598\\
1910 0.0011278\\
1920 0.00112873\\
1930 0.00112877\\
1940 0.00112791\\
1950 0.00112616\\
1960 0.00112352\\
1970 0.00111999\\
1980 0.00111559\\
1990 0.00111031\\
2000 0.00110418\\
2010 0.0010972\\
2020 0.00108939\\
2030 0.00108076\\
2040 0.00107134\\
2050 0.00106114\\
2060 0.00105019\\
2070 0.00103851\\
2080 0.00102612\\
2090 0.00101306\\
2100 0.000999349\\
2110 0.000985017\\
2120 0.000970095\\
2130 0.000954615\\
2140 0.000938608\\
2150 0.000922109\\
2160 0.000905152\\
2170 0.00088777\\
2180 0.000869999\\
2190 0.000851874\\
2200 0.000833431\\
2210 0.000814705\\
2220 0.000795733\\
2230 0.000776549\\
2240 0.000757189\\
2250 0.000737688\\
2260 0.000718081\\
2270 0.000698401\\
2280 0.000678683\\
2290 0.000658958\\
2300 0.000639259\\
2310 0.000619617\\
2320 0.000600062\\
2330 0.000580622\\
2340 0.000561326\\
2350 0.000542201\\
2360 0.000523271\\
2370 0.000504562\\
2380 0.000486096\\
2390 0.000467894\\
2400 0.000449978\\
2410 0.000432366\\
2420 0.000415075\\
2430 0.000398121\\
2440 0.00038152\\
2450 0.000365284\\
2460 0.000349425\\
2470 0.000333954\\
2480 0.000318881\\
2490 0.000304212\\
2500 0.000289954\\
2510 0.000276112\\
2520 0.000262691\\
2530 0.000249693\\
2540 0.00023712\\
2550 0.000224971\\
2560 0.000213248\\
2570 0.000201947\\
2580 0.000191067\\
2590 0.000180603\\
2600 0.000170552\\
2610 0.000160909\\
2620 0.000151667\\
2630 0.00014282\\
2640 0.000134361\\
2650 0.000126282\\
2660 0.000118574\\
2670 0.00011123\\
2680 0.000104239\\
2690 9.75934e-05\\
2700 9.12819e-05\\
2710 8.52949e-05\\
2720 7.96223e-05\\
2730 7.42535e-05\\
2740 6.91781e-05\\
2750 6.43855e-05\\
2760 5.9865e-05\\
2770 5.5606e-05\\
2780 5.1598e-05\\
2790 4.78305e-05\\
2800 4.4293e-05\\
2810 4.09752e-05\\
2820 3.78672e-05\\
2830 3.49588e-05\\
2840 3.22405e-05\\
2850 2.97027e-05\\
2860 2.73361e-05\\
2870 2.51317e-05\\
2880 2.30808e-05\\
2890 2.11748e-05\\
2900 1.94056e-05\\
2910 1.77653e-05\\
2920 1.62462e-05\\
2930 1.48409e-05\\
2940 1.35426e-05\\
2950 1.23444e-05\\
2960 1.124e-05\\
2970 1.02231e-05\\
2980 9.28794e-06\\
2990 8.42899e-06\\
3000 7.64096e-06\\
3010 6.91886e-06\\
3020 6.25794e-06\\
3030 5.65376e-06\\
3040 5.10211e-06\\
3050 4.59902e-06\\
3060 4.14078e-06\\
3070 3.7239e-06\\
3080 3.3451e-06\\
3090 3.00133e-06\\
3100 2.68973e-06\\
3110 2.40764e-06\\
3120 2.15257e-06\\
3130 1.92224e-06\\
3140 1.71449e-06\\
3150 1.52736e-06\\
3160 1.359e-06\\
3170 1.20772e-06\\
3180 1.07197e-06\\
3190 9.50301e-07\\
3200 8.41399e-07\\
3210 7.44047e-07\\
3220 6.57133e-07\\
3230 5.79639e-07\\
3240 5.10635e-07\\
3250 4.4927e-07\\
3260 3.94772e-07\\
3270 3.46435e-07\\
3280 3.03622e-07\\
3290 2.65751e-07\\
3300 2.32297e-07\\
3310 2.02785e-07\\
3320 1.76786e-07\\
3330 1.53913e-07\\
3340 1.33819e-07\\
3350 1.16189e-07\\
3360 1.00744e-07\\
3370 8.72313e-08\\
3380 7.54262e-08\\
3390 6.51275e-08\\
3400 5.61558e-08\\
3410 4.83513e-08\\
3420 4.15721e-08\\
3430 3.56919e-08\\
3440 3.05991e-08\\
3450 2.61947e-08\\
3460 2.23913e-08\\
3470 1.91119e-08\\
3480 1.62884e-08\\
3490 1.38612e-08\\
3500 1.17778e-08\\
3510 9.99232e-09\\
3520 8.46448e-09\\
3530 7.15914e-09\\
3540 6.04565e-09\\
3550 5.09732e-09\\
3560 4.29093e-09\\
3570 3.60634e-09\\
3580 3.02608e-09\\
3590 2.53507e-09\\
3600 2.12024e-09\\
3610 1.77037e-09\\
3620 1.47577e-09\\
3630 1.22813e-09\\
3640 1.02031e-09\\
3650 8.46213e-10\\
3660 7.00611e-10\\
3670 5.79052e-10\\
3680 4.77745e-10\\
3690 3.93465e-10\\
3700 3.23473e-10\\
3710 2.65453e-10\\
3720 2.17443e-10\\
3730 1.7779e-10\\
3740 1.45098e-10\\
3750 1.18196e-10\\
3760 9.60994e-11\\
3770 7.79849e-11\\
3780 6.3163e-11\\
3790 5.10586e-11\\
3800 4.11927e-11\\
3810 3.31672e-11\\
3820 2.66517e-11\\
3830 2.13727e-11\\
3840 1.71042e-11\\
3850 1.36599e-11\\
3860 1.08863e-11\\
3870 8.65759e-12\\
3880 6.8704e-12\\
3890 5.44035e-12\\
3900 4.29854e-12\\
3910 3.38886e-12\\
3920 2.66571e-12\\
3930 2.09213e-12\\
3940 1.63821e-12\\
3950 1.2798e-12\\
3960 9.97461e-13\\
3970 7.75562e-13\\
3980 6.01579e-13\\
3990 4.65491e-13\\
4000 3.593e-13\\
4010 2.76643e-13\\
4020 2.12462e-13\\
4030 1.62753e-13\\
4040 1.24351e-13\\
4050 9.47599e-14\\
4060 7.2018e-14\\
4070 5.4586e-14\\
4080 4.126e-14\\
4090 3.11006e-14\\
4100 2.33766e-14\\
4110 1.75206e-14\\
4120 1.30934e-14\\
4130 9.75611e-15\\
4140 7.24766e-15\\
4150 5.3678e-15\\
4160 3.96327e-15\\
4170 2.91706e-15\\
4180 2.14019e-15\\
4190 1.56513e-15\\
4200 1.14081e-15\\
4210 8.28749e-16\\
4220 5.99998e-16\\
4230 4.32882e-16\\
4240 3.1121e-16\\
4250 2.22934e-16\\
4260 1.59114e-16\\
4270 1.13141e-16\\
4280 8.01461e-17\\
4290 5.65537e-17\\
4300 3.97487e-17\\
4310 2.7825e-17\\
4320 1.93983e-17\\
4330 1.34669e-17\\
4340 9.30917e-18\\
4350 6.40699e-18\\
4360 4.3899e-18\\
4370 2.99413e-18\\
4380 2.03261e-18\\
4390 1.37329e-18\\
4400 9.23301e-19\\
4410 6.17655e-19\\
4420 4.11072e-19\\
4430 2.72146e-19\\
4440 1.79201e-19\\
4450 1.17347e-19\\
4460 7.64062e-20\\
4470 4.94592e-20\\
4480 3.1824e-20\\
4490 2.03505e-20\\
4500 1.2931e-20\\
4510 8.1628e-21\\
4520 5.11811e-21\\
4530 3.18678e-21\\
4540 1.96999e-21\\
4550 1.20878e-21\\
4560 7.3601e-22\\
4570 4.44591e-22\\
4580 2.66348e-22\\
4590 1.58204e-22\\
4600 9.31373e-23\\
4610 5.43264e-23\\
4620 3.13846e-23\\
4630 1.79499e-23\\
4640 1.01592e-23\\
4650 5.68723e-24\\
4660 3.14749e-24\\
4670 1.72111e-24\\
4680 9.29324e-25\\
4690 4.95171e-25\\
4700 2.6017e-25\\
4710 1.34687e-25\\
4720 6.86402e-26\\
4730 3.44028e-26\\
4740 1.69394e-26\\
4750 8.18401e-27\\
4760 3.8744e-27\\
4770 1.79451e-27\\
4780 8.11755e-28\\
4790 3.57909e-28\\
4800 1.53456e-28\\
4810 6.38089e-29\\
4820 2.56502e-29\\
4830 9.93051e-30\\
4840 3.68596e-30\\
4850 1.30441e-30\\
4860 4.37073e-31\\
4870 1.37452e-31\\
4880 4.01064e-32\\
4890 1.06908e-32\\
4900 2.54711e-33\\
4910 5.25053e-34\\
4920 8.88517e-35\\
4930 1.12086e-35\\
4940 8.4654e-37\\
4950 2.27255e-38\\
}; \addlegendentry{$s=0.012$}
\end{axis}
\end{tikzpicture}
\caption{The tilted laws $\mathbb P^{(s)}(J=j)\propto b_{100}(j)e^{sj}$ (plotted at every tenth $j$). Tilting moves
the peak to any prescribed area (here $j=358,656,932,1925$). Near its peak a tilted law changes by the factor
$e^{s}b_n(j+1)/b_n(j)$ from $j$ to $j+1$; showing that this factor is $1+o(s)$ fixes the sign of
$b_n(j+1)-b_n(j)$, which is the form every range of the proof takes.}\label{fig:tilt}
\end{figure}

The elementary steps are formalised in Lean~4 with Mathlib: the double counting, the injection for the tail, the
positivity of $b_n$, the path expansion of Lemma~\ref{lem:jacobi}(b), the whole of the characteristic-function
bound of Theorem~\ref{thm:cf}, every lemma of Section~\ref{sec:large} except the Fourier smoothing
Lemma~\ref{lem:smoothing}, in the finite forms that the proofs use (the identity for the infinite walk in
Lemma~\ref{lem:survival}(a) is not formalised; Theorem~\ref{thm:large} itself, which combines the lemmas with
Lemma~\ref{lem:smoothing}, is not), and the order-theoretic step of the proof of Theorem~\ref{thm:main}. Appendix~\ref{app:lean} lists them.

\section{Notation and two exact identities}\label{sec:prelim}

Throughout, $N=\binom n2$, a Dyck path is the word $U_1\cdots U_{2n}$ of its steps ($U_k=1$ for an up step,
$0$ for a down step), $X_k=2U_k-1$ and $S_k=X_1+\dots+X_k$. The area is
\[
  J=\tfrac12\Big(\sum_{k=1}^{2n}S_k-n\Big)\in\{0,\dots,N\}.
\]
We write $\mathbb P$, $\mathbb E$ for the uniform measure on Dyck paths of semilength $n$, $M=\max_kS_k$ for the
maximal height, and $C_n=\frac1{n+1}\binom{2n}{n}$ for their number. The letters $c,C$ denote positive absolute
constants whose values may change from line to line; numbered constants keep their value.

\subsection{The area through the positions of the up steps}
Since $\sum_kS_k=\sum_k(2n+1-k)X_k$, on words with exactly $n$ up steps
\begin{equation}\label{eq:area-W}
  J=n^2-W,\qquad W:=\sum_{k=1}^{2n}k\,U_k .
\end{equation}
So the area is a linear function of the up-step positions, the starting point of the product law below.

\subsection{The product law}\label{sec:product}
Fix $s\in\mathbb R$, put $h=n+\frac12$ and let $U_1,\dots,U_{2n}$ be independent with
\[
  \mathbb P_s(U_k=1)=p_k:=\frac1{1+e^{s(k-h)}} .
\]
Then for every word $u$ with exactly $n$ up steps,
\begin{equation}\label{eq:product}
  \mathbb P_s(U=u)=Z_s\,e^{s(J(u)+n/2)},\qquad Z_s=\prod_{k=1}^{2n}(1-p_k),
\end{equation}
because $p_k/(1-p_k)=e^{-s(k-h)}$ and $\sum_ku_k(k-h)=W-nh$. Consequently, for any set $\mathcal A$ of words
with $n$ up steps (in particular the Dyck paths),
\begin{equation}\label{eq:ratio}
  \frac{\mathbb P_s(U\in\mathcal A,\ C=n,\ J=j+1)}{\mathbb P_s(U\in\mathcal A,\ C=n,\ J=j)}
  =e^{s}\,\frac{\#\{u\in\mathcal A:J(u)=j+1\}}{\#\{u\in\mathcal A:J(u)=j\}},
\end{equation}
where $C=\sum_kU_k$. For $s>0$ the law $\mathbb P_s$ favours early up steps, that is large area, and
\eqref{eq:ratio} turns the question "is $b_n(j+1)<b_n(j)$" into "is the $\mathbb P_s$-probability of
$\{\text{Dyck},J=j+1\}$ less than $e^s$ times that of $\{\text{Dyck},J=j\}$". This is used in
Section~\ref{sec:large}. Identities \eqref{eq:area-W}--\eqref{eq:ratio} are formalised (file
\texttt{ProductLaw}).

\subsection{Generating function and tilts}
$B_n(q)=\sum_jb_n(j)q^j$ satisfies the Carlitz--Riordan functional equation of Section~\ref{sec:intro}. For the
small-area side we use $q=e^{-s}$ with $s>0$ and the tilted law $\mathbb P^{(-s)}(P)\propto e^{-sJ(P)}$; the
large-area side uses $e^{+sJ}$. For $n\ge2$ the tilted mean $M_n(s)$, the mean of $J$ under the law proportional to
$e^{sJ}$ ($s\in\mathbb R$; negative $s$ is the small-area tilt), is a continuous strictly increasing function of $s$:
its derivative is the variance of $J$, which is positive because $J$ is not constant for $n\ge2$. (For $n\le1$ the
area is identically $0$.) "$j$ at the saddle" means $|j-M_n(s)|\le1$. Section~\ref{sec:linear-fixed} introduces the transfer
(Jacobi) operator for the small-area tilt.


\section{A uniform bound for the characteristic function of the area}\label{sec:cf}

Write $\gamma_n(\theta):=\mathbb E\,e^{i\theta J}=B_n(e^{i\theta})/C_n$ for the characteristic function of the area
of a uniform Dyck path of semilength $n$.

\begin{theorem}\label{thm:cf}
There are constants $C_1\ge1$ and $c_1>0$ such that for all $n\ge1$ and $|\theta|\le\pi$,
\[
  |\gamma_n(\theta)|\le C_1\exp\big(-c_1n|\theta|^{2/3}\big).
\]
The proof below gives $C_1=2^{25}$ and $c_1=2^{-805306718}$.
\end{theorem}

The exponent $2/3$ is the natural one: in the scaled variable $t=\theta n^{3/2}$ the bound reads
$C_1e^{-c_1|t|^{2/3}}$, uniformly over the whole range $|t|\le\pi n^{3/2}$. The constants are extremely poor; they
show only that the theorem is effective. The proof has three ingredients: a family of commuting involutions
that exchange the two halves of a block of steps (Lemma~\ref{lem:swap}); a comparison of the first half of a
Dyck path with the walk conditioned to stay nonnegative (Lemma~\ref{lem:Q}); and a tube estimate for simple
random walk bridges (Proposition~\ref{prop:tube}), proved by reflection and chunking from the binomial estimates
of Section~\ref{sec:cf-binomial}.

\subsection{Binomial and bridge estimates}\label{sec:cf-binomial}
Let $(S_k)$ be simple random walk from $0$ (independent steps $\pm1$ with probability $\frac12$). For integers
$m\ge0$ and $d$, call $d$ \emph{attainable} for $m$ if $|d|\le m$ and $m+d$ is even, and put
\[
  p_m(d):=\mathbb P(S_m=d)=2^{-m}\binom{m}{(m+d)/2}\quad\text{if $d$ is attainable},
\]
and $p_m(d):=0$ otherwise.

\begin{lemma}\label{lem:binom}
\textup{(a)} For $m\ge1$ and every integer $d$, $p_m(d)\le\sqrt{2/m}$.
\textup{(b)} For $s\ge0$, $\binom{2s}{s}4^{-s}\le(s+1)^{-1/2}$; for $m\ge1$, $p_m(m-2\lfloor m/2\rfloor)\ge\frac1{2\sqrt m}$
\textup{(}the central probability\textup{)}; in particular $p_{2n}(0)\ge\frac1{2\sqrt{2n}}$.
\textup{(c)} Let $D\ge0$, $m\ge16(D+2)^2$, and let $d$ be attainable for $m$ with $|d|\le D\sqrt m$. Then
$p_m(d)\ge\frac14e^{-D^2}/\sqrt m$.
\textup{(d)} If $0\le u\le v$ are both attainable for $m$, then $p_m(v)/p_m(u)\le\exp\big(-\frac{v^2-u^2}{2(m+1)}\big)$.
\end{lemma}
(formalised: \texttt{BinomBounds}; (a), (c), (d) are its theorems \texttt{p\_le\_sqrt}, \texttt{p\_ge},
\texttt{p\_ratio\_le}, and (b) its lemmas \texttt{c\_sq\_le}, \texttt{mode\_ge}.)

\begin{proof}
Let $c_s:=\binom{2s}s4^{-s}$, so $c_0=1$ and $c_{s+1}=c_s\frac{2s+1}{2s+2}$.

(b) By induction, $c_s^2\le\frac1{s+1}$ implies $c_{s+1}^2\le\frac{(2s+1)^2}{4(s+1)^3}\le\frac1{s+2}$, the last step
being $(2s+1)^2(s+2)\le4(s+1)^3$, i.e. $4s^3+12s^2+9s+2\le4s^3+12s^2+12s+4$. Similarly $c_s^2\ge\frac1{4s}$ for
$s\ge1$: it holds at $s=1$ ($c_1=\frac12$) and $c_s^2\ge\frac1{4s}$ implies
$c_{s+1}^2\ge\frac{(2s+1)^2}{16s(s+1)^2}\ge\frac1{4(s+1)}$ since $(2s+1)^2\ge4s(s+1)$. The central probability is
$c_s$ for $m=2s$ and $\binom{2s+1}{s}2^{-2s-1}=c_{s+1}$ for $m=2s+1$ (because
$\binom{2s+2}{s+1}=2\binom{2s+1}s$); in both cases it is at least $\frac1{2\sqrt m}$.

(a) Every binomial coefficient $\binom mk$ is at most $\binom m{\lfloor m/2\rfloor}$, so $p_m(d)\le c_s\le(s+1)^{-1/2}\le
\sqrt{2/m}$ for $m=2s\ge2$, and $p_m(d)\le c_{s+1}\le(s+2)^{-1/2}\le\sqrt{2/(2s+1)}$ for $m=2s+1$.

(d) For attainable $u\ge0$ with $u+2\le m$, $p_m(u+2)/p_m(u)=\frac{m-u}{m+u+2}=\frac{1-z}{1+z}$ with
$z=\frac{u+1}{m+1}\in[0,1)$. Since $\log\frac{1+z}{1-z}=2\sum_{k\ge0}\frac{z^{2k+1}}{2k+1}\ge2z$, each such ratio is at
most $e^{-2z}$. Multiplying over $u,u+2,\dots,v-2$ and using
$\sum 4(u'+1)=v^2-u^2$ over this progression gives (d).

(c) By the symmetry $p_m(-d)=p_m(d)$ we may assume $d\ge0$. Let $d_0\in\{0,1\}$ have the parity of $m$; by (b),
$p_m(d_0)\ge\frac1{2\sqrt m}$. For $u=d_0,d_0+2,\dots,d-2$ we have $z=\frac{u+1}{m+1}\le\frac{d}{m}\le\frac D{\sqrt m}\le\frac14$
(as $\sqrt m\ge4(D+2)$), and for $0\le z\le\frac12$, $\frac{1-z}{1+z}\ge e^{-4z}$ (because $e^{4z}\ge1+4z$ and
$(1+4z)(1-z)\ge1+z$). Multiplying as in (d),
$p_m(d)\ge p_m(d_0)\exp\big(-\frac{d^2-d_0^2}{m+1}\big)\ge\frac1{2\sqrt m}e^{-d^2/m}\ge\frac1{2\sqrt m}e^{-D^2}$.
\end{proof}

\begin{lemma}\label{lem:barrier}
Let $m\ge1$, $M\ge1$ and let $d$ be attainable for $m$.
\textup{(a)} If $d\le M-1$, the number of walks of length $m$ from $0$ to $d$ whose maximum is at least $M$ equals
the number of walks from $0$ to $2M-d$; so $\mathbb P(\max_{k\le m}S_k\ge M\mid S_m=d)=p_m(2M-d)/p_m(d)$.
\textup{(b)} If $2|d|\le M$, then $\mathbb P\big(\max_{k\le m}|S_k|\ge M\ \big|\ S_m=d\big)\le2\exp\big(-\frac{M^2}{m+1}\big)$.
\end{lemma}
(formalised: \texttt{BridgeReflection}, theorem \texttt{hit\_count}, for (a) in count form; \texttt{TwoBarrier},
theorems \texttt{two\_barrier\_count} and \texttt{two\_barrier}, for (b) in count and probability form.)

\begin{proof}
(a) Reflecting the part of the walk after its first visit to $M$ is a bijection between walks to $d$ that reach $M$
and walks to $2M-d$ (every walk to $2M-d>M-1$ reaches $M$).
(b) By (a) and the union bound over the barriers $M$ and $-M$ (the second by the symmetry $S\mapsto-S$), the
probability is at most $\big(p_m(2M-d)+p_m(2M+d)\big)/p_m(d)$. Since $2M-d\ge|d|\ge0$ and
$(2M-d)^2-d^2=4M(M-d)\ge2M^2$, Lemma~\ref{lem:binom}(d) (with $u=|d|$, using $p_m(d)=p_m(|d|)$; if $2M-d$ is not attainable the left side is $0$) gives $p_m(2M-d)/p_m(d)\le e^{-M^2/(m+1)}$, and likewise with $-d$.
\end{proof}

\subsection{A tube estimate for bridges}\label{sec:cf-tube}

\begin{proposition}\label{prop:tube}
Let $K\ge0$ and $0<\rho\le1$, and put
\[
\begin{gathered}
  \epsilon:=\rho/64,\qquad r:=\Big\lceil\max\Big\{\frac{1024}{\rho^2},\frac{64K}\rho,2\Big\}\Big\rceil,\\
  D:=\Big(\frac{2K}r+2\epsilon\Big)\sqrt{2r},\qquad c_D:=\tfrac14e^{-D^2}.
\end{gathered}
\]
For every integer $L\ge L_T:=\lceil\max\{2r,\,64/\rho^2,\,4/\epsilon^2,\,32r(D+2)^2\}\rceil$ and every $x$ attainable for
$L$ with $|x|\le K\sqrt L$,
\[
  \mathbb P\Big(\max_{0\le k\le L}\big|S_k-\tfrac{kx}L\big|\le\rho\sqrt L\ \Big|\ S_L=x\Big)\ge
  \tau(K,\rho):=\frac1{\sqrt2}\Big(\frac\epsilon2\Big)^{r-1}\Big(\frac{c_D}2\Big)^r .
\]
\end{proposition}

\begin{proof}
Split $\{1,\dots,L\}$ into $r$ consecutive chunks with lengths $m_1,\dots,m_r$ differing by at most one, and let
$t_i=m_1+\dots+m_i$. As $L\ge2r$, $L/(2r)\le m_i\le2L/r$. For $1\le i\le r-1$ choose integers $y_i\equiv t_i\pmod2$ with
$|y_i-xt_i/L|\le\epsilon\sqrt L$, and put $y_0=0$, $y_r=x$. Since $\epsilon\sqrt L\ge2$, there are at least
$\epsilon\sqrt L/2$ choices for each $y_i$. The chunk displacements $d_i=y_i-y_{i-1}$ satisfy
$|d_i|\le(2K/r+2\epsilon)\sqrt L\le D\sqrt{m_i}$ (using $L\le2rm_i$) and $|d_i|\le\rho\sqrt L/16$ (using
$2K/r\le\rho/32$ and $2\epsilon=\rho/32$); $d_i$ is attainable for $m_i$ by parity and because $|d_i|\le D\sqrt{m_i}\le
m_i/4$ (as $m_i\ge L/(2r)\ge16(D+2)^2$).

Let $M:=\lfloor\rho\sqrt L/4\rfloor$. Since $\rho\sqrt L\ge8$, $M\ge\rho\sqrt L/8$, so $2|d_i|\le M$, and
$M^2/(m_i+1)\ge(\rho^2L/64)/(3L/r)=\rho^2r/192\ge16/3$. By Lemma~\ref{lem:barrier}(b), a walk of length $m_i$
conditioned to end at $d_i$ stays in $[-(M-1),M-1]$ with probability at least $1-2e^{-16/3}>\frac12$. By
Lemma~\ref{lem:binom}(c), $p_{m_i}(d_i)\ge c_D/\sqrt{m_i}\ge c_D/\sqrt L$.

Consider the event that $S_{t_i}=y_i$ for all $i$ and that, in each chunk, $|S_k-S_{t_{i-1}}|\le M-1$. On it, for
$t_{i-1}\le k\le t_i$,
\[
  \big|S_k-\tfrac{kx}L\big|\le\big|y_{i-1}-\tfrac{t_{i-1}x}L\big|+M+\tfrac{(k-t_{i-1})|x|}L\le
  \epsilon\sqrt L+\tfrac{\rho\sqrt L}4+\tfrac{2K\sqrt L}r\le\tfrac{19}{64}\rho\sqrt L,
\]
so the tube event holds. The chunks have independent increments, so this event has probability at least
$\prod_i\frac12p_{m_i}(d_i)\ge(c_D/(2\sqrt L))^r$; distinct sequences $(y_i)$ give disjoint events. Summing over
the at least $(\epsilon\sqrt L/2)^{r-1}$ sequences, the tube event together with $S_L=x$ has probability at least
$(\epsilon/2)^{r-1}(c_D/2)^r/\sqrt L$. Dividing by $p_L(x)\le\sqrt{2/L}$ (Lemma~\ref{lem:binom}(a)) proves the claim.
\end{proof}

\subsection{The swap involutions}\label{sec:cf-swap}
Fix $L\ge1$ and let $m_1:=\lfloor n/(2L)\rfloor$. For $1\le b\le m_1$, block $b$ is the time interval
$[2L(b-1),2Lb]$; it lies in $[0,n]$. Its two \emph{halves} are its first $L$ and its last $L$ steps, with
increments $x_1,x_2$; we write $e_b:=|x_1-x_2|/2$ and $H_b:=S_{2Lb}$ ($H_0=0$).

\begin{lemma}\label{lem:swap}
Exchanging the two halves of block $b$ changes $J$ by $w_b:=L(x_2-x_1)/2\in\mathbb Z$ and leaves all heights
outside the block unchanged. Call $b$ \emph{swappable} (for a Dyck path) if the exchanged path is nonnegative. Then
for every real $\theta$,
\begin{equation}\label{eq:swap}
  |\gamma_n(\theta)|\le\mathbb E\prod_{b\ \mathrm{swappable}}\big|\cos(\theta Le_b/2)\big| .
\end{equation}
\end{lemma}

\begin{proof}
Let $h$ be the height at the start of the block and $P_1,P_2$ the half-paths measured from their own starting
points. The sum of the heights inside the block is $2Lh+\sum P_1+Lx_1+\sum P_2$ before the exchange and
$2Lh+\sum P_2+Lx_2+\sum P_1$ after it; heights after the block are unchanged because $x_1+x_2$ is. So
$\sum_kS_k$ changes by $L(x_2-x_1)$ and $J$ by $w_b$, an integer since $x_1\equiv x_2\equiv L\pmod2$.

Let $\sigma_b$ map a Dyck path to its exchanged path if $b$ is swappable and fix it otherwise. Each $\sigma_b$ is an
involution of the set of Dyck paths (the condition "both orders are nonnegative" is symmetric), the $\sigma_b$
commute, and swappability of $b$ is not changed by any $\sigma_{b'}$ (for $b'\ne b$ nothing in block $b$, nor its
starting height, changes). Hence $G=(\mathbb Z/2)^{m_1}$ acts on Dyck paths and the uniform measure is
$G$-invariant. Since the changes $w_b$ add over blocks and $w_b$ changes sign under $\sigma_b$,
\[
  \gamma_n(\theta)=\mathbb E\Big[\frac1{|G|}\sum_{g\in G}e^{i\theta J(gS)}\Big]
  =\mathbb E\Big[e^{i\theta J(S)}\prod_{b\ \mathrm{swappable}}\frac{1+e^{i\theta w_b}}2\Big],
\]
and $|1+e^{i\varphi}|/2=|\cos(\varphi/2)|$ with $|\theta w_b|/2=\theta Le_b/2$.
\end{proof}

\subsection{Comparison with the walk conditioned to stay nonnegative}
Let $\mathbb Q_v$ be the law of the Markov chain on $\{0,1,2,\dots\}$ started at $v$ with transition probabilities
$q(h,h+1)=\frac{h+2}{2(h+1)}$, $q(h,h-1)=\frac h{2(h+1)}$. The product of transition probabilities telescopes: a
nonnegative path $w$ of $k$ steps from $v$ has
\begin{equation}\label{eq:Q-telescope}
  \mathbb Q_v(w)=2^{-k}\,\frac{w_k+1}{v+1}.
\end{equation}

\begin{lemma}\label{lem:Q}
Let $\mathbb P$ be the uniform measure on Dyck paths of semilength $n$, and write $\mathbb Q=\mathbb Q_0$.
\textup{(a)} For every event $E$ depending only on $S_0,\dots,S_n$, $\mathbb P(E)\le8\,\mathbb Q(E)$.
\textup{(b)} For every even $v\ge0$, $L\ge1$ and $y>0$, $\mathbb Q_v(S_{2L}<y)\le(y+1)/\sqrt{L+1}$.
\textup{(c)} For $a>0$, $A>0$, $L\ge1$ and every $v\ge a\sqrt L$,
$\mathbb Q_v(|S_{2L}-v|>A\sqrt L)\le\sqrt{4+8/a^2}\,e^{-A^2/8}$.
\end{lemma}

\begin{proof}
(a) Let $w$ be a nonnegative path of $n$ steps from $0$ ending at $v$. The number of nonnegative paths of $n$ steps
from $v$ to $0$ is, by reversal and the reflection count of Lemma~\ref{lem:barrier}(a) at the barrier $-1$,
$\binom n{(n+v)/2}-\binom n{(n+v)/2+1}=\frac{v+1}{n+1}\binom{n+1}{(n-v)/2}$. Hence
$\mathbb P(S_{[0,n]}=w)=\frac{v+1}{(n+1)C_n}\binom{n+1}{(n-v)/2}$, and with \eqref{eq:Q-telescope} and
$C_n=\binom{2n}n/(n+1)$,
\[
  \frac{\mathbb P(S_{[0,n]}=w)}{\mathbb Q(w)}=\frac{2^n\binom{n+1}{(n-v)/2}}{\binom{2n}n}
  =\frac{2\,p_{n+1}(v+1)}{p_{2n}(0)}\le\frac{2\sqrt{2/(n+1)}}{1/(2\sqrt{2n})}\le8,
\]
by Lemma~\ref{lem:binom}(a),(b). Sum over $w\in E$.

(b) Let $f_k(v):=\mathbb Q_v(S_k<y)$. Then $f_{k+1}(v)=q(v,v+1)f_k(v+1)+q(v,v-1)f_k(v-1)$, and induction on $k$
gives $f_k(v+2)\le f_k(v)$ for $v\ge0$: $f_{k+1}(v+2)$ averages $f_k(v+3)\le f_k(v+1)$ and $f_k(v+1)$, while
$f_{k+1}(v)$ averages $f_k(v+1)$ and $f_k(v-1)\ge f_k(v+1)$ (at $v=0$ only $f_k(1)$ occurs). So it suffices to take $v=0$. By \eqref{eq:Q-telescope},
$\mathbb Q_0(S_{2L}<y)\le(y+1)4^{-L}\,\#\{\text{nonnegative paths of }2L\text{ steps from }0\}$. That number is
$\sum_{g\ge0}\big(\binom{2L}{L+g}-\binom{2L}{L+g+1}\big)=\binom{2L}L$, and $\binom{2L}L4^{-L}\le(L+1)^{-1/2}$ by
Lemma~\ref{lem:binom}(b).

(c) For a nonnegative path of $2L$ steps from $v$ with displacement $X$, \eqref{eq:Q-telescope} gives
$\mathbb Q_v(w)=2^{-2L}(1+X/(v+1))\le2^{-2L}(1+|X|/(a\sqrt L))$. So, with $X$ now the displacement of simple random
walk over $2L$ steps, the probability is at most
$\mathbb E[(1+|X|/(a\sqrt L))\mathbf 1\{|X|>A\sqrt L\}]\le\|1+|X|/(a\sqrt L)\|_2\,\mathbb P(|X|>A\sqrt L)^{1/2}$ by
Cauchy--Schwarz. Here $(1+u)^2\le2+2u^2$ and $\mathbb EX^2=2L$ give $\|1+|X|/(a\sqrt L)\|_2^2\le2+4/a^2$, and $\mathbb Ee^{tX}=(\cosh t)^{2L}\le e^{Lt^2}$ gives
$\mathbb P(|X|>A\sqrt L)\le2e^{-A^2/4}$ (take $t=A/(2\sqrt L)$).
\end{proof}

From now on fix
\begin{equation}\label{eq:cf-constants}
  a=\tfrac1{64},\quad A=16,\quad\kappa=\tfrac a4=\tfrac1{256},\quad L_0=2^{34},\quad\theta_1=2^{-44},\quad r=2^{24}.
\end{equation}
A block $b$ ($1\le b\le m_1$) is \emph{nice} if $H_{b-1}\ge a\sqrt L$, $H_b\ge a\sqrt L$ and $|H_b-H_{b-1}|\le A\sqrt L$.

\begin{lemma}\label{lem:nice}
If $L\ge L_0$ and $m_1\ge16$, then $\mathbb P(\#\{\text{nice blocks}\}<m_1/2)\le16\,e^{-m_1/32}$.
\end{lemma}

\begin{proof}
For $2\le b\le m_1+1$ let $\mathrm{Low}_b=\{H_{b-1}<a\sqrt L\}$, and for $1\le b\le m_1$ let
$\mathrm{Jump}_b=\{H_{b-1}\ge a\sqrt L,\ |H_b-H_{b-1}|>A\sqrt L\}$. A block $b$ that is not nice has $b=1$ (as
$H_0=0$), or $\mathrm{Low}_b$, or $\mathrm{Low}_{b+1}$, or $\mathrm{Jump}_b$; so the number of non-nice blocks is at
most $2(1+\#\mathrm{Low})+\#\mathrm{Jump}$. Under $\mathbb Q$, by the Markov property and Lemma~\ref{lem:Q}(b) (the
heights $H_b$ are even), $\mathbb Q(\mathrm{Low}_b\mid S_0,\dots,S_{2L(b-2)})\le a+1/\sqrt L\le2a=\frac1{32}$; by
Lemma~\ref{lem:Q}(c), $\mathbb Q(\mathrm{Jump}_b\mid S_0,\dots,S_{2L(b-1)})\le\sqrt{4+2^{15}}\,e^{-32}<\frac1{32}$ (as
$182\cdot32<2^{13}<e^{32}$). For $m$ indicators whose conditional success probabilities given the past are at most
$p=\frac1{32}$, conditioning on the blocks one at a time gives $\mathbb E\,4^{\#\text{successes}}\le(1+3p)^m$, so by
Markov's inequality the probability of at least $m/8$ successes is at most
$(35/32)^m4^{-m/8}\le e^{3m/32-m/8}=e^{-m/32}$ (as $1+x\le e^x$ and $\log4>1$). Outside the two corresponding events, of total
$\mathbb Q$-probability at most $2e^{-m_1/32}$, the number of nice blocks is at least
$m_1-2(1+m_1/8)-m_1/8\ge m_1/2$. These events depend on $S_0,\dots,S_{2Lm_1}$ with $2Lm_1\le n$, so
Lemma~\ref{lem:Q}(a) completes the proof.
\end{proof}

\subsection{Useful blocks}
Call block $b$ \emph{useful} if it is swappable and $\kappa\sqrt L\le e_b\le2\kappa\sqrt L$.

\begin{lemma}\label{lem:useful}
Let $L\ge L_0$, and let $v,v'\ge a\sqrt L$ be even with $|v'-v|\le A\sqrt L$. A uniformly random nonnegative path of
$2L$ steps from $v$ to $v'$, regarded as a block, is useful with probability at least $p_1:=2^{-E}$, $E:=337+48r=805306705$.
\end{lemma}

\begin{proof}
Write $D'=v'-v$ (even). Consider the paths whose first-half increment $x$ satisfies $x\equiv L\pmod2$ and
$\kappa\sqrt L\le|x-D'/2|\le2\kappa\sqrt L$, and whose halves each stay within $a\sqrt L/2$ of their own chords. For
such a path $e_b=|x-D'/2|$, and both possible midpoints $v+x$ and $v+(D'-x)$ equal $\frac{v+v'}2\pm e_b\ge a\sqrt L-2\kappa\sqrt L
=a\sqrt L/2$. In either order each half joins two heights at least $a\sqrt L/2$ and deviates from its chord by at
most $a\sqrt L/2$, so it stays nonnegative; the path is nonnegative and the block is useful. The proportion of
these paths among nonnegative paths from $v$ to $v'$ is at least their proportion among all $2L$-step paths from
$v$ to $v'$, which is
\[
  \sum_x\frac{p_L(x)\,p_L(D'-x)}{p_{2L}(D')}\,\tau_x\,\tau_{D'-x},
\]
$\tau_y$ being the probability that an $L$-step bridge from $0$ to $y$ stays within $a\sqrt L/2$ of its chord. Now
$|x|,|D'-x|\le K\sqrt L$ with $K:=A/2+2\kappa=1025/128<9$. Apply Proposition~\ref{prop:tube} with this $K$ and
$\rho=a/2=1/128$: then $\epsilon=2^{-13}$, $r=\max\{2^{24},65600,2\}=2^{24}$, $\sqrt{2r}<6144$ and
$D<(18\cdot2^{-24}+2^{-12})\cdot6144<2$, so $c_D\ge e^{-4}/4>2^{-9}$; every threshold in $L_T$ is at most $2^{33}<L_0$,
and $\tau_y\ge2^{-1/2}(2^{-14})^{r-1}(2^{-10})^r\ge2^{-24r}$. By Lemma~\ref{lem:binom}(c) (with $D=K$, as
$L\ge16(K+2)^2$), $p_L(x),p_L(D'-x)\ge\frac14e^{-81}/\sqrt L\ge2^{-164}/\sqrt L$, and $p_{2L}(D')\le1/\sqrt L$ by
Lemma~\ref{lem:binom}(a). There are at least $\kappa\sqrt L-2\ge\kappa\sqrt L/2$ admissible $x$ (two intervals of
length $\kappa\sqrt L$, lattice spacing $2$, and $L\ge16/\kappa^2$). The sum is therefore at least
$\frac{\kappa\sqrt L}2\cdot\frac{2^{-328}}L\cdot\sqrt L\cdot2^{-48r}=2^{-9-328-48r}$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:cf}}
Since $J$ is integer-valued, $\gamma_n(-\theta)=\overline{\gamma_n(\theta)}$, and $\gamma_n(0)=1$; so let
$0<\theta\le\pi$. Put $c_1:=2^{-805306718}=2^{-(E+13)}$ and $C_1:=2^{25}$. If $n\theta^{2/3}<2^{12}$ the claim
holds because $|\gamma_n|\le1\le2^{25}e^{-c_12^{12}}$; assume $n\theta^{2/3}\ge2^{12}$.

\emph{Small frequencies, $0<\theta<\theta_1$.} Let $L:=\lceil(\kappa\theta)^{-2/3}\rceil$. Then $L\ge2^{104/3}>L_0$,
$L\le2(\kappa\theta)^{-2/3}$, and $u:=\theta\kappa L^{3/2}\in[1,2]$ (as $L\le(\kappa\theta)^{-2/3}(1+(\kappa\theta)^{2/3})$).
For a useful block, $\theta Le_b/2\in[u/2,u]\subset[\frac12,2]$, where $|\cos|\le\rho_0:=\cos\frac12$, and
$1-\rho_0\ge\frac1{16}$. Moreover, as $\kappa^{2/3}=2^{-16/3}$,
$m_1=\lfloor n/(2L)\rfloor\ge n(\kappa\theta)^{2/3}/4-1=2^{-22/3}n\theta^{2/3}-1$, which is at least $2^{14/3}-1>16$ because
$n\theta^{2/3}\ge2^{12}$, and at least $2^{-8}n\theta^{2/3}-1$.

Let $\mathcal S$ be the $\sigma$-field generated by $H_0,\dots,H_{m_1}$ and the path after time $2Lm_1$. Conditionally on
$\mathcal S$, the blocks $1,\dots,m_1$ are independent, block $b$ being a uniform nonnegative path from $H_{b-1}$ to
$H_b$ (the uniform measure on a product set). Niceness is $\mathcal S$-measurable, and usefulness of $b$ depends
only on block $b$. In \eqref{eq:swap} drop every factor except those of nice blocks, and bound the factor of a nice
block by $\rho_0$ if it is useful and by $1$ otherwise. By Lemma~\ref{lem:useful},
\[
\begin{aligned}
  |\gamma_n(\theta)|&\le\mathbb E\Big[\prod_{b\ \mathrm{nice}}\mathbb E\big[\rho_0^{\mathbf 1\{b\text{ useful}\}}\,\big|\,\mathcal S\big]\Big]\\
  &\le\mathbb E\big(1-p_1(1-\rho_0)\big)^{\#\mathrm{nice}}
  \le e^{-p_1m_1/32}+16e^{-m_1/32},
\end{aligned}
\]
using Lemma~\ref{lem:nice} for $m_1\ge16$. This is at most
\[
  17\exp(-2^{-(E+5)}m_1)\le34\exp(-2^{-(E+13)}n\theta^{2/3}),
\]
using $m_1\ge2^{-8}n\theta^{2/3}-1$.

\emph{Large frequencies, $\theta_1\le\theta\le\pi$.} Take $L=1$: the blocks are the $m=\lfloor n/2\rfloor$ pairs of steps in
$[0,n]$. A pair is swappable with $e_b=1$ when it is mixed (UD or DU) and starts at height at least $1$; its factor in
\eqref{eq:swap} is $|\cos(\theta/2)|\le\cos(\theta_1/2)\le1-\theta_1^2/16\le e^{-2^{-92}}$ (as
$\cos x\le1-x^2/2+5x^4/96$ for $|x|\le1$). We may assume $n\ge8$, since otherwise $n\theta^{2/3}<8\pi^{2/3}<2^{12}$.
Two counting bounds over the $4^n$ words of $2n$ steps take the place of a concentration inequality. Weighting each
mixed pair by $\frac12$, the words sum to $3^m2^{2n-2m}$; so at most $4^n2^{n/8}(3/4)^m\le4^n(27/32)^{n/8}\le4^ne^{-n/64}$
words have fewer than $n/8$ mixed pairs (as $m\ge3n/8$ and $\log(27/32)\le-5/32$). Weighting each pair that starts at
height $0$ by $2$, the nonnegative words sum to at most $4^n$, because from height $0$ only the two pairs that begin with
an up step stay nonnegative; so at most $4^n2^{-n/16}\le4^ne^{-n/64}$ nonnegative words have at least $n/16$ pairs
starting at height $0$. A Dyck path outside both sets has at least $n/16$ mixed pairs at positive height. Since
$C_n\ge4^n/(2\sqrt{2n}(n+1))$ (Lemma~\ref{lem:binom}(b)), the two sets have $\mathbb P$-probability at most
$4\sqrt{2n}(n+1)e^{-n/64}\le2^{19}e^{-n/128}$ (as $n^2e^{-n/128}\le2\cdot128^2$). Hence
\[
  |\gamma_n(\theta)|\le e^{-2^{-96}n}+2^{19}e^{-n/128}\le2^{20}e^{-2^{-98}n\theta^{2/3}},
\]
using $\theta^{2/3}\le\pi^{2/3}<4$. Both cases give $|\gamma_n(\theta)|\le C_1e^{-c_1n\theta^{2/3}}$.
\qed

The whole of Theorem~\ref{thm:cf} is formalised (Appendix~\ref{app:lean}): the Lean statement \texttt{cf\_bound} is
$\big|\sum_{P}e^{i\theta J(P)}\big|\le2^{25}e^{-c_1n|\theta|^{2/3}}C_n$ over Dyck words $P$ of semilength $n\ge1$, for
$|\theta|\le\pi$, and it depends only on the standard axioms of Lean's logic.

\section{Local limit theorem with derivatives and log-concavity in the bulk}\label{sec:bulk}

Put
\[
\begin{gathered}
  h:=\frac2{(2n)^{3/2}},\qquad X_n:=\frac{\sum_{k=1}^{2n}S_k}{(2n)^{3/2}}=\frac{2J+n}{(2n)^{3/2}},\\
  x_j:=\frac{2j+n}{(2n)^{3/2}},\qquad F_n(j):=\frac{b_n(j)}{C_nh}=\frac{\mathbb P(J=j)}h .
\end{gathered}
\]
We set $b_n(j):=0$ for $j\notin[0,N]$, so $F_n$ is defined on all of $\mathbb Z$.
Thus $X_n$ lives on the lattice $\{x_j\}$ of spacing $h$, and $F_n$ is the lattice density of $X_n$. Let $\mathsf e$
be the standard Brownian excursion of duration $1$ and $\mathsf A:=\int_0^1\mathsf e(t)\,dt$ its area (the Airy
area law).

\emph{Input (W)} \cite{Takacs1991}. 
$X_n$ converges in distribution to $\mathsf A$ as $n\to\infty$.

Let $\phi(s):=\mathbb Ee^{is\mathsf A}$ and $\chi_n(s):=\mathbb Ee^{isX_n}$. Since $X_n=hJ+nh/2$,
$|\chi_n(s)|=|\gamma_n(hs)|$, and Theorem~\ref{thm:cf} with $n(h|s|)^{2/3}=2^{-1/3}|s|^{2/3}$ gives
\begin{equation}\label{eq:chi-majorant}
  |\chi_n(s)|\le C_1e^{-c'|s|^{2/3}}\qquad(|s|\le\pi/h),\qquad c':=2^{-1/3}c_1,
\end{equation}
uniformly in $n$. For fixed $s$, $|s|\le\pi/h$ for all large $n$, so (W) and \eqref{eq:chi-majorant} give
$|\phi(s)|\le C_1e^{-c'|s|^{2/3}}$ for all real $s$. Hence $\mathsf A$ has the density
$\psi(x)=\frac1{2\pi}\int_{\mathbb R}\phi(s)e^{-isx}ds$, which is infinitely differentiable with all derivatives bounded
and continuous on $\mathbb R$.

\begin{proposition}[Strict log-concavity, (SC)]\label{prop:SC}
The function $x\mapsto e^{6x^2}\psi(x)$ is log-concave on $\mathbb R$, and $\psi>0$ on $(0,\infty)$. Consequently
$\psi$ is strictly log-concave there, $(\log\psi)''\le-12$ on $(0,\infty)$, and for $x-y>0$,
\begin{equation}\label{eq:SC2}
  \psi(x-y)\,\psi(x+y)\le\psi(x)^2e^{-12y^2}.
\end{equation}
\end{proposition}

The ordinary log-concavity of $\psi$ is \cite[Thm.~10]{BaslingkerKrishnapurMadiman2024}.
The Gaussian factor comes from running the same Gaussian-conditioning argument with the variance kept track of;
we give the proof. It uses two external results: Pr\'ekopa's theorem that marginals of log-concave functions are
log-concave \cite{Prekopa1973}, and the invariance principle of Caravenna and Chaumont for random walk bridges
conditioned to stay positive \cite{CaravennaChaumont2013}.

\begin{proof}
\emph{Discrete approximation.} Let $M\ge2$ and let $(Y_1,\dots,Y_{M-1})$ be the values of a standard Brownian bridge at
times $k/M$: a centred Gaussian vector with $\operatorname{Cov}(Y_i,Y_k)=\frac iM(1-\frac kM)$ for $i\le k$. It is the
bridge from $0$ to $0$ of the Gaussian random walk with $M$ steps of variance $1/M$. Let
$\Pi_M=\{Y_k>0,\ 1\le k\le M-1\}$ and $\mathsf A_M:=\frac1M\sum_{k=1}^{M-1}Y_k$, the integral of the linear
interpolation of $0,Y_1,\dots,Y_{M-1},0$. By \cite{CaravennaChaumont2013}, the law of that interpolation given
$\Pi_M$ converges weakly in $C[0,1]$ to the law of $\mathsf e$, so the law $\mu_M$ of $\mathsf A_M$ given $\Pi_M$
converges weakly to the law of $\mathsf A$ (integration over $[0,1]$ is continuous).

\emph{Log-concavity at level $M$.} A direct computation gives
$V_M:=\operatorname{Var}\mathsf A_M=\frac{M^2-1}{12M^2}<\frac1{12}$. Write $Y=\mathbf v\mathsf A_M+Z$ with
$\mathbf v=\operatorname{Cov}(Y,\mathsf A_M)/V_M$; then $Z$ is a centred Gaussian vector uncorrelated with, hence
independent of, $\mathsf A_M$. So $\mu_M$ has density proportional to $e^{-a^2/(2V_M)}g_M(a)$, where
$g_M(a)=\mathbb P(Z+\mathbf va\in(0,\infty)^{M-1})$. The set $\{(a,z):z+\mathbf va\in(0,\infty)^{M-1}\}$ is convex and
the law of $Z$ has a log-concave density on its support (a linear subspace), so by Pr\'ekopa's theorem $g_M$ is
log-concave. As $\frac1{2V_M}>6$, the function $f_M(a):=e^{6a^2}\cdot e^{-a^2/(2V_M)}g_M(a)$ is log-concave.

\emph{Passage to the limit.} Fix $\delta>0$ and put $G_M(y):=\int_{y-\delta}^{y+\delta}f_M(a)\,da$, the convolution of $f_M$
with the indicator of $[-\delta,\delta]$; by Pr\'ekopa's theorem again it is log-concave in $y$. Up to the normalising
constant $Z_M$ of $\mu_M$, $G_M(y)/Z_M=\int e^{6a^2}\mathbf 1_{[y-\delta,y+\delta]}(a)\,\mu_M(da)$. The integrand is bounded
and continuous except at $y\pm\delta$, which have $\psi$-measure zero, so $G_M(y)/Z_M\to G(y):=\int_{y-\delta}^{y+\delta}e^{6a^2}\psi(a)\,da$.
The inequality $G_M(y)^2\ge G_M(y-u)G_M(y+u)$ is invariant under scaling and passes to the limit. Dividing by
$(2\delta)^2$ and letting $\delta\to0$ (continuity of $\psi$) gives $\Gamma(y)^2\ge\Gamma(y-u)\Gamma(y+u)$ for
$\Gamma(x):=e^{6x^2}\psi(x)$ and all real $y,u$. A continuous nonnegative function with this property is
log-concave (its positivity set is an interval and $\log\Gamma$ is midpoint concave and continuous there).

\emph{Positivity.} Since $\Gamma$ is log-concave, $\{\psi>0\}$ is an interval; it lies in $[0,\infty)$ as
$\mathsf A>0$. The Airy area law has $\mathbb P(\mathsf A<\varepsilon)>0$ for every $\varepsilon>0$ and
$\mathbb P(\mathsf A>x)>0$ for every $x$, by its left and right tail asymptotics \cite[Sec.~15, (93)--(95)]{Janson2007} (stated there for the
Brownian excursion area, of which $\mathsf A$ is a constant multiple);
so the interval contains points arbitrarily close to $0$ and arbitrarily large points, hence contains
$(0,\infty)$. Finally, on $(0,\infty)$ the function
$\log\psi=\log\Gamma-6x^2$ is smooth with $(\log\psi)''\le-12$, and \eqref{eq:SC2} is
$\log\Gamma(x-y)+\log\Gamma(x+y)\le2\log\Gamma(x)$ rewritten.
\end{proof}

\begin{theorem}\label{thm:bulk}
\textup{(a)} For every integer $\ell\ge0$,
$\sup_{j\in\mathbb Z}\big|\Delta^\ell F_n(j)-\Delta_h^\ell\psi(x_j)\big|=o(h^\ell)$ as $n\to\infty$, where
$\Delta^\ell F(j)=\sum_{k=0}^\ell(-1)^{\ell-k}\binom \ell kF(j+k)$ and $\Delta_h^\ell\psi(x)=\sum_{k=0}^\ell(-1)^{\ell-k}\binom \ell k\psi(x+kh)$.

\textup{(b)} For all $0<\alpha<\beta$ there is $n_0(\alpha,\beta)$ such that for $n\ge n_0(\alpha,\beta)$ and all integers $j$ with
$\alpha n^{3/2}\le j\le\beta n^{3/2}$,
\[
\begin{gathered}
  b_n(j)^2>b_n(j-1)\,b_n(j+1),\\
  n^3\Big(1-\frac{b_n(j-1)b_n(j+1)}{b_n(j)^2}\Big)=-\tfrac12(\log\psi)''(x_j)+o(1)\ge6+o(1),
\end{gathered}
\]
the $o(1)$ being uniform over the window.

\textup{(c)} Let $x^*$ be the unique maximiser of $\psi$. If $\alpha/\sqrt2<x^*<\beta/\sqrt2$, then for all large $n$ every
maximiser of $b_n$ lies in $(\alpha n^{3/2},\beta n^{3/2})$, and $b_n$ is strictly increasing and then strictly decreasing on
$[\alpha n^{3/2},\beta n^{3/2}]$, with at most one tie, at the top.
\end{theorem}

The theorem is not effective: (W) carries no rate.

\begin{proof}
(a) By Fourier inversion on $\mathbb Z$, $\mathbb P(J=j)=\frac1{2\pi}\int_{-\pi}^{\pi}\gamma_n(\theta)e^{-ij\theta}d\theta$; with
$\theta=hs$ and $\chi_n(s)=e^{isnh/2}\gamma_n(hs)$,
$F_n(j)=\frac1{2\pi}\int_{|s|\le\pi/h}\chi_n(s)e^{-isx_j}ds$. Also $\psi(x)=\frac1{2\pi}\int_{\mathbb R}\phi(s)e^{-isx}ds$.
Taking $\ell$-th differences multiplies both integrands by $(e^{-ish}-1)^\ell$, of modulus at most $(h|s|)^\ell$. So
\[
\begin{aligned}
  \sup_j\big|\Delta^\ell F_n(j)-\Delta_h^\ell\psi(x_j)\big|\le\frac{h^\ell}{2\pi}\Big[&\int_{|s|\le\pi/h}|s|^\ell|\chi_n(s)-\phi(s)|\,ds\\
  &+\int_{|s|>\pi/h}|s|^\ell|\phi(s)|\,ds\Big].
\end{aligned}
\]
The first integrand (extended by zero for $|s|>\pi/h$) tends to $0$ pointwise by (W) and is dominated by
$2C_1|s|^\ell e^{-c'|s|^{2/3}}$, which is integrable; by dominated convergence the first integral tends to $0$. The second is
the tail of a convergent integral.

(b) The window corresponds to $x_j=j/(\sqrt2n^{3/2})+O(n^{-1/2})$, so for large $n$ all $x_{j-1},x_j,x_{j+1}$ lie in the
compact interval $I:=[\alpha/(2\sqrt2),\,\beta]\subset(0,\infty)$. Let $\mu_I:=\min_I\psi>0$ (Proposition~\ref{prop:SC}). For
three numbers $u_-,u_0,u_+$ put $\mathsf s=u_++u_--2u_0$ and $\mathsf d=(u_+-u_-)/2$; then
$u_0^2-u_-u_+=-u_0\mathsf s-\mathsf s^2/4+\mathsf d^2$ exactly. Apply this to $F_n$ at $j-1,j,j+1$ and to $\psi$ at
$x_j-h,x_j,x_j+h$. Part (a) with $\ell=0,1,2$ gives $F_n(j)-\psi(x_j)=o(1)$, $\mathsf d_F-\mathsf d_\psi=o(h)$ and
$\mathsf s_F-\mathsf s_\psi=o(h^2)$ uniformly in $j$, while $\psi=O(1)$, $\mathsf d_\psi=O(h)$, $\mathsf s_\psi=O(h^2)$
because $\psi',\psi''$ are bounded. Hence, uniformly in $j$,
\[
  F_n(j)^2-F_n(j-1)F_n(j+1)=\psi(x_j)^2-\psi(x_j-h)\psi(x_j+h)+o(h^2).
\]
By \eqref{eq:SC2}, for $x_j\in I$ and $h$ small the main term is at least $\mu_I^2(1-e^{-12h^2})\ge6\mu_I^2h^2$, so the
left side is at least $5\mu_I^2h^2>0$ for $n\ge n_0(\alpha,\beta)$; and $F_n(j)^2-F_n(j-1)F_n(j+1)$ has the sign of
$b_n(j)^2-b_n(j-1)b_n(j+1)$. For the limit, Taylor's theorem with $\psi^{(4)}$ bounded (as shown above, every derivative of $\psi$ is bounded) gives
$\psi(x)^2-\psi(x-h)\psi(x+h)=-h^2\psi(x)^2(\log\psi)''(x)+O(h^4)$ uniformly on $I$; dividing by
$F_n(j)^2=\psi(x_j)^2+o(1)\ge\mu_I^2/2$ and using $n^3h^2=\frac12$ gives the stated limit, and
$-(\log\psi)''\ge12$ gives the bound $6+o(1)$.

(c) By Proposition~\ref{prop:SC}, $\psi$ is strictly log-concave on $(0,\infty)$ and vanishes on $(-\infty,0]$, so it has a
unique maximiser $x^*>0$, is strictly increasing on $(0,x^*]$ and strictly decreasing on $[x^*,\infty)$. Fix $\eta>0$
with $[x^*-\eta,x^*+\eta]\subset(\alpha/\sqrt2,\beta/\sqrt2)$; then $\psi\le\psi(x^*)-\delta$ outside
$(x^*-\eta,x^*+\eta)$ for some $\delta>0$. Let $j^*$ maximise $b_n$, and let $j_n$ be a lattice index with
$|x_{j_n}-x^*|\le h$. By (a) with $\ell=0$, $\psi(x_{j^*})\ge F_n(j^*)-o(1)\ge F_n(j_n)-o(1)=\psi(x^*)-o(1)$, so
$|x_{j^*}-x^*|<\eta$ for large $n$, and then $\alpha n^{3/2}<j^*<\beta n^{3/2}$. By (b), $b_n$ is log-concave on the window and
positive there (every area from $0$ to $N$ occurs), so $b_n(j+1)/b_n(j)$ is strictly decreasing in $j$ across the window;
it is therefore greater than $1$, then possibly equal to $1$ once, then less than $1$.
\end{proof}

\begin{remark}
Two inputs are not proved here: the weak convergence (W), and, inside Proposition~\ref{prop:SC}, the invariance
principle of \cite{CaravennaChaumont2013} and the support of the Airy area law. Everything else in this section,
including the derivative local limit theorem, follows from Theorem~\ref{thm:cf}, whose proof is elementary and
uses no invariance principle. The numerical value of $x^*$ is not used. (Numerically $x^*\approx0.5630$, computed from the classical series for $\psi$
\cite{Takacs1991,Janson2007}, so the mode of $b_n$ is near $0.796\,n^{3/2}$; at $n=400$ the exact mode is $j=5790$, i.e.
$x_j\approx0.529$, so the approach to the limit is slow.)
\end{remark}

\section{Small area: linear range}\label{sec:linear}   

\subsection{The first half-line}
Encode a Dyck path of semilength $n$ by its \emph{area word} $c=(c_0,\dots,c_{n-1})$: $c_i$ is the number of
whole squares in the row of the $i$-th up step, so that $c_0=0$, $0\le c_{i+1}\le c_i+1$, and the area is
$\sum_i c_i$. This is a bijection between Dyck paths and such words \cite{Haglund2008}.

\begin{proposition}\label{prop:v15}
For all $n\ge1$ and $j\ge0$, $(n-j-1)\,b_n(j)\le (j+1)\,b_n(j+1)$. In particular $b_n(j)<b_n(j+1)$ whenever
$2j+2<n$, and $b_n(j)\le b_n(j+1)$ whenever $2j+2\le n$.
\end{proposition}

\begin{proof}
Count pairs $(c,i)$ in which $c$ is an area word of area $j$, $i\ge1$ and $c_i=0$. Raising $c_i$ to $1$ gives an
area word $c'$ of area $j+1$ (the constraint $c_i\le c_{i-1}+1$ holds because $c_{i-1}\ge0$, and the constraint
$c_{i+1}\le c_i+1$ only becomes weaker). A word of area $j$ has at most $j$ nonzero entries, hence at least
$n-1-j$ zero entries among $c_1,\dots,c_{n-1}$; so there are at least $(n-j-1)b_n(j)$ pairs. Conversely $(c,i)$
is recovered from $(c',i)$, and $i$ is a position where $c'_i=1$; a word of area $j+1$ has at most $j+1$ such
positions. So the pairs number at most $(j+1)b_n(j+1)$.
\end{proof}

%

\subsection{The linear range: a fixed tilt}\label{sec:linear-fixed}

Proposition~\ref{prop:v15} gives strict increase for $j<n/2-1$. To go beyond it we fix the tilt $q\in(0,1)$ and
treat $B_n(q)$ as the $n$-th coefficient of a meromorphic function with one simple dominant pole. The same
transfer operator controls the small-area side in Sections~\ref{sec:airy} and~\ref{sec:moderate}, so we set it
up in a form that serves all three.

\subsubsection*{The Jacobi operator}
For $w\in\mathbb C$ let $K_w$ be the infinite matrix indexed by heights $h,h'\in\mathbb N_0$ with
\[
  (K_w)_{h,h+1}=(K_w)_{h+1,h}=e^{-wh/2}\qquad(h\ge0),
\]
and all other entries $0$. For real $s>0$ this is the operator $K_s$ of the notation sheet; we also write
$K(q):=K_{-\log q}$ for $q\in(0,1)$. Let $e_h$ be the standard basis of $\ell^2(\mathbb N_0)$, and for a matrix
$X$ write $X_{00}$ for its $(0,0)$ entry. Let $\ell^2_{\rm ev}$ and $\ell^2_{\rm odd}$ be the closed spans of
the $e_h$ with $h$ even, respectively odd, and $J_\pm:=\mathrm{diag}((-1)^h)$.

\begin{lemma}\label{lem:jacobi}
\textup{(a)} For $\operatorname{Re}w>0$, $K_w$ is a bounded operator, $|(K_w^p)_{ab}|\le(K_{\operatorname{Re}w}^p)_{ab}$
for all $p\ge0$ and $a,b$, and $\|K_w\|\le\|K_{\operatorname{Re}w}\|\le2$. The map $w\mapsto K_w$ is holomorphic in
operator norm on $\{\operatorname{Re}w>0\}$; for real $s>0$, $K_s$ is compact and self-adjoint, and $s\mapsto K_s$
is norm continuous on $(0,\infty)$. $K_w$ maps $\ell^2_{\rm ev}$ into $\ell^2_{\rm odd}$ and conversely, and
$J_\pm K_wJ_\pm=-K_w$.

\textup{(b)} For every $n\ge0$ and $w\in\mathbb C$, $B_n(e^{-w})=(K_w^{2n})_{00}$.

\textup{(c)} Let $s>0$. Every eigenvalue of $K_s$ is simple, and $\lambda_1(s):=\|K_s\|$ is an eigenvalue with a
strictly positive unit eigenvector $u(s)=(u_h(s))_{h\ge0}$; the eigenvalues are symmetric about $0$. Put
$g(s):=2u_0(s)^2$. Then for all $n\ge0$
\begin{equation}\label{eq:spectral-sandwich}
  g(s)\lambda_1(s)^{2n}\le B_n(e^{-s})\le\lambda_1(s)^{2n},\qquad \lim_{n\to\infty}B_n(e^{-s})\lambda_1(s)^{-2n}=g(s).
\end{equation}
\end{lemma}

\begin{proof}
(a) Each entry of $K_w^p$ is a sum over height sequences of products of entries of $K_w$, and
$|e^{-wh/2}|=e^{-h\operatorname{Re}w/2}$; this gives the entrywise bound, hence
$\|K_wf\|\le\|K_{\operatorname{Re}w}|f|\|$. For real $r>0$ every row of $K_r$ has at most two entries, each in
$(0,1]$, so the Schur test gives $\|K_r\|\le2$. The truncation of $K_w$ to heights $<H$ differs from $K_w$ by a
matrix whose row sums are at most $2e^{-(H-1)\operatorname{Re}w/2}$; so on each half-plane
$\{\operatorname{Re}w\ge c\}$, $c>0$, the finite-rank holomorphic truncations converge to $K_w$ uniformly in norm,
which gives holomorphy and, for real $s$, compactness. Norm continuity in $s$ follows from the Schur test and
$\sup_h|e^{-sh/2}-e^{-s'h/2}|\to0$ as $s'\to s>0$. The parity statements hold because $K_w$ only links heights
$h$ and $h\pm1$.

(b) (Formalised for the truncation of $K_w$ to heights $\le2n$: \texttt{JacobiPath}.) $(K_w^{2n})_{00}$ is the sum over height sequences $0=S_0,S_1,\dots,S_{2n}=0$ with $|S_i-S_{i-1}|=1$ and
$S_i\ge0$, that is over Dyck paths, of $\prod_i e^{-w\min(S_{i-1},S_i)/2}$. Since
$\min(S_{i-1},S_i)=\frac12(S_{i-1}+S_i-1)$, the exponents add up to
$\frac w2\big(\sum_{i=1}^{2n}S_i-n\big)=wJ$, so the product is $e^{-wJ}$. The sum is finite, so this holds for every
complex $w$.

(c) $K_s$ is compact and self-adjoint, so it has an orthonormal eigenbasis $(\varphi_k)$ of $\ell^2(\mathbb N_0)$
(kernel included), and $J_\pm$ maps eigenvectors for $\lambda$ to eigenvectors for $-\lambda$. Hence $\|K_s\|$ is an
eigenvalue. If $K_su=\|K_s\|u$ with $\|u\|=1$, then $\langle|u|,K_s|u|\rangle\ge|\langle u,K_su\rangle|=\|K_s\|$ since the
entries are nonnegative, so $|u|$ maximises the Rayleigh quotient and is an eigenvector for $\|K_s\|$. The
eigenvalue equation $e^{-s(h-1)/2}u_{h-1}+e^{-sh/2}u_{h+1}=\lambda u_h$ (with $u_{-1}:=0$) determines $u$ from
$u_0$, so every eigenspace has dimension one, and an eigenvector with $u_0=0$ vanishes. For the nonnegative
eigenvector $|u|$, a zero coordinate $|u|_h=0$ would force $|u|_{h\pm1}=0$ and then $|u|=0$; so $|u|>0$, and we take
$u=|u|$. Now $B_n(e^{-s})=\sum_k\lambda(\varphi_k)^{2n}|(\varphi_k)_0|^2$ by (b). The eigenvalues $\pm\lambda_1$
contribute $u_0^2\lambda_1^{2n}$ each (the eigenvector for $-\lambda_1$ is $J_\pm u$), every other term is nonnegative
with $|\lambda(\varphi_k)|<\lambda_1$, and $\sum_k|(\varphi_k)_0|^2=1$. This gives
\eqref{eq:spectral-sandwich}, the limit by dominated convergence.
\end{proof}

\begin{lemma}\label{lem:positive}
$b_n(j)>0$ for every $n\ge2$ and $0\le j\le N$.
\end{lemma}

\begin{proof}
(Formalised on Dyck words, without the bijection with area words: \texttt{Positive}.)
For $1\le p\le n-1$ and $0\le x\le p$ the word $(0,1,\dots,p-1,x,0,\dots,0)$ of length $n$ is an area word
(Section~\ref{sec:linear}) of area $\binom p2+x$. As $p$ runs over $1,\dots,n-1$ these areas cover
$[0,\binom n2]$.
\end{proof}

\subsubsection*{The dominant pole}
A Dyck path is \emph{primitive} if it returns to height $0$ only at its end. A nonempty Dyck path is a primitive
path $UP'D$ followed by a Dyck path, and $J(UP'D)=J(P')+\ell(P')$ where $\ell$ is the semilength. Hence, as formal
power series in $z$ with polynomial coefficients in $q$,
\begin{multline}\label{eq:first-return}
  C(z,q)=\frac1{1-H(z,q)},\qquad H(z,q):=zC(qz,q)\\=\sum_{k\ge0}q^kB_k(q)z^{k+1}=\sum_{P}z^{\ell(P)}q^{J(P)},
\end{multline}
the last sum being over primitive paths $P$.
For $q\in(0,1)$ put $R(q):=\lambda_1(-\log q)^{-2}$.

\begin{lemma}\label{lem:pole}
\textup{(a)} $R$ is continuous on $(0,1)$ and is the radius of convergence of $z\mapsto C(z,q)$; moreover
$H(R(q),q)=1$ and $\partial_zH(R(q),q)>0$.

\textup{(b)} Let $q_0\in(0,1)$. There are a complex neighbourhood $W$ of $q_0$, $\eta>0$, $C<\infty$ and a
holomorphic function $R(w)$ on $W$ extending $R$ such that, for $w\in W$ and $n\ge0$,
\begin{equation}\label{eq:pole}
  \big|B_n(w)-g(w)R(w)^{-n}\big|\le C(R(q_0)+\eta)^{-n},
\end{equation}
where $g(w):=1/\big(R(w)\,\partial_zH(R(w),w)\big)$, with $g$ holomorphic on $W$ and $|R(w)|\le R(q_0)+\eta/2$ on $W$; for real $q\in W$,
$g(q)=2u_0(-\log q)^2>0$.

\textup{(c)} Let $Q\subset(0,1)$ be compact and $0<\delta\le\pi$. There are $\eta>0$ and $C$ such that
$|B_n(qe^{it})|\le C(R(q)+\eta)^{-n}$ for all $q\in Q$, $\delta\le|t|\le\pi$ and $n\ge0$.
\end{lemma}

\begin{proof}
(a) Continuity of $R$ follows from Lemma~\ref{lem:jacobi}(a), since $\lambda_1=\|K_s\|$. By
\eqref{eq:spectral-sandwich}, $B_n(q)^{1/n}\to\lambda_1^2$, so the radius is $R(q)$. Since $0<qR(q)<R(q)$, the
series $H(\cdot,q)$ converges on a disc of radius larger than $R(q)$. For $0<x<R(q)$, $C(x,q)\in[1,\infty)$, so
$H(x,q)=1-1/C(x,q)<1$ and by continuity $H(R(q),q)\le1$. By Pringsheim's theorem
\cite[Thm.~IV.6]{FlajoletSedgewick2009} (hypothesis: a power series with nonnegative coefficients and finite radius
$R$; conclusion: $z=R$ is a singularity), $C(\cdot,q)$ cannot be continued analytically to a neighbourhood of
$R(q)$. For $|z|<R(q)$ we have $|H(z,q)|\le H(|z|,q)<1$, so $C(z,q)=1/(1-H(z,q))$ as holomorphic functions on
$|z|<R(q)$, by \eqref{eq:first-return}. If $H(R(q),q)<1$ then $1/(1-H)$ would continue $C(\cdot,q)$ to a
neighbourhood of $R(q)$; hence $H(R(q),q)=1$. Finally $\partial_zH$ has nonnegative coefficients and constant term
$1$ (the coefficient of $z$ in $H$, from the path $UD$), so $\partial_zH(R(q),q)\ge1$.

(b) Joint holomorphy: $|B_k(w)(wz)^k|\le B_k(|w|)(|w||z|)^k$, and $|w||z|<R(|w|)$ for $(z,w)$ near
$(R(q_0),q_0)$ by continuity of $R$; so $H$ is holomorphic near $\{|z|\le R(q_0)\}\times\{q_0\}$. For
$|z|\le R(q_0)$, $|H(z,q_0)|\le H(|z|,q_0)\le1$, with equality in the second step only for $|z|=R(q_0)$, and
$H(z,q_0)=1$ with $|z|=R(q_0)$ forces every monomial, in particular $z$ itself, to have argument $0$, that is
$z=R(q_0)$. The zero $R(q_0)$ of $1-H(\cdot,q_0)$ is simple by (a). Zeros of a nonconstant holomorphic function are
isolated, so there is $\eta>0$ such that $z=R(q_0)$ is the only zero in $|z|\le R(q_0)+\eta$, with $H$ holomorphic
there. By Rouch\'e's theorem and the implicit function theorem there is a neighbourhood $W$ of $q_0$ on which
$1-H(\cdot,w)$ has exactly one zero $R(w)$ in $|z|<R(q_0)+\eta$, simple, depending holomorphically on $w$, with
$|R(w)|\le R(q_0)+\eta/2$ and $|1-H(z,w)|\ge c>0$ on $|z|=R(q_0)+\eta$. For real $q\in W$ uniqueness gives
$R(w)=R(q)$ by (a). For $w\in W$, $|B_n(w)|\le B_n(|w|)$, so $\sum_nB_n(w)z^n$ converges for $|z|<R(|w|)$ and
equals $1/(1-H(z,w))$ there (the identity \eqref{eq:first-return} of formal series and absolute convergence);
hence it continues meromorphically to $|z|<R(q_0)+\eta$ with one simple pole at $R(w)$, of residue
$-1/\partial_zH(R(w),w)$. Cauchy's formula on $|z|=\rho$ small, moved to $|z|=R(q_0)+\eta$ across the pole, gives
\eqref{eq:pole}, the constant $C$ depending on $\sup_{|z|=R(q_0)+\eta}|1-H(z,w)|^{-1}$ and on the bounds for $g$ and
$R(w)$ on $W$. For real $q$, comparing \eqref{eq:pole} with
\eqref{eq:spectral-sandwich} gives $g(q)=2u_0^2$.

(c) For $w=qe^{it}$ with $\delta\le|t|\le\pi$ and $|z|\le R(q)$ we have $|H(z,w)|\le H(|z|,q)\le1$, and equality
$H(z,w)=1$ would force the monomials $z$ and $wz^2$ (the primitive paths $UD$ and $UUDD$) to have argument $0$,
hence $t\in2\pi\mathbb Z$, which is excluded. So $1-H(\cdot,w)$ has no zero in $|z|\le R(q)$. The set of
$(q,t,z)$ with $q\in Q$, $\delta\le|t|\le\pi$, $|z|\le R(q)$ is compact and $H$ is jointly continuous near it; so
there are $\eta>0$ and $c>0$ with $H$ holomorphic and $|1-H(z,qe^{it})|\ge c$ for $|z|\le R(q)+\eta$. Cauchy's
estimate on $|z|=R(q)+\eta$ gives the bound.
\end{proof}

\subsubsection*{The mean area per step}
Write $\kappa:=\log q\in(-\infty,0)$ and $f(\kappa):=-\log R(e^\kappa)=2\log\lambda_1(-\kappa)$. By
Lemma~\ref{lem:pole}(b), $f$ is real-analytic. Put
\[
  \mu(q):=f'(\log q),\qquad\sigma^2(q):=f''(\log q).
\]

\begin{lemma}\label{lem:mean}
$\sigma^2(q)>0$ for $q\in(0,1)$, and $\mu$ is a continuous strictly increasing bijection of $(0,1)$ onto
$(0,\infty)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:pole}(a) the weights $R(q)^{\ell(P)}q^{J(P)}$ define a probability law on primitive paths $P$;
the semilength $\ell$ and the area $J$ have exponential moments, because the nonnegative series
$H(Re^a,qe^b)=\sum_PR^{\ell(P)}q^{J(P)}e^{a\ell(P)+bJ(P)}$ converges for small $a,b>0$: $qR(q)<R(q)$ and $R$ is
continuous, so $qe^bRe^a<R(qe^b)$ for small $a,b$ (as in Lemma~\ref{lem:pole}(b)). Writing
$R=e^{-f(\kappa)}$ and differentiating $\sum_Pe^{-\ell(P)f(\kappa)+\kappa J(P)}=1$ once and twice in $\kappa$ gives
\[
  \mu=\frac{\mathbb E J}{\mathbb E\ell},\qquad\sigma^2=\frac{\mathbb E(J-\mu\ell)^2}{\mathbb E\ell}.
\]
The primitive paths $UD$ and $UUDD$ have $(\ell,J)=(1,0)$ and $(2,1)$ and positive probability, and $J-\mu\ell$
cannot vanish at both; so $\sigma^2>0$ and $\mu$ is strictly increasing, and $\mu>0$.

\emph{Limit $q\downarrow0$.} $H(z,w)$ is holomorphic near $(z,w)=(1,0)$ (as $|B_k(w)|\le C_k\le4^k$ for $|w|\le1$)
with $H(z,0)=z$, so the implicit function theorem gives a holomorphic root $\rho(w)$ of $H(\rho(w),w)=1$ with
$\rho(0)=1$, unique near $1$. The operators $K(q)$ converge in norm as $q\downarrow0$ to the matrix with the
single pair of entries $(K)_{01}=(K)_{10}=1$ (the other entries are at most $\sqrt q$; Schur test), of norm $1$; so
$R(q)\to1$ and, by uniqueness, $R=\rho$ near $0$. Thus $\mu(q)=-qR'(q)/R(q)\to0$.

\emph{Limit $q\uparrow1$.} Put $s=-\log q\in(0,1]$, $d:=2-\lambda_1(s)$, $w_h:=e^{-sh/2}$, $w_{-1}:=0$, $u=u(s)$.
Since $K_s\le K_0$ entrywise and $u\ge0$,
$d\ge2\sum_hu_h^2-2\sum_hu_hu_{h+1}=u_0^2+\sum_{h\ge0}(u_{h+1}-u_h)^2=:E_0$. With $u_{-1}:=0$, Cauchy--Schwarz gives
$u_h^2\le(h+1)E_0$, hence $\sum_{h<m}u_h^2\le m^2E_0$. Also, from $2u_hu_{h+1}\le u_h^2+u_{h+1}^2$,
$d\ge\sum_h(2-w_{h-1}-w_h)u_h^2$. If $d<1/(2m^2)$, then more than half of the mass of $u$ lies at $h\ge m$, where
$2-w_{h-1}-w_h\ge2(1-e^{-s(m-1)/2})$, so $d\ge1-e^{-s(m-1)/2}$. With $m=\lceil s^{-1/3}\rceil+1\le3s^{-1/3}$ we have
$s^{2/3}/2\le s(m-1)/2\le1$, and $1-e^{-x}\ge x/2$ on $[0,1]$; in both cases
\begin{equation}\label{eq:gap-lower}
  2-\lambda_1(s)\ge s^{2/3}/18 ,\quad\text{hence}\quad \log4-f(-s)=-2\log(1-\tfrac d2)\ge \tfrac{s^{2/3}}{18} .
\end{equation}
On the other hand $\lambda_1(s)\to2$ as $s\downarrow0$: $\lambda_1\le2$, and the Rayleigh quotient of the vector of
ones on heights $0,\dots,L-1$ tends to $2(L-1)/L$ as $s\to0$. So $f(\kappa)\to\log4$ as $\kappa\uparrow0$. As $f$ is
convex, if $f'\le M'$ on $(-1,0)$ then $\log4-f(-s)\le M's$, contradicting \eqref{eq:gap-lower} for small $s$.
Hence $\mu(q)\to\infty$ as $q\uparrow1$, and $\mu$ is a bijection.
\end{proof}

For $y>0$ let $q(y):=\mu^{-1}(y)\in(0,1)$. By Lemma~\ref{lem:mean}, $q(\cdot)$ is continuous and increasing, and maps
compact subsets of $(0,\infty)$ into compact subsets of $(0,1)$.

\begin{theorem}\label{thm:linear}
\textup{(a)} For each $q\in(0,1)$, $B_n(q)=g(q)R(q)^{-n}(1+o(1))$ as $n\to\infty$, with $R(q)=\lambda_1(s)^{-2}$ and
$g(q)=2u_0(s)^2>0$, $q=e^{-s}$.

\textup{(b)} $\mu$ is a continuous strictly increasing bijection of $(0,1)$ onto $(0,\infty)$.

\textup{(c)} For every compact $[y_1,y_2]\subset(0,\infty)$,
\[
  \frac{b_n(j+1)}{b_n(j)}=\frac1{q(j/n)}\,(1+o(1))\qquad(n\to\infty),
\]
uniformly over integers $j$ with $y_1\le j/n\le y_2$.

\textup{(d)} For every $M>0$ there is $n_M$ such that for $n\ge n_M$, $b_n(j+1)>b_n(j)$ for all integers
$n/3\le j\le Mn$. Together with Proposition~\ref{prop:v15}, $b_n$ is strictly increasing on $[0,Mn]$ for
$n\ge\max(n_M,6)$.
\end{theorem}

\begin{proof}
(a) is Lemma~\ref{lem:pole}(b) at $w=q$, and (b) is Lemma~\ref{lem:mean}.

(c) Let $Q:=q([y_1,y_2])$, a compact subset of $(0,1)$. Cover $Q$ by finitely many of the neighbourhoods $W$ of
Lemma~\ref{lem:pole}(b), say $W_1,\dots,W_r$ with centres $q_i$ and constants $\eta_i$ (shrunk so that each is a
disc on which $R(w)$ and $g(w)$ do not vanish and $\log R$ is defined), and put $\eta:=\min_i\eta_i/2$. For real
$q\in W_i$, $R(q)\le R(q_i)+\eta_i/2$, so the remainder in \eqref{eq:pole} is at most $C(R(q)+\eta)^{-n}$. Since
$q\mapsto\max_i\operatorname{dist}(q,\mathbb C\setminus W_i)$ is continuous and positive on the compact $Q$, there is
$\delta'>0$ such that for each $q\in Q$ the disc $|w-q|<2\delta'$ lies in one $W_i$. Take $\delta\in(0,1)$ with
$|qe^{it}-q|\le\delta'$ for $q\in Q$, $|t|\le\delta$; then for $q\in Q$ the arc $\{qe^{it}:|t|\le\delta\}$, with its
$\delta'$-neighbourhood, lies in one disc $W_i$, so the Taylor expansions and Cauchy estimates below are taken in one disc, and
\[
  B_n(qe^{it})=g(qe^{it})\exp\{nf(\log q+it)\}+O\big((R(q)+\eta)^{-n}\big),
\]
where $f(\kappa+it):=-\log R(e^{\kappa+it})$ is the holomorphic continuation of $f$. Taylor's formula and Cauchy's
estimates on these discs give, uniformly for $q\in Q$, $|t|\le\delta$,
\[
  f(\log q+it)=f(\log q)+i\mu(q)t-\tfrac12\sigma^2(q)t^2+O(|t|^3),\qquad g(qe^{it})=g(q)+O(|t|),
\]
and $\sigma^2$ has a positive minimum on $Q$; shrinking $\delta$, $\operatorname{Re}\{f(\log q+it)-f(\log q)\}\le-ct^2$
for $|t|\le\delta$. Now fix an integer $j$ with $y_1\le j/n\le y_2$, let $q=q(j/n)$, so that $n\mu(q)=j$, and let
$\ell\in\{0,1\}$. Coefficient extraction gives
\[
  b_n(j+\ell)q^{j+\ell}=\frac1{2\pi}\int_{-\pi}^{\pi}B_n(qe^{it})e^{-i(j+\ell)t}\,dt .
\]
Split the integral into $|t|\le n^{-2/5}$, $n^{-2/5}<|t|\le\delta$ and $\delta<|t|\le\pi$. On the first part,
$n\{f(\log q+it)-f(\log q)\}-ijt=-\frac12n\sigma^2t^2+O(n^{-1/5})$ because $n\mu=j$, while
$g(qe^{it})e^{-i\ell t}=g(q)(1+O(n^{-2/5}))$; substituting $t=x/\sqrt n$, this part equals
$g(q)R(q)^{-n}(2\pi n\sigma^2)^{-1/2}(1+O(n^{-1/5}))$. The second part is at most
$CR(q)^{-n}e^{-cn^{1/5}}$, and the third part and the remainder term are at most $C(R(q)+\eta)^{-n}$ by
Lemma~\ref{lem:pole}(c) and \eqref{eq:pole}. All constants are uniform over $q\in Q$. Hence
\begin{equation}\label{eq:linear-llt}
  b_n(j+\ell)=q^{-j-\ell}R(q)^{-n}\frac{g(q)}{\sqrt{2\pi n\sigma^2(q)}}\,(1+o(1))\qquad(\ell=0,1),
\end{equation}
uniformly over such $j$, and dividing the two cases gives (c).

(d) Apply (c) with $[y_1,y_2]=[1/3,M]$ (we may assume $M\ge1/3$) and let $q_+:=q(M)<1$. Then
$b_n(j+1)/b_n(j)\ge q_+^{-1}(1+o(1))>1$ uniformly for $n/3\le j\le Mn$ once $n$ is large; for such $n$ also
$Mn+1\le N$, so all these coefficients are positive (Lemma~\ref{lem:positive}). For $j<n/3$ and $n\ge6$,
$2j+2<n$, and Proposition~\ref{prop:v15} gives $b_n(j)<b_n(j+1)$.
\end{proof}

\begin{remark}
The exponential growth $B_n(q)\approx g(q)R(q)^{-n}$ at fixed $q<1$ is not new; it is stated, for instance, in
\cite[Sec.~3.1]{SchutzZahra2026}. The proof above records it with the uniformity needed for (c). The threshold
$n_M$ is not effective: the error terms in \eqref{eq:linear-llt} come from a compactness argument. Nothing here is
uniform as $q\uparrow1$, and (c) does not allow $M$ to grow with $n$; that is the job of
Sections~\ref{sec:airy} and~\ref{sec:moderate}.
\end{remark}

\section{Airy scaling of the area-tilted Jacobi operator}\label{sec:airy}

Throughout this section and the next, $s>0$ is small, and
\[
  \varepsilon:=s^{1/3},\qquad T:=ns^{2/3},\qquad A:=\tfrac23a_1,\qquad F(s):=2\log\lambda_1(s),
\]
so that, in the notation of Section~\ref{sec:linear-fixed}, $f(\kappa)=F(-\kappa)$ and $\mu(e^{-s})=-F'(s)$; by
Lemma~\ref{lem:mean}, $F$ is real-analytic and strictly convex on $(0,\infty)$. Let
$\lambda_1(s)>\lambda_2(s)>\cdots$ be the positive eigenvalues of $K_s$ in decreasing order (we show below that
for each $k$ there are at least $k$ of them when $s$ is small), $\mathbf u_k(s)$ a unit eigenvector for $\lambda_k(s)$, and
$u(s)=\mathbf u_1(s)>0$ as in Lemma~\ref{lem:jacobi}.

\subsection{The half-line Airy problem}
Let $\mathcal V$ be the space of $v\in L^2(0,\infty)$ that are absolutely continuous on $[0,\infty)$ with $v(0)=0$,
$v'\in L^2(0,\infty)$ and $\int_0^\infty x|v|^2\,dx<\infty$, normed by
$\|v\|_{\mathcal V}^2:=\|v\|^2+\|v'\|^2+\int x|v|^2$; let $\mathcal C\subset\mathcal V$ be the smooth compactly
supported functions on $[0,\infty)$ vanishing at $0$. For $z\in\mathbb C$ put
\[
  \mathfrak l_z(v,w):=\int_0^\infty\big(v'\,\overline{w'}+z\,x\,v\,\overline w\big)\,dx,\qquad\mathfrak l_z(v):=\mathfrak l_z(v,v)
  \qquad(v,w\in\mathcal V).
\]
For $r>0$ the dilation $(D_rv)(x):=r^{1/6}v(r^{1/3}x)$ is unitary on $L^2(0,\infty)$, maps $\mathcal V$ onto itself,
and the substitution $y=r^{1/3}x$ gives
\begin{equation}\label{eq:dilation}
  \mathfrak l_r(D_rv)=r^{2/3}\,\mathfrak l_1(v).
\end{equation}
Let $a_1<a_2<\cdots$ be the absolute values of the zeros of the Airy function $\mathrm{Ai}$: by
\cite[\S9.9(i)]{DLMF} these zeros are all real and negative, and $a_1=2.33810\,74105\ldots$ \cite[Table~9.9.1]{DLMF}.

\begin{lemma}\label{lem:airy-cont}
\textup{(a)} $\mathcal V$ is a Hilbert space, $\mathcal C$ is dense in it, and the embedding $\mathcal V\to L^2(0,\infty)$
is compact.

\textup{(b)} The nonnegative self-adjoint operator $\mathcal L_1$ associated with the closed form $\mathfrak l_1$
\cite{Kato} has compact resolvent. Its eigenvalues are exactly $a_1<a_2<\cdots$, each simple, with
eigenfunctions $\psi_k(x):=\mathrm{Ai}(x-a_k)/\|\mathrm{Ai}(\cdot-a_k)\|_{L^2(0,\infty)}$, and $(\psi_k)$ is an
orthonormal basis of $L^2(0,\infty)$. Moreover $\psi_1>0$ on $(0,\infty)$ and $\psi_1'(0)=1$.

\textup{(c)} For $v\in\mathcal V$, $\mathfrak l_1(v)=\sum_ka_k|\langle v,\psi_k\rangle|^2$. Consequently
$a_k=\min_V\max\{\mathfrak l_1(v):v\in V,\|v\|=1\}$ over $k$-dimensional subspaces $V\subset\mathcal V$, and if
$v\in\mathcal V$ is orthogonal to $\psi_1,\dots,\psi_{k-1}$ then $\mathfrak l_1(v)\ge a_k\|v\|^2$, with equality only
for multiples of $\psi_k$. By \eqref{eq:dilation}, $\mathfrak l_r(v)\ge a_1r^{2/3}\|v\|^2$ for $r>0$, and the operator
$\mathcal L_r$ of $\mathfrak l_r$ has the orthonormal eigenbasis $D_r\psi_k$ with eigenvalues $a_kr^{2/3}$.
\end{lemma}

\begin{proof}
(a) For $v\in\mathcal V$ and $0\le y\le x$, $|v(x)-v(y)|\le|x-y|^{1/2}\|v'\|$ and $|v(x)|\le x^{1/2}\|v'\|$. If
$(v_l)$ is Cauchy in $\mathcal V$, then $v_l\to v$, $v_l'\to w$ and $\sqrt xv_l\to y$ in $L^2$, and $v_l\to v$
locally uniformly; so $v(0)=0$, $v(x)=\int_0^xw$ and $y=\sqrt xv$, i.e.\ $v\in\mathcal V$ and $v_l\to v$ in
$\mathcal V$. Density: if $\chi$ is smooth, $\chi=1$ on $[0,1]$, $\chi=0$ on $[2,\infty)$, then $\chi(\cdot/R)v\to v$ in
$\mathcal V$ by dominated convergence. A compactly supported $v\in\mathcal V$ has an odd extension in $H^1(\mathbb R)$
(as $v(0)=0$); its mollifications are odd, smooth, of bounded support, and converge in $H^1(\mathbb R)$, hence in
$\mathcal V$ after restriction (the weight $x$ being bounded on the supports), and they vanish at $0$. Compactness:
$\int_R^\infty|v|^2\le R^{-1}\int x|v|^2$, and on $[0,R]$ a $\mathcal V$-bounded set is uniformly bounded and
equicontinuous by the two inequalities above, hence precompact in $C[0,R]$ by Arzel\`a--Ascoli.

(b) For $f\in L^2$ and $v=(\mathcal L_1+1)^{-1}f$ we have
$\|v\|_{\mathcal V}^2=\mathfrak l_1(v)+\|v\|^2=\langle f,v\rangle\le\|f\|\|v\|_{\mathcal V}$; so $(\mathcal L_1+1)^{-1}$ is
bounded $L^2\to\mathcal V$, hence compact on $L^2$ by (a), and the spectral theorem for compact self-adjoint
operators gives an orthonormal eigenbasis. Let $\mathcal L_1\psi=a\psi$, $\psi\ne0$. Testing the form identity
$\mathfrak l_1(\psi,\varphi)=a\langle\psi,\varphi\rangle$ with $\varphi\in C_c^\infty(0,\infty)$ shows $\psi''=(x-a)\psi$ in
the sense of distributions; the right side is continuous, so $\psi\in C^2(0,\infty)$ solves Airy's equation
\cite[(9.2.1)]{DLMF} in the variable $x-a$. Since $\mathrm{Ai},\mathrm{Bi}$ have Wronskian $1/\pi$
\cite[(9.2.7)]{DLMF}, $\psi=c_1\mathrm{Ai}(x-a)+c_2\mathrm{Bi}(x-a)$. By \cite[(9.7.5), (9.7.7)]{DLMF},
$\mathrm{Ai}(x-a)\to0$ and $\mathrm{Bi}(x-a)\to\infty$ as $x\to\infty$, so $\psi\in L^2$ forces $c_2=0$; then $\psi(0)=0$
forces $\mathrm{Ai}(-a)=0$, i.e.\ $a=a_k$ for some $k$, and each eigenspace is one-dimensional. Conversely,
$\psi=\mathrm{Ai}(\cdot-a_k)$ lies in $\mathcal V$ (it and its derivative decay faster than any exponential by
\cite[(9.7.5), (9.7.6)]{DLMF}) and solves the equation; for $\varphi\in\mathcal V$, integrating by parts on $[0,X]$
and letting $X\to\infty$ along a sequence with $\varphi(X)\to0$ (which exists since $\varphi\in L^2$) gives
$\mathfrak l_1(\psi,\varphi)=a_k\langle\psi,\varphi\rangle$, so $\psi$ is in the domain of $\mathcal L_1$ and
$\mathcal L_1\psi=a_k\psi$ \cite{Kato}. Since $-a_1$ is the largest zero of $\mathrm{Ai}$ and
$\mathrm{Ai}(x)>0$ for large $x$ \cite[(9.7.5)]{DLMF}, $\mathrm{Ai}>0$ on $(-a_1,\infty)$, so $\psi_1>0$ on
$(0,\infty)$. For $\psi=\psi_1$ a direct computation gives
$\frac d{dx}\{\psi'(x)^2-(x-a_1)\psi(x)^2\}=-\psi(x)^2$. As $\psi'^2+(x+a_1)\psi^2$ is integrable, it tends to $0$
along a sequence $X_j\to\infty$; integrating over $[0,X_j]$ and using $\psi(0)=0$, $\|\psi\|=1$ gives
$\psi'(0)^2=1$, and $\psi'(0)>0$ because $\psi>0$ near $0$ (and $\psi'(0)=0$ would make $\psi\equiv0$).

(c) For $v\in\mathcal V$, $\mathfrak l_1(\psi_k,v)+\langle\psi_k,v\rangle=(a_k+1)\langle\psi_k,v\rangle$. So
$(\psi_k(a_k+1)^{-1/2})$ is orthonormal for the inner product $\mathfrak l_1+\langle\cdot,\cdot\rangle$ of $\mathcal V$, and
it is complete there: a vector orthogonal to all of them is $L^2$-orthogonal to all $\psi_k$, hence $0$. Parseval
in $\mathcal V$ gives the expansion. The min-max formula and the equality statement follow from the expansion: a
$k$-dimensional $V$ contains a unit vector orthogonal to $\psi_1,\dots,\psi_{k-1}$, and $\mathrm{span}(\psi_1,\dots,\psi_k)$
attains $a_k$. The last sentence follows from \eqref{eq:dilation}.
\end{proof}

\subsection{Statement}

\begin{theorem}\label{thm:airy}
As $s\downarrow0$:

\textup{(a)} for each fixed $k\ge1$, $K_s$ has at least $k$ positive eigenvalues for small $s$, and
$\lambda_k(s)=2-a_ks^{2/3}+o(s^{2/3})$; in particular $\lambda_1(s)-\lambda_2(s)=(a_2-a_1)s^{2/3}(1+o(1))$;

\textup{(b)} $g(s)=2u_0(s)^2=2s\,(1+o(1))$;

\textup{(c)} $\mu(e^{-s})=A\,s^{-1/3}(1+o(1))$;

\textup{(d)} there are $s_*\in(0,1]$ and $c,C>0$ such that for $0<s\le s_*$ and every integer $n$ with $T=ns^{2/3}\ge2$,
\[
  B_n(e^{-s})=g(s)\,\lambda_1(s)^{2n}\,(1+\eta_{n,s}),\qquad0\le\eta_{n,s}\le Ce^{-cT} .
\]
\end{theorem}

Consequently, at the saddle $n\mu(e^{-s})=j$ with $j/n\to\infty$, we have $s\sim(An/j)^3$ and $T\sim A^2n^3/j^2$; the
area scale $j\asymp n^{3/2}$ corresponds to $T$ of order one.

\begin{remark}\label{rem:airy-credit}
The scaling of the principal eigenvalue, and the convergence of the rescaled ground state to the Airy ground state,
are known: Ioffe, Shlosman and Velenik \cite[Thm.~2]{IoffeShlosmanVelenik2015} prove them for area-tilted positive random
walks with general symmetric steps, of which the Jacobi operator $K_s$ is the simple-random-walk case (their
continuum limit is the Ferrari--Spohn diffusion \cite{FerrariSpohn2005}).
Haug and Prellberg \cite{HaugPrellberg2015} give Airy-type uniform asymptotics of the generating function
$C(z,q)$ as $q\to1^-$. We give a self-contained variational proof because Section~\ref{sec:moderate} needs more
than the principal eigenvalue: all fixed-index eigenvalues and eigenvectors (Proposition~\ref{prop:eigvec}), the
boundary mass (b), and the uniform real-tilt dominance (d).
\end{remark}

\subsection{The quadratic form and compactness}
Put $w_h:=e^{-sh/2}$ for $h\ge0$, $w_{-1}:=1$, $V_h:=2-w_{h-1}-w_h$ (so $V_0=0$, $V_h\ge0$) and nodes
$x_h:=(h+1)\varepsilon$ for $h\ge-1$. For $u\in\ell^2(\mathbb N_0)$, with $u_{-1}:=0$, expanding the squares (first for
finitely supported $u$, then by continuity) gives
\begin{equation}\label{eq:form}
  \mathcal Q_s(u):=\varepsilon^{-2}\langle u,(2-K_s)u\rangle=\mathcal G_s(u)+\mathcal P_s(u),
\end{equation}
where $\mathcal G_s(u):=\varepsilon^{-2}\sum_{h\ge0}w_{h-1}|u_h-u_{h-1}|^2$ and $\mathcal P_s(u):=\varepsilon^{-2}\sum_{h\ge0}V_h|u_h|^2$.
From $t-t^2/2\le1-e^{-t}\le t$ we get $|V_h-s(h-\frac12)|\le s^2h^2/4$ for $h\ge1$, and $s(h-\frac12)/\varepsilon^2=x_h-\frac32\varepsilon$;
together with $V_0=0$, $x_0=\varepsilon$, this gives for $\varepsilon\le1$
\begin{equation}\label{eq:potential}
  \big|V_h/\varepsilon^2-x_h\big|\le2\varepsilon(1+x_h^2)\qquad(h\ge0),\qquad w_{h-1}\ge e^{-\varepsilon^2x_h/2}.
\end{equation}

For $u\in\ell^2(\mathbb N_0)$ let $\sigma_\varepsilon u$ be the step function equal to $\varepsilon^{-1/2}u_h$ on
$[h\varepsilon,(h+1)\varepsilon)$, so $\|\sigma_\varepsilon u\|=\|u\|$, and let $\pi_\varepsilon u$ be the continuous function, linear on
each $[x_{h-1},x_h]$, with $\pi_\varepsilon u(x_h)=\varepsilon^{-1/2}u_h$ ($h\ge-1$; in particular $\pi_\varepsilon u(0)=0$). On
$[x_{h-1},x_h]$ the derivative of $\pi_\varepsilon u$ is $\varepsilon^{-3/2}(u_h-u_{h-1})$.

\begin{lemma}\label{lem:compact}
Let $s_l\downarrow0$, $\varepsilon_l=s_l^{1/3}$, and $u^{(l)}\in\ell^2(\mathbb N_0)$ with $\|u^{(l)}\|\le\Lambda_0$ and
$\mathcal Q_{s_l}(u^{(l)})\le\Lambda_1$. Then along a subsequence $\pi_{\varepsilon_l}u^{(l)}\to v$ locally uniformly on
$[0,\infty)$ and $\sigma_{\varepsilon_l}u^{(l)}\to v$ in $L^2(0,\infty)$, for some $v\in\mathcal V$, and
\begin{equation}\label{eq:lsc}
  \mathfrak l_1(v)\le\liminf_{l}\mathcal Q_{s_l}(u^{(l)}).
\end{equation}
\end{lemma}

\begin{proof}
Write $u=u^{(l)}$, $\varepsilon=\varepsilon_l$, $\pi_l=\pi_\varepsilon u$, $\sigma_l=\sigma_\varepsilon u$. Fix $R\ge1$; we take $l$ so large that
$\varepsilon\le R/6$ and $\varepsilon^2(R+1)\le2$.

\emph{Local bounds.} By \eqref{eq:form} and \eqref{eq:potential},
$\int_0^R|\pi_l'|^2\le e^{\varepsilon^2(R+1)/2}\mathcal G_s(u)\le e\Lambda_1$. With $\pi_l(0)=0$ this gives
$|\pi_l(x)-\pi_l(y)|\le|x-y|^{1/2}(e\Lambda_1)^{1/2}$ and $|\pi_l(x)|\le(xe\Lambda_1)^{1/2}$ on $[0,R]$.

\emph{Tails.} For $h\ge R/\varepsilon-2$ we have $h-1\ge R/\varepsilon-3\ge R/(2\varepsilon)$ (as $\varepsilon\le R/6$), so $s(h-1)/2\ge\varepsilon^2R/4$, and
$\varepsilon^2R/4\le1$; hence $V_h\ge2(1-e^{-s(h-1)/2})\ge2(1-e^{-\varepsilon^2R/4})\ge\varepsilon^2R/4$, using $1-e^{-t}\ge t/2$ on
$[0,1]$. Hence
\begin{equation}\label{eq:tail}
  \sum_{h\ge R/\varepsilon-2}|u_h|^2\le\frac4R\,\mathcal P_s(u)\le\frac{4\Lambda_1}R ,
\end{equation}
which bounds $\int_R^\infty|\sigma_l|^2$; since $|\pi_l|^2$ is at most the linear interpolation of the squares of its
end values on each cell, and the cells meeting $[R,\infty)$ have both end indices $\ge R/\varepsilon-2$, also $\int_R^\infty|\pi_l|^2\le4\Lambda_1/R$.

\emph{Step versus interpolant.} On the cell $[h\varepsilon,(h+1)\varepsilon)=[x_{h-1},x_h)$, $|\sigma_l-\pi_l|\le\varepsilon^{-1/2}|u_h-u_{h-1}|$.
Summing over cells inside $[0,R]$ and using the local bound, $\int_0^R|\sigma_l-\pi_l|^2\le e\varepsilon^2\Lambda_1\to0$.

\emph{Limits.} By Arzel\`a--Ascoli on each $[0,R]$, $R\in\mathbb N$, and a diagonal argument, a subsequence has
$\pi_l\to v$ locally uniformly, with $v$ continuous and $v(0)=0$; the derivatives $\pi_l'$ are bounded in
$L^2(0,R)$, so (along a further subsequence) $\pi_l'\rightharpoonup v'$ weakly in each $L^2(0,R)$, the weak limit
being $v'$ because $\pi_l(x)=\int_0^x\pi_l'$. By Fatou, $\int_R^\infty|v|^2\le4\Lambda_1/R$; so $v\in L^2$, and
$\limsup_l\|\sigma_l-v\|^2\le\limsup_l\|\sigma_l-v\|_{L^2(0,R)}^2+4(4\Lambda_1/R+4\Lambda_1/R)=32\Lambda_1/R$, since
$\sigma_l-v=(\sigma_l-\pi_l)+(\pi_l-v)\to0$ in $L^2(0,R)$. Letting $R\to\infty$, $\sigma_l\to v$ in $L^2$.

\emph{Lower semicontinuity.} Weak lower semicontinuity of the norm gives
$\int_0^R|v'|^2\le\liminf\int_0^R|\pi_l'|^2\le\liminf_l\mathcal G_{s_l}(u)$, by the local bound, since
$e^{\varepsilon_l^2(R+1)/2}\to1$ and $\mathcal G_{s_l}(u)\le\Lambda_1$. On a cell $[x_{h-1},x_h)$ we have $x\le x_h$,
so by \eqref{eq:potential}
\[
  \int_0^Rx|\sigma_l|^2\le\sum_{h:\,h\varepsilon<R}x_h|u_h|^2\le\mathcal P_s(u)+2\varepsilon(1+(R+1)^2)\Lambda_0^2 ,
\]
and the left side tends to $\int_0^Rx|v|^2$. Adding, $\int_0^R(|v'|^2+x|v|^2)\le\liminf\mathcal G+\liminf\mathcal P\le\liminf\mathcal Q$;
letting $R\to\infty$ gives \eqref{eq:lsc} and shows $v\in\mathcal V$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:airy}(a), and eigenvectors}
\emph{Discrete min-max.} $K_s$ has an orthonormal eigenbasis (Lemma~\ref{lem:jacobi}), in which
$\varepsilon^2\mathcal Q_s(u)=\sum(2-\lambda)|c_\lambda|^2$. As for Lemma~\ref{lem:airy-cont}(c), the min-max values
$\alpha_k(s):=\min_V\max\{\mathcal Q_s(u):u\in V,\|u\|=1\}$ over $k$-dimensional $V\subset\ell^2$ satisfy: if
$\alpha_k(s)<2/\varepsilon^2$, then $K_s$ has at least $k$ positive eigenvalues and
$\alpha_i(s)=(2-\lambda_i(s))/\varepsilon^2$ for $i\le k$ (eigenvalues $\lambda\le0$ give values $\ge2/\varepsilon^2$).

\emph{Upper bound.} Fix $k$ and $\eta>0$. By Lemma~\ref{lem:airy-cont}(a),(c) and continuity of the Gram matrices of
$\langle\cdot,\cdot\rangle$ and $\mathfrak l_1$ in $\mathcal V$, there are $v_1,\dots,v_k\in\mathcal C$, linearly independent,
whose span has $\max\mathfrak l_1(v)/\|v\|^2\le a_k+\eta$. Sample $u^{(i)}_h:=\varepsilon^{1/2}v_i(x_h)$, $h\ge-1$ (consistent with
$u_{-1}=0$ as $x_{-1}=0$). Riemann sums, $w_h\to1$ uniformly on bounded $x$-ranges and \eqref{eq:potential} give
$\langle u^{(i)},u^{(i')}\rangle\to\langle v_i,v_{i'}\rangle$ and $\mathcal Q_s(u^{(i)},u^{(i')})\to\mathfrak l_1(v_i,v_{i'})$ (the
polarised forms). Hence $\limsup_{s\downarrow0}\alpha_k(s)\le a_k+\eta$, and so
\begin{equation}\label{eq:mm-upper}
  \limsup_{s\downarrow0}\alpha_k(s)\le a_k .
\end{equation}
In particular $\alpha_k(s)<2/\varepsilon^2$ for small $s$, so $\lambda_k(s)$ exists and $\alpha_k(s)=(2-\lambda_k(s))/\varepsilon^2$.

\emph{Lower bound.} Take $s_l\downarrow0$ realising $\liminf\alpha_k$ and orthonormal eigenvectors
$\mathbf u_1(s_l),\dots,\mathbf u_k(s_l)$. Their energies are at most $\alpha_k(s_l)$, bounded by \eqref{eq:mm-upper}. Apply
Lemma~\ref{lem:compact} to all $k$ sequences (successive subsequences): the limits $v_1,\dots,v_k$ are orthonormal,
since $\sigma_\varepsilon$ is isometric and the convergence is strong. For real $c_1,\dots,c_k$ the vectors $\sum_ic_i\mathbf u_i(s_l)$
have step functions converging to $\sum_ic_iv_i$, and \eqref{eq:lsc} gives
$\mathfrak l_1(\sum c_iv_i)\le\liminf_l\sum_ic_i^2\alpha_i(s_l)\le(\liminf\alpha_k)\sum c_i^2$. By
Lemma~\ref{lem:airy-cont}(c), $a_k\le\liminf\alpha_k(s)$. With \eqref{eq:mm-upper}, $\alpha_k(s)\to a_k$, which is
(a). \qed

\begin{proposition}\label{prop:eigvec}
For each $k$, choose the sign of $\mathbf u_k(s)$ so that $\langle\sigma_\varepsilon \mathbf u_k(s),\psi_k\rangle\ge0$ (for $k=1$
this is $\mathbf u_1=u>0$). Then $\sigma_\varepsilon \mathbf u_k(s)\to\psi_k$ in $L^2(0,\infty)$ as $s\downarrow0$; for $k=1$ also $\pi_\varepsilon u(s)\to\psi_1$
locally uniformly.
\end{proposition}

\begin{proof}
Induction on $k$. Let $s_l\downarrow0$. By (a), $\mathcal Q_{s_l}(\mathbf u_k(s_l))=\alpha_k(s_l)\to a_k$, so by
Lemma~\ref{lem:compact} a subsequence has $\sigma \mathbf u_k(s_l)\to w$ in $L^2$ with $\|w\|=1$, $\mathfrak l_1(w)\le a_k$; and $w$
is orthogonal to $\psi_1,\dots,\psi_{k-1}$, the strong limits (up to sign) of the orthogonal vectors
$\sigma \mathbf u_i(s_l)$, $i<k$. Lemma~\ref{lem:airy-cont}(c) forces $w=\pm\psi_k$, and the sign convention (for $k=1$,
positivity of $u$) fixes $+$. Every sequence has such a subsequence, which proves the claim; for $k=1$ the same
subsequence argument applies to $\pi_\varepsilon u$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:airy}(b): the boundary mass}
Write $u=u(s)$, $d_s:=2-\lambda_1(s)=\varepsilon^2\alpha_1(s)$, and define fluxes
\[
  \Phi_{h}:=\varepsilon^{-3/2}w_h(u_{h+1}-u_h)\qquad(h\ge-1),\qquad\text{so }\Phi_{-1}=\varepsilon^{-3/2}u_0 .
\]
The eigenvalue equation $w_{h-1}u_{h-1}+w_hu_{h+1}=\lambda_1u_h$ ($h\ge0$, $u_{-1}=0$) is equivalent to
\begin{equation}\label{eq:flux}
  \Phi_h-\Phi_{h-1}=\varepsilon^{-3/2}(V_h-d_s)u_h\qquad(h\ge0).
\end{equation}
Fix $R\ge1$. Since $u_h=\varepsilon^{1/2}\pi_\varepsilon u(x_h)$, the local bound in the proof of Lemma~\ref{lem:compact} gives
$|u_h|\le C_R\varepsilon^{1/2}$ for $x_h\le R$; with \eqref{eq:potential} and the boundedness of $\alpha_1(s)$,
\eqref{eq:flux} gives $|\Phi_h-\Phi_{h-1}|=\varepsilon|V_h/\varepsilon^2-\alpha_1(s)|\,|\varepsilon^{-1/2}u_h|\le C_R\varepsilon$ for $x_h\le R$.
The fluxes with $x_h\le1$ satisfy $\sum\varepsilon|\Phi_h|^2\le\mathcal G_s(u)\le C$, so one of these roughly $1/\varepsilon$ fluxes
is bounded by a constant; telescoping over at most $(R+1)/\varepsilon$ steps then bounds every $\Phi_h$ with $x_h\le R$,
including $\Phi_{-1}$, uniformly in small $s$. Let $\phi_s$ be the linear interpolation of the values $\Phi_{h-1}$ at
the points $x_{h-1}$; on $[0,R]$ the $\phi_s$ are uniformly bounded and uniformly Lipschitz, so subsequences converge
locally uniformly to some $\phi$. On the cell $[x_{h-1},x_h]$ the derivative of $\pi_\varepsilon u$ equals
$\Phi_{h-1}/w_{h-1}$, and $w_{h-1}\to1$, $|\Phi_h-\Phi_{h-1}|\le C_R\varepsilon$; so $(\pi_\varepsilon u)'-\phi_s\to0$
uniformly on $[0,R]$. Since $\pi_\varepsilon u(x)=\int_0^x(\pi_\varepsilon u)'\to\psi_1(x)$ (Proposition~\ref{prop:eigvec}),
$\psi_1(x)=\int_0^x\phi$, so $\phi=\psi_1'$ and in particular $\Phi_{-1}=\phi_s(0)\to\psi_1'(0)=1$
(Lemma~\ref{lem:airy-cont}(b)). This holds along every subsequence, so $u_0(s)^2=\varepsilon^3\Phi_{-1}^2=s(1+o(1))$ and
$g(s)=2s(1+o(1))$. \qed

\subsection{Proof of Theorem~\ref{thm:airy}(c): the mean}
Put $\Delta(s):=\log4-F(s)=-2\log(\lambda_1(s)/2)$. By (a), $\Delta(s)=a_1s^{2/3}(1+o(1))$, and $\Delta$ is concave
with $\Delta'(s)=-F'(s)=\mu(e^{-s})$. For fixed $r>1$, concavity gives
\[
  \frac{\Delta(rs)-\Delta(s)}{(r-1)s}\le\Delta'(s)\le\frac{\Delta(s)-\Delta(s/r)}{(1-1/r)s}.
\]
Multiplying by $s^{1/3}$ and letting $s\downarrow0$, the lower and upper limits of $s^{1/3}\mu(e^{-s})$ lie between
$a_1\frac{r^{2/3}-1}{r-1}$ and $a_1\frac{1-r^{-2/3}}{1-r^{-1}}$; letting $r\downarrow1$ both tend to $\frac23a_1=A$. \qed

\subsection{Proof of Theorem~\ref{thm:airy}(d): real-tilt dominance}
By Lemma~\ref{lem:jacobi}(c), $B_n(e^{-s})=g\lambda_1^{2n}+\mathcal R_n(s)$, where $\mathcal R_n(s)$ is the sum of the
nonnegative contributions $\lambda^{2n}|(\varphi)_0|^2$ of the eigenvalues $|\lambda|\le\lambda_2$. Let
$m:=\lceil s^{-2/3}\rceil$, so $1\le ms^{2/3}\le2$ for $s\le1$. For $n\ge m$,
\[
  \frac{\mathcal R_n(s)}{\lambda_1^{2n}}\le\Big(\frac{\lambda_2}{\lambda_1}\Big)^{2(n-m)}\frac{\mathcal R_m(s)}{\lambda_1^{2m}}
  \le\Big(\frac{\lambda_2}{\lambda_1}\Big)^{2(n-m)}\frac{B_m(e^{-s})}{\lambda_1^{2m}} .
\]
By Lemma~\ref{lem:binom}(b), $C_m=\binom{2m}m/(m+1)\le4^m(m+1)^{-3/2}$, and $B_m(e^{-s})\le C_m$. By (a),
$\Delta(s)\le\Delta_0s^{2/3}$ for small $s$, so $B_m(e^{-s})\lambda_1^{-2m}\le e^{m\Delta(s)}(m+1)^{-3/2}\le e^{2\Delta_0}s$,
using $(m+1)^{-3/2}\le s$. By (a) again, $2\log(\lambda_2/\lambda_1)\le-cs^{2/3}$, and by (b), $g(s)\ge s$, for
$0<s\le s_*$. If $T\ge2$ then $n\ge2s^{-2/3}\ge m$, and
$0\le\mathcal R_n/(g\lambda_1^{2n})\le e^{2\Delta_0}e^{-cs^{2/3}(n-m)}\le e^{2\Delta_0+2c}e^{-cT}$. \qed

\begin{remark}
Floating-point computations with truncated matrices (ancillary file \texttt{verify/airy\_spectrum.py} and an
independent recomputation) are consistent with Theorem~\ref{thm:airy}: at $s=10^{-5}$,
$(2-\lambda_1)/s^{2/3}=2.3053$ and $(2-\lambda_2)/s^{2/3}=4.0540$ (against $a_1=2.3381$, $a_2=4.0879$),
$u_0^2/s=0.99928$ and $s^{1/3}\mu=1.5265$ (against $A=1.5587$); the convergence is at rate roughly $s^{1/3}$. These
are diagnostics, not certified enclosures, and nothing in the proofs uses them.
\end{remark}

\section{Small area: the moderate range}\label{sec:moderate}

\begin{theorem}\label{thm:moderate}
\textup{(a)} There are $s_0\in(0,1]$, $T_0\ge4$ and $C_*$ such that for every integer $n$ and real $s$ with
$0<s\le s_0$ and $T=ns^{2/3}\ge T_0$, and every integer $j$ with $|j-n\mu(e^{-s})|\le1$, we have $0\le j<j+1\le N$ and
\[
  \Big|e^{-s}\frac{b_n(j+1)}{b_n(j)}-1\Big|\le C_*\frac sT .
\]
The conclusion persists if $T_0$ is increased, so we may and do assume $T_0>2C_*$.

\textup{(b)} With $s_0,T_0$ as in (a) (and $T_0>2C_*$), put
\[
  M:=\mu(e^{-s_0}),\qquad a:=\inf_{0<s\le s_0}s^{1/3}\mu(e^{-s})>0,\qquad\alpha:=a\,T_0^{-1/2}.
\]
Then for every $n\ge1$, $b_n(j+1)>b_n(j)$ for all integers $j$ with $Mn\le j\le\alpha n^{3/2}$.
\end{theorem}

So $M$ depends only on $s_0$, and $\alpha$ on $s_0$ and $T_0$; no further lower bound on $n$ is needed in (b).

The saddle here is the \emph{infinite-volume} one, $n\mu(e^{-s})=-nF'(s)$, not the tilted mean of $J$ at finite $n$;
we make no comparison between the two, and the theorem is stated for the former only. Since the error is measured
relative to $s$, part (a) is exactly what is needed for a sign: the factor $e^{-s}$ is $1-s+O(s^2)$.

The proof expands $b_n(j)$ and $b_n(j+1)$ by Fourier inversion along the circle $|e^{-w}|=e^{-s}$ and compares them.
Near the real point the integrand is controlled by a block of about $s^{-2/3}$ steps, which converges in operator
norm to an Airy semigroup and continues holomorphically to complex tilts (Sections~\ref{sec:mod-semigroup}
to~\ref{sec:mod-local}); a strict contraction of the complex Airy semigroup handles an intermediate arc, and
Theorem~\ref{thm:cf} the far arc (Section~\ref{sec:mod-arcs}). Throughout, $m:=\lceil s^{-2/3}\rceil$, so
$1\le ms^{2/3}\le2$ for $s\le1$ and $ms^{2/3}\to1$.

\subsection{The complex Airy semigroups}\label{sec:mod-semigroup}

\begin{lemma}\label{lem:semigroup}
Let $\Omega:=\{z:\operatorname{Re}z>0\}$.

\textup{(a)} For $z\in\Omega$, $\mathfrak l_z$ is a densely defined closed sectorial form with domain $\mathcal V$; let
$\mathcal L_z$ be the associated m-sectorial operator. Then $z\mapsto(1+\mathcal L_z)^{-1}$ is holomorphic on $\Omega$ in
operator norm, and $(1+\mathcal L_z)^{-1}$ is compact.

\textup{(b)} $-\mathcal L_z$ generates a holomorphic contraction semigroup $\mathcal S_z(\tau)$, $\tau\ge0$; for each $\tau\ge0$ the
map $z\mapsto\mathcal S_z(\tau)$ is holomorphic on $\Omega$ in operator norm, and $\mathcal S_z(\tau)$ is compact for $\tau>0$.

\textup{(c)} $\|\mathcal S_z(\tau)\|\le e^{-a_1(\operatorname{Re}z)^{2/3}\tau}$.

\textup{(d)} For real $r>0$, $\mathcal S_r(\tau)=\sum_ke^{-a_kr^{2/3}\tau}\,\langle\cdot,D_r\psi_k\rangle D_r\psi_k$.

\textup{(e)} $\|\mathcal S_{1-iu}(1)\|<e^{-a_1}$ for real $u\ne0$; hence for $0<\delta<L<\infty$,
$\sup_{\delta\le|u|\le L}\|\mathcal S_{1-iu}(1)\|<e^{-a_1}$.
\end{lemma}

\begin{proof}
(a) $\mathcal V\supset\mathcal C$ is dense in $L^2$, and by Lemma~\ref{lem:airy-cont}(a) it is complete for
$\|\cdot\|_{\mathcal V}$, which is equivalent to $(\operatorname{Re}\mathfrak l_z(v)+\|v\|^2)^{1/2}$ since
$\operatorname{Re}\mathfrak l_z(v)=\mathfrak l_{\operatorname{Re}z}(v)$; so $\mathfrak l_z$ is closed. It is sectorial with vertex $0$:
$|\operatorname{Im}\mathfrak l_z(v)|=|\operatorname{Im}z|\int x|v|^2\le\frac{|\operatorname{Im}z|}{\operatorname{Re}z}\operatorname{Re}\mathfrak l_z(v)$.
For fixed $v,w\in\mathcal V$, $z\mapsto\mathfrak l_z(v,w)$ is affine. These are exactly the hypotheses of
\cite[Thm.~0.1]{VogtVoigt2018} (a dense subspace $\mathcal V$, closed sectorial forms with the common domain $\mathcal V$,
$z\mapsto\mathfrak l_z(v,w)$ holomorphic for all $v,w$), whose conclusion (due to Kato \cite{Kato}) is that
$z\mapsto\mathcal L_z$ is resolvent holomorphic, i.e.\ $z\mapsto(\lambda+\mathcal L_z)^{-1}$ is
holomorphic near each $z_0$ for $-\lambda$ in the resolvent set; $\lambda=1$ qualifies for every $z$ because
$\operatorname{Re}\mathfrak l_z\ge0$. Compactness: as in the proof of Lemma~\ref{lem:airy-cont}(b),
$\min(1,\operatorname{Re}z)\|v\|_{\mathcal V}^2\le\operatorname{Re}(\mathfrak l_z(v)+\|v\|^2)=\operatorname{Re}\langle f,v\rangle$ for
$v=(1+\mathcal L_z)^{-1}f$, so the resolvent is bounded into $\mathcal V$ and compact on $L^2$.

(b) An m-sectorial operator with vertex $0$ and semi-angle less than $\pi/2$ is minus the generator of a holomorphic
semigroup that is contractive \cite{Kato}.
Holomorphy in $z$: \cite[Thm.~3.1(b)]{VogtVoigt2018} applies with $X=L^2$, $\omega=0$ (its constant
$\sup_{t\ge0,z\in\Omega}\|\mathcal S_z(t)\|$ is at most $1$) and $\lambda=1>\omega$, the resolvent $(1+\mathcal L_z)^{-1}$ being
holomorphic by (a); its conclusion is that $z\mapsto\mathcal S_z(\tau)\in\mathcal L(L^2)$ is holomorphic for each $\tau\ge0$.
Compactness: a holomorphic semigroup is continuous in operator norm for $\tau>0$ \cite{Pazy1983}, and a
semigroup that is norm continuous for $\tau>0$ and has compact resolvent is compact for $\tau>0$
\cite{Pazy1983}.

(c) For $f\in L^2$ put $v(\tau):=\mathcal S_z(\tau)f$. For $\tau>0$, $v(\tau)$ lies in the domain of $\mathcal L_z$ and $v$ is
differentiable with $v'=-\mathcal L_zv$ \cite{Pazy1983}. Hence
$\frac d{d\tau}\|v\|^2=-2\operatorname{Re}\langle\mathcal L_zv,v\rangle=-2\mathfrak l_{\operatorname{Re}z}(v)\le-2a_1(\operatorname{Re}z)^{2/3}\|v\|^2$ by
Lemma~\ref{lem:airy-cont}(c). So $e^{2a_1(\operatorname{Re}z)^{2/3}\tau}\|v(\tau)\|^2$ is nonincreasing on $(0,\infty)$; by strong
continuity at $\tau=0$ it is at most $\|f\|^2$.

(d) For real $r$ the form is symmetric, $\mathcal L_r$ is self-adjoint with the eigenbasis of
Lemma~\ref{lem:airy-cont}(c), and the right side is a contraction semigroup whose generator is $-\mathcal L_r$; a
$C_0$-semigroup is determined by its generator.

(e) Let $z=1-iu$, $u\ne0$, and suppose $\|\mathcal S_z(1)\|=e^{-a_1}$. A compact operator attains its norm, so there is a
unit $f$ with $\|\mathcal S_z(1)f\|=e^{-a_1}$. With $v(\tau)=\mathcal S_z(\tau)f$, the nonincreasing function
$e^{2a_1\tau}\|v(\tau)\|^2$ of (c) equals $1$ at $\tau=0$ and at $\tau=1$, so it is constant on $[0,1]$ and its
derivative vanishes on $(0,1)$: $\mathfrak l_1(v(\tau))=a_1\|v(\tau)\|^2$ with $\|v(\tau)\|=e^{-a_1\tau}\ne0$. By
Lemma~\ref{lem:airy-cont}(c) (equality case, $k=1$), $v(\tau)=c(\tau)\psi_1$ with $c(\tau)=\langle v(\tau),\psi_1\rangle$
differentiable and nonzero on $(0,1)$. For $\varphi\in C_c^\infty(0,\infty)$,
$\frac d{d\tau}\langle v,\varphi\rangle=-\mathfrak l_z(v,\varphi)$, and
$\mathfrak l_z(\psi_1,\varphi)=\mathfrak l_1(\psi_1,\varphi)-iu\int x\psi_1\bar\varphi=a_1\langle\psi_1,\varphi\rangle-iu\int x\psi_1\bar\varphi$.
Therefore $(c'+a_1c)\int\psi_1\bar\varphi=iu\,c\int x\psi_1\bar\varphi$ for all such $\varphi$, i.e.\
$(c'(\tau)+a_1c(\tau))\psi_1(x)=iu\,c(\tau)\,x\,\psi_1(x)$ for $x>0$. As $\psi_1>0$ on $(0,\infty)$, $c\ne0$ and
$u\ne0$, this says that $x$ is constant on $(0,\infty)$, which is absurd. So $\|\mathcal S_{1-iu}(1)\|<e^{-a_1}$. The map
$u\mapsto\|\mathcal S_{1-iu}(1)\|$ is continuous by (b), and a continuous function on a compact set attains its supremum.
\end{proof}

\subsection{Blocks of $m$ steps}\label{sec:mod-blocks}
For $z\in\Omega$ and $s>0$ let
\[
  Y_s(z):=\tfrac14K_{sz}^2\big|_{\ell^2_{\rm ev}},\qquad\mathcal A_s(z):=Y_s(z)^m ,
\]
operators on $\ell^2_{\rm ev}$ (Lemma~\ref{lem:jacobi}(a)). Let $\iota_s:\ell^2_{\rm ev}\to L^2(0,\infty)$ be the isometry
sending $e_{2h}$ to $(2\varepsilon)^{-1/2}\mathbf 1_{[2h\varepsilon,(2h+2)\varepsilon)}$, and $\widehat{\mathcal A}_s(z):=\iota_s\mathcal A_s(z)\iota_s^*$. By
Lemma~\ref{lem:jacobi}(a), $\|Y_s(z)\|\le1$ and $\|\widehat{\mathcal A}_s(z)\|\le1$, and $z\mapsto\widehat{\mathcal A}_s(z)$ is
holomorphic on $\Omega$. The matrices $K_w$ are symmetric, so $Y_s(z)^p$ is a symmetric (not Hermitian) matrix for
every $p$.

\begin{lemma}\label{lem:blocks-real}
For every real $r>0$, $\|\widehat{\mathcal A}_s(r)-\mathcal S_r(1)\|\to0$ as $s\downarrow0$.
\end{lemma}

\begin{proof}
\emph{Spectral form.} Let $\lambda$ be an eigenvalue of $K_{sr}$ with unit eigenvector $\varphi$, $\lambda\neq0$. Writing
$\varphi=\varphi_{\rm ev}+\varphi_{\rm odd}$, $K\varphi_{\rm ev}=\lambda\varphi_{\rm odd}$ and $K\varphi_{\rm odd}=\lambda\varphi_{\rm ev}$, so
$\lambda\|\varphi_{\rm ev}\|^2=\langle K\varphi_{\rm odd},\varphi_{\rm ev}\rangle=\lambda\|\varphi_{\rm odd}\|^2$; thus
$\sqrt2\varphi_{\rm ev}$ is a unit eigenvector of $K^2|_{\ell^2_{\rm ev}}$ for $\lambda^2$. Conversely, if
$K^2v=\lambda^2v$ with $v$ even and $\lambda>0$, then $v\pm K v/\lambda$ are eigenvectors of $K$ for $\pm\lambda$. So
$\mathcal A_s(r)=\sum_k\nu_{k,s}\,\langle\cdot,\phi_{k,s}\rangle\phi_{k,s}$ with $\phi_{k,s}:=\sqrt2\,\mathbf u_k(sr)|_{\rm ev}$ and
$\nu_{k,s}:=(\lambda_k(sr)/2)^{2m}$, the eigenvalues being simple (Lemma~\ref{lem:jacobi}(c)).

\emph{Eigenvalues.} By Theorem~\ref{thm:airy}(a) at the parameter $sr$, and $ms^{2/3}\to1$,
$\nu_{k,s}=\exp\{2m\log(1-\frac12a_k(sr)^{2/3}+o(s^{2/3}))\}\to e^{-a_kr^{2/3}}$.

\emph{Eigenvectors.} Let $s'=sr$ and $\varepsilon'=s'^{1/3}=r^{1/3}\varepsilon$. A direct check on basis vectors gives
$\iota_s=D_r\circ\iota_{s'}$, where $\iota_{s'}$ is built with mesh $\varepsilon'$. Compare $\iota_{s'}\phi_{k,s}$ with
$\sigma_{\varepsilon'}\mathbf u_k(s')$: they agree on $[2h\varepsilon',(2h+1)\varepsilon')$ and differ by $\varepsilon'^{-1/2}(u_{2h}-u_{2h+1})$ on
$[(2h+1)\varepsilon',(2h+2)\varepsilon')$. Over cells inside $[0,R]$ the squared $L^2$ difference is at most
$e^{\varepsilon'^2(R+1)/2}\varepsilon'^2\mathcal G_{s'}(\mathbf u_k)\to0$, and beyond $R$ it is at most $2\cdot2\cdot4\alpha_k(s')/R$ by
\eqref{eq:tail}. Hence, by Proposition~\ref{prop:eigvec} (with the sign convention there),
$\iota_{s'}\phi_{k,s}\to\psi_k$ and $\iota_s\phi_{k,s}=D_r\iota_{s'}\phi_{k,s}\to D_r\psi_k$ in $L^2$. So the rank-one
projections onto $\iota_s\phi_{k,s}$ converge in norm to those onto $D_r\psi_k$.

\emph{Conclusion.} For each $k_0$, by Lemma~\ref{lem:semigroup}(d),
\[
  \|\widehat{\mathcal A}_s(r)-\mathcal S_r(1)\|\le\sum_{k\le k_0}\|\nu_{k,s}P_{k,s}-e^{-a_kr^{2/3}}P_k\|+\nu_{k_0+1,s}+e^{-a_{k_0+1}r^{2/3}},
\]
with $P_{k,s},P_k$ the projections just described; the last two terms bound the norms of the two operators on the
orthogonal complements of their first $k_0$ eigenvectors. Let $s\downarrow0$ and then $k_0\to\infty$ (recall
$a_k\to\infty$).
\end{proof}

\begin{lemma}\label{lem:blocks-complex}
$\widehat{\mathcal A}_s(z)\to\mathcal S_z(1)$ in operator norm, uniformly for $z$ in compact subsets of $\Omega$, as $s\downarrow0$.
\end{lemma}

\begin{proof}
Otherwise there are a compact $\mathcal K\subset\Omega$, $\eta>0$, $s_l\downarrow0$ and $z_l\in\mathcal K$ with
$\|\widehat{\mathcal A}_{s_l}(z_l)-\mathcal S_{z_l}(1)\|\ge\eta$. By Hahn--Banach choose norm-one functionals $\Lambda_l$ on the
Banach space of bounded operators on $L^2$ with
$\Lambda_l(\widehat{\mathcal A}_{s_l}(z_l)-\mathcal S_{z_l}(1))=\|\widehat{\mathcal A}_{s_l}(z_l)-\mathcal S_{z_l}(1)\|$. The functions
$h_l(z):=\Lambda_l(\widehat{\mathcal A}_{s_l}(z)-\mathcal S_z(1))$ are holomorphic on the domain $\Omega$ (Lemma~\ref{lem:semigroup}(b) and
holomorphy of $\widehat{\mathcal A}_s$), bounded by $2$, and $h_l(r)\to0$ for every real $r>0$ by
Lemma~\ref{lem:blocks-real}. By Vitali's convergence theorem \cite[\S5.21]{Titchmarsh1939} (hypotheses: a locally
uniformly bounded sequence of holomorphic functions on a domain, converging on a set with a limit point in the
domain; conclusion: locally uniform convergence on the domain), $h_l\to0$ uniformly on $\mathcal K$. This contradicts
$|h_l(z_l)|\ge\eta$.
\end{proof}

\subsection{The local expansion}\label{sec:mod-local}
By Lemma~\ref{lem:semigroup}(d), $\mathcal S_1(1)$ is self-adjoint with simple top eigenvalue $e^{-a_1}$ and the rest of its
spectrum in $[0,e^{-a_2}]$. Fix $\varrho:=(e^{-a_1}-e^{-a_2})/4$, the circle $\Gamma:=\{|\zeta-e^{-a_1}|=\varrho\}$, and
$R_*:=e^{-a_2}+\varrho$. For an operator $X$ whose resolvent set contains $\Gamma$, write
$\Pi[X]:=\frac1{2\pi i}\oint_\Gamma(\zeta-X)^{-1}d\zeta$ for its Riesz projection; it is a projection commuting with $X$
\cite{Kato}. If two projections satisfy $\|P-P'\|<1$ they have equal rank (if $Px=x$ and $P'x=0$ then
$\|x\|=\|(P-P')x\|<\|x\|$ unless $x=0$, so $P'$ is injective on the range of $P$, and symmetrically).

\begin{lemma}\label{lem:local}
There are $\rho_U>0$ and $s_2>0$ such that, with $U:=\{|z-1|<\rho_U\}$ and $U':=\{|z-1|<\rho_U/2\}$, the following hold
for $0<s\le s_2$.

\textup{(a)} $\Pi_s(z):=\Pi[\mathcal A_s(z)]$ (on $\ell^2_{\rm ev}$) is a rank-one projection, holomorphic in $z\in U$, with
$\|\Pi_s(z)\|\le2$; $\mathcal A_s(z)$ and $Y_s(z)$ act on its range as scalars $\nu_s(z)$ and $\xi_s(z)$, holomorphic on $U$,
with $\xi_s(z)^m=\nu_s(z)$, $\nu_s(z)\to e^{-a_1z^{2/3}}$ uniformly on $U$, and
$\frac34e^{-a_1}\le|\nu_s(z)|\le\frac43e^{-a_1}$ on $U$. For real $z=r\in U$: $\Pi_s(r)$ is the orthogonal projection onto
$\phi_{1,s}=\sqrt2u(sr)|_{\rm ev}$, $\xi_s(r)=\lambda_1(sr)^2/4$, and $(\Pi_s(r))_{00}=g(sr)$.

\textup{(b)} $F$ and $g$ extend holomorphically to $\mathcal U:=\bigcup_{0<s\le s_2}sU$, with $F(sz)=\log4+m^{-1}\log\nu_s(z)$ and
$g(sz)=(\Pi_s(z))_{00}$ on $U$, where $\log\nu_s$ is the branch real on $U\cap\mathbb R$. As $s\downarrow0$, uniformly on $U'$
together with all derivatives,
\begin{equation}\label{eq:local-limits}
  \frac{F(sz)-\log4}{s^{2/3}}\to-a_1z^{2/3},\qquad\frac{g(sz)}s\to2z .
\end{equation}
In particular, for each $k\ge0$ there is $C_k$ with $|g^{(k)}(w)|\le C_ks^{1-k}$, $|F(w)-\log4|\le C_0s^{2/3}$ and, for $k\ge1$, $|F^{(k)}(w)|\le C_ks^{2/3-k}$, for
$w\in sU'$, and
\begin{equation}\label{eq:vs}
  v_s:=s^{4/3}F''(s)\to\tfrac29a_1=\tfrac A3>0 .
\end{equation}

\textup{(c)} There are $C,c>0$ and $s_3\in(0,s_2]$ such that for $0<s\le s_3$, $z\in U'$ and $n\ge2m$,
\begin{equation}\label{eq:local-remainder}
  4^{-n}B_n(e^{-sz})=g(sz)\,\xi_s(z)^n+\mathcal E_{n,s}(z),\qquad|\mathcal E_{n,s}(z)|\le Cs\,|\xi_s(z)|^ne^{-cT}.
\end{equation}
\end{lemma}

\begin{proof}
(a) By Lemma~\ref{lem:semigroup}(b), $z\mapsto\mathcal S_z(1)$ is norm continuous, so there is $\rho_U$ such that for $z\in\overline U$
the resolvent of $\mathcal S_z(1)$ exists on $\Gamma$ and on $\{|\zeta|\ge R_*\}\setminus\{|\zeta-e^{-a_1}|<\varrho\}$ with norm
at most $2/\varrho$ (Neumann series from $z=1$, where the self-adjoint $\mathcal S_1(1)$ has resolvent norm $1/\mathrm{dist}$, at least
$\varrho$ away on these sets), $\|\Pi[\mathcal S_z(1)]-\Pi[\mathcal S_1(1)]\|<1/2$, and $|e^{-a_1z^{2/3}}-e^{-a_1}|\le e^{-a_1}/8$. By
Lemma~\ref{lem:blocks-complex} and the Neumann series, for $s\le s_2$ and $z\in\overline U$ the same holds for
$\widehat{\mathcal A}_s(z)$ with $4/\varrho$ in place of $2/\varrho$, and $\|\Pi[\widehat{\mathcal A}_s(z)]-\Pi[\mathcal S_z(1)]\|\to0$
uniformly on $\overline U$. Since $\widehat{\mathcal A}_s=\iota_s\mathcal A_s\iota_s^*$ and $\Gamma$ does not surround $0$,
$\Pi[\widehat{\mathcal A}_s(z)]=\iota_s\Pi_s(z)\iota_s^*$; so $\Pi_s(z)$ has rank one (the rank of $\Pi[\mathcal S_1(1)]$), norm at most
$2$, and is holomorphic (the resolvent is). It commutes with $\mathcal A_s$, and with $Y_s$ (which commutes with
$\mathcal A_s=Y_s^m$, hence with its resolvent), so both act on its one-dimensional range by scalars
$\nu_s=\mathrm{tr}(\mathcal A_s\Pi_s)$ and $\xi_s=\mathrm{tr}(Y_s\Pi_s)$, holomorphic, with $\xi_s^m=\nu_s$. Let $\nu(z)$ be the
eigenvalue of $\mathcal S_z(1)$ inside $\Gamma$; $\widehat{\mathcal A}_s\Pi[\widehat{\mathcal A}_s]-\mathcal S_z(1)\Pi[\mathcal S_z(1)]$ has rank at most
$2$ and tends to $0$ in norm, and $|\mathrm{tr}X|\le\mathrm{rank}(X)\|X\|$, so $\nu_s\to\nu$ uniformly on $U$. For real $r$
near $1$, $\nu(r)=e^{-a_1r^{2/3}}$ by Lemma~\ref{lem:semigroup}(d), so $\nu(z)=e^{-a_1z^{2/3}}$ on $U$ by the identity
theorem; the bounds on $|\nu_s|$ follow for small $s$. For real $r$, $\mathcal A_s(r)$ is self-adjoint and, for small $s$,
exactly one of its eigenvalues $\nu_{k,s}$ (namely $k=1$, by the proof of Lemma~\ref{lem:blocks-real}) lies inside
$\Gamma$; this gives the real-axis statements, and $(\Pi_s(r))_{00}=(\sqrt2u_0(sr))^2=g(sr)$.

(b) $\nu_s$ does not vanish on the disc $U$, so $\log\nu_s$ exists there, real on $U\cap\mathbb R$ (where $\nu_s>0$). The
functions $\xi_s$ and $\exp(m^{-1}\log\nu_s)$ are holomorphic $m$-th roots of $\nu_s$ and agree at real points (both
are the positive root), so they agree on $U$. On $U\cap\mathbb R$, $\log4+m^{-1}\log\nu_s(r)=\log(4\xi_s(r))=F(sr)$ and
$(\Pi_s(r))_{00}=g(sr)$; so these holomorphic functions extend $F$ and $g$ to $sU$, and on the intersection of two such
discs (a convex set symmetric about $\mathbb R$, hence containing a real interval, when nonempty) the extensions agree.
The first limit in \eqref{eq:local-limits} follows from $(F(sz)-\log4)/s^{2/3}=\log\nu_s(z)/(ms^{2/3})$, the
convergence $\log\nu_s\to-a_1z^{2/3}$ on $U$, and $ms^{2/3}\to1$. For the second: by (a),
$\Pi_s=\nu_s^{-2}\mathcal A_s\Pi_s\mathcal A_s$, so with the row and the column of $\mathcal A_s(z)$ through $e_0$ (equal, by symmetry),
$|g(sz)|\le|\nu_s|^{-2}\|\Pi_s\|\,\|\mathcal A_s(z)e_0\|^2$. By Lemma~\ref{lem:jacobi}(a),(b) and Lemma~\ref{lem:binom}(b),
\begin{equation}\label{eq:endblock}
  \|\mathcal A_s(z)e_0\|^2\le\|\mathcal A_s(\operatorname{Re}z)e_0\|^2=\frac{B_{2m}(e^{-s\operatorname{Re}z})}{4^{2m}}\le\frac{C_{2m}}{4^{2m}}\le(2m+1)^{-3/2}\le s ,
\end{equation}
valid for every $z\in\Omega$. So $|g(sz)/s|\le C$ on $U$, and $g(sz)/s=z\cdot g(sz)/(sz)\to2z$ at real $z$ by
Theorem~\ref{thm:airy}(b). Vitali's theorem (applied along an arbitrary sequence $s_l\downarrow0$) gives uniform convergence on
$U'$; uniform convergence of holomorphic functions on $U$ implies uniform convergence of all derivatives on $U'$ by
Cauchy's formula. The derivative bounds follow by the chain rule, $\frac{d^k}{dz^k}F(sz)=s^kF^{(k)}(sz)$, and
\eqref{eq:vs} from the second derivative of $-a_1z^{2/3}$ at $z=1$.

(c) Put $X:=\mathcal A_s(z)(I-\Pi_s(z))$ on $\ell^2_{\rm ev}$, $\widehat X:=\iota_sX\iota_s^*=\widehat{\mathcal A}_s(z)(I-\Pi[\widehat{\mathcal A}_s(z)])$
on $L^2$, and $X_1:=\mathcal S_1(1)(I-\Pi[\mathcal S_1(1)])$. $X_1$ is self-adjoint with spectrum in $[0,e^{-a_2}]$, so
$\|(\zeta-X_1)^{-1}\|\le1/\varrho$ for $|\zeta|\ge R_*$. Shrinking $\rho_U$ and $s_3$, $\|\widehat X-X_1\|\le\varrho/2$ for
$z\in U'$, $s\le s_3$ (by Lemma~\ref{lem:blocks-complex}, the convergence of projections in (a), and continuity of
$\mathcal S_z(1)$ in $z$), so $\|(\zeta-\widehat X)^{-1}\|\le2/\varrho$ for $|\zeta|\ge R_*$. For $|\zeta|>\|\widehat X\|$,
$(\zeta-\widehat X)^{-1}=\sum_{p\ge0}\widehat X^p\zeta^{-p-1}$; integrating $\zeta^k(\zeta-\widehat X)^{-1}$ over a large circle
and moving the contour to $|\zeta|=R_*$ (the resolvent is holomorphic in between) gives
$\|\widehat X^k\|\le2R_*^{k+1}/\varrho$. Since $\iota_s^*\iota_s=I$, $\widehat X^k=\iota_sX^k\iota_s^*$ and $\|X^k\|=\|\widehat X^k\|$; and
$X^k=\mathcal A_s^k(I-\Pi_s)$ for $k\ge1$. Now let $n\ge2m$ and write $n-2m=km+r$ with $0\le r<m$. Since $e_0$ is even and
$K_{sz}^{2n}$ preserves parity, Lemma~\ref{lem:jacobi}(b) gives
$4^{-n}B_n(e^{-sz})=(Y_s^n)_{00}=(\mathcal A_sY_s^r\mathcal A_s^k\mathcal A_s)_{00}$. Split $\mathcal A_s^k=\nu_s^k\Pi_s+\mathcal A_s^k(I-\Pi_s)$ (for
$k=0$ use $I=\Pi_s+(I-\Pi_s)$). The first part contributes $\nu_s^{k+2}\xi_s^r(\Pi_s)_{00}=\xi_s^ng(sz)$, using
$\mathcal A_s\Pi_s\mathcal A_s=\nu_s^2\Pi_s$ and $Y_s^r\Pi_s=\xi_s^r\Pi_s$. The second is
$\mathcal E_{n,s}=(\mathcal A_sY_s^r\mathcal A_s^k(I-\Pi_s)\mathcal A_s)_{00}$; bounding it by the row and column through $e_0$,
\eqref{eq:endblock} and $\|Y_s^r\|\le1$ give $|\mathcal E_{n,s}|\le s\cdot C R_*^k$ (also for $k=0$). Finally
$|\xi_s|^n=|\nu_s|^{k+2+r/m}\ge c|\nu_s|^k$ and $R_*/|\nu_s|\le R_*/(\frac34e^{-a_1})=:\vartheta<1$ by the choice of
$\varrho$ (as $R_*=\frac34e^{-a_2}+\frac14e^{-a_1}<\frac34e^{-a_1}$ requires $3e^{-a_2}<2e^{-a_1}$, true since
$e^{a_2-a_1}>e^{1.7}>3/2$). So $|\mathcal E_{n,s}|\le Cs|\xi_s|^n\vartheta^k$, and $k\ge n/m-3\ge T/(ms^{2/3})-3\ge T/2-3$.
\end{proof}

\subsection{The two outer arcs}\label{sec:mod-arcs}
Put $\Delta(s)=\log4-F(s)$ as in Section~\ref{sec:airy}. By Theorem~\ref{thm:airy}(a),(b) there are $s_1\in(0,1]$ and
$\Delta_0$ with $\Delta(s)\le\Delta_0s^{2/3}$ and $g(s)\ge s$ for $0<s\le s_1$. Let $C_1,c_1$ be the constants of
Theorem~\ref{thm:cf}, and $c_3:=c_12^{-2/3}/(5\pi)$.

\begin{lemma}\label{lem:far}
For $0<s\le s_1$, every $n\ge1$ and $s\le|t|\le\pi$,
\[
  \frac{|B_n(e^{-s+it})|}{g(s)e^{nF(s)}}\le C_1T^{-3/2}\exp\{\Delta_0T-c_3T(|t|/s)^{2/3}\}.
\]
Consequently, if $L\ge1$ satisfies $c_3L^{2/3}\ge2\Delta_0$, there are $C,c>0$ (depending on $L$) such that for $r\in\{0,1\}$,
$T\ge1$ and $0<s\le\min(s_1,\pi/L)$,
\begin{equation}\label{eq:far}
  \int_{Ls\le|t|\le\pi}|t|^r\frac{|B_n(e^{-s+it})|}{g(s)e^{nF(s)}}\,dt\le Cs^{r+1}e^{-cT}.
\end{equation}
\end{lemma}

\begin{proof}
Let $\phi(t):=d(t,2\pi\mathbb Z)^{2/3}$, a continuous function on the circle, and let $P_{\rho_0}*\phi$ denote its Poisson integral
at radius $\rho_0<1$ (normalised kernel $P_{\rho_0}(v)=(1-\rho_0^2)/(1-2\rho_0\cos v+\rho_0^2)$ against $dv/2\pi$). By
Theorem~\ref{thm:cf}, $\log|B_n(e^{it})|\le\log(C_1C_n)-c_1n\phi(t)$. The function $\log|B_n|$ is subharmonic on the
plane; subtracting the Poisson integral of the continuous boundary function $\log(C_1C_n)-c_1n\phi$, which is harmonic in
the disc and continuous on its closure, leaves a subharmonic function with nonpositive boundary values, hence
nonpositive in the disc by the maximum principle for subharmonic functions \cite{Conway1978}.
So $|B_n(\rho_0 e^{it})|\le C_1C_n\exp\{-c_1n(P_{\rho_0}*\phi)(t)\}$. Take $\rho_0=e^{-s}$, $s\le1$, so that
$s/2\le1-\rho_0\le s$ and $1-\rho_0^2\ge1-\rho_0$. For $|v|\le s/2\le|t|/2$ we have $d(t-v,2\pi\mathbb Z)\ge|t|-|v|\ge|t|/2$ and
$P_{\rho_0}(v)\ge\frac{s/2}{s^2+v^2}\ge\frac2{5s}$ (as $1-2\rho_0\cos v+\rho_0^2=(1-\rho_0)^2+2\rho_0(1-\cos v)\le s^2+v^2$), so
$(P_{\rho_0}*\phi)(t)\ge\frac1{2\pi}\cdot s\cdot\frac2{5s}(|t|/2)^{2/3}=c_3|t|^{2/3}/c_1$. With
$C_n\le4^n(n+1)^{-3/2}$ (Lemma~\ref{lem:binom}(b)), $g(s)\ge s$, $e^{nF(s)}=4^ne^{-n\Delta(s)}\ge4^ne^{-\Delta_0T}$,
$n^{-3/2}s^{-1}=T^{-3/2}$ and $n|t|^{2/3}=T(|t|/s)^{2/3}$, the pointwise bound follows. For \eqref{eq:far}, substitute
$t=su$: for $|u|\ge L$ the exponent is at most $-\frac{c_3}2T|u|^{2/3}\le-\frac{c_3}4TL^{2/3}-\frac{c_3}4|u|^{2/3}$ (as $T\ge1$),
and $\int|u|^re^{-c_3|u|^{2/3}/4}du<\infty$.
\end{proof}

\begin{lemma}\label{lem:mid}
Let $0<\delta<L$. There are $s_4>0$, $C$, $c>0$ such that for $0<s\le s_4$, $\delta s\le|t|\le Ls$ and $T\ge4$,
\[
  \frac{|B_n(e^{-s+it})|}{g(s)e^{nF(s)}}\le Ce^{-cT}.
\]
\end{lemma}

\begin{proof}
Here $e^{-s+it}=e^{-sz}$ with $z=1-iu$, $u=t/s$, $\delta\le|u|\le L$. By Lemma~\ref{lem:semigroup}(e) and
Lemma~\ref{lem:blocks-complex} there is $\beta<e^{-a_1}$ with $\|\mathcal A_s(1-iu)\|\le\beta$ for $\delta\le|u|\le L$ and small $s$.
As $T\ge4$ gives $n\ge2m$, write $n-2m=km+r$ as before; then
$4^{-n}|B_n(e^{-sz})|=|(\mathcal A_sY_s^r\mathcal A_s^k\mathcal A_s)_{00}|\le s\beta^k$ by \eqref{eq:endblock}. On the other side,
$4^{-n}g(s)e^{nF(s)}=g(s)\xi_s(1)^n=g(s)\nu_s(1)^{k+2+r/m}$ with $\nu_s(1)\to e^{-a_1}$; choose $s_4$ so that
$\beta/\nu_s(1)\le\vartheta'<1$ and $\nu_s(1)\ge e^{-a_1}/2$. With $g(s)\ge s$ the ratio is at most
$\vartheta'^k(2e^{a_1})^3$, and $k\ge T/2-3$.
\end{proof}

\subsection{The saddle integral and the proof of Theorem~\ref{thm:moderate}}
Fix constants in this order: $s_1,\Delta_0$ (Section~\ref{sec:mod-arcs}); $L$ as in Lemma~\ref{lem:far}; $\rho_U$, $s_2$,
$s_3$ (Lemma~\ref{lem:local}); $\delta\in(0,\rho_U/4]$, to be fixed below depending only on the constants of
Lemma~\ref{lem:local}(b); $s_4$ (Lemma~\ref{lem:mid} with these $\delta,L$); and
$s_0\le\min(s_1,s_3,s_4,\pi/L)$, also so small that $v_-\le v_s\le v_+$ for $s\le s_0$, with $0<v_-<v_+$
(by \eqref{eq:vs}), and $0<a\le s^{1/3}\mu(e^{-s})\le b<\infty$ for $s\le s_0$ (by Theorem~\ref{thm:airy}(c), and
continuity of $\mu$ on $(0,s_0]$).

\begin{proof}[Proof of Theorem~\ref{thm:moderate}(a)]
Let $0<s\le s_0$, $T\ge T_0$ (with $T_0\ge4$ to be enlarged finitely often), $|j-n\mu|\le1$ where $\mu=\mu(e^{-s})$,
and $\theta:=n\mu-j\in[-1,1]$.

\emph{Range.} $n\ge T_0s^{-2/3}\ge T_0$ and $s^{-1/3}=(n/T)^{1/2}\le(n/T_0)^{1/2}$, so
$j+1\le n\mu+2\le bn^{3/2}T_0^{-1/2}+2$, which is at most $N=n(n-1)/2$ if $T_0\ge\max(16,b^2)$ (then $n\ge16$ and
$n^{3/2}+2\le n(n-1)/2$). Also $j\ge n\mu-1\ge ans^{-1/3}-1=aTs^{-1}-1\ge aT_0-1\ge0$ if $T_0\ge1/a$. By Lemma~\ref{lem:positive}, $b_n(j),b_n(j+1)>0$.

\emph{Inversion.} For $\ell\in\{0,1\}$ put
\[
  I_\ell:=\int_{-\pi}^{\pi}\frac{B_n(e^{-s+it})}{g(s)e^{nF(s)}}e^{-it(j+\ell)}\,dt=\frac{2\pi e^{-s(j+\ell)}b_n(j+\ell)}{g(s)e^{nF(s)}},
\]
so that $e^{-s}b_n(j+1)/b_n(j)=I_1/I_0$.

\emph{Local arc.} For $|t|\le\delta s$ write $t=sx$, $|x|\le\delta$, and $e^{-s+isx}=e^{-sz}$ with $z=1-ix\in U'$.
By Lemma~\ref{lem:local}(b),(c), $4^n\xi_s(z)^n=e^{nF(sz)}$, and
\[
  \frac{B_n(e^{-s+isx})}{g(s)e^{nF(s)}}e^{-isxj}=a_s(x)e^{\Theta_s(x)}+\mathcal E'_s(x),
\]
where $a_s(x):=g(s-isx)/g(s)$ and $\Theta_s(x):=n\{F(s-isx)-F(s)\}-isxj$,
with $|\mathcal E'_s(x)|\le C(s/g(s))e^{-cT}|e^{\Theta_s(x)}|\le Ce^{-cT}|e^{\Theta_s(x)}|$. Taylor's formula at $s$ with
increment $-isx$, $\mu=-F'(s)$ and the bounds of Lemma~\ref{lem:local}(b) give
\[
  \Theta_s(x)=-\tfrac12Tv_sx^2+i\theta sx+T\mathcal R_s(x),\qquad|\mathcal R_s(x)|\le C|x|^3,
\]
and $|a_s(x)-1|\le C|x|$,
because $n\cdot s^3|x|^3\sup_{sU'}|F'''|\le Cns^{2/3}|x|^3$, $n\cdot\frac12s^2x^2F''(s)=\frac12Tv_sx^2$, and
$|g(s-isx)-g(s)|\le s|x|\sup_{sU'}|g'|\le Cs|x|\le C g(s)|x|$. Now fix $\delta$ so that $C\delta\le v_-/4$ in the bound for
$\mathcal R_s$. Then $\operatorname{Re}\Theta_s(x)\le-\frac14Tv_-x^2=:-c_0Tx^2$ on $|x|\le\delta$. Put $G(x):=e^{-Tv_sx^2/2}$ and
$\widetilde G(x):=a_s(x)e^{\Theta_s(x)}$. With $y:=i\theta sx+T\mathcal R_s(x)$ we have $\widetilde G-G=G\{(a_s-1)e^y+(e^y-1)\}$,
$|e^y-1|\le|y|e^{|\operatorname{Re}y|}$, $|y|\le|x|+CT|x|^3$ (as $s\le1$, $|\theta|\le1$), and $|G|e^{|\operatorname{Re}y|}\le e^{-c_0Tx^2}$;
hence
\begin{equation}\label{eq:H-G}
  |\widetilde G(x)-G(x)|\le C(|x|+T|x|^3)e^{-c_0Tx^2}\qquad(|x|\le\delta).
\end{equation}
We use $\int_{\mathbb R}|x|^pe^{-c_0Tx^2}dx=C_pT^{-(p+1)/2}$.

\emph{The denominator.} Splitting $I_0$ into $|t|\le\delta s$ and the rest, and using \eqref{eq:H-G}, the bound on
$\mathcal E'_s$, Lemma~\ref{lem:mid} on $\delta s\le|t|\le Ls$ (a set of measure at most $2Ls$) and \eqref{eq:far} with $r=0$:
\[
\begin{aligned}
  I_0&=s\int_{|x|\le\delta}G(x)\,dx+O\Big(\frac sT\Big)+O(se^{-cT})\\
  &=s\sqrt{\frac{2\pi}{Tv_s}}+O\Big(\frac sT\Big)+O(se^{-cT}),
\end{aligned}
\]
the Gaussian tail beyond $\delta$ being $O(e^{-cT})$. Since $v_s\le v_+$, after enlarging $T_0$ we get
$I_0\ge c_5sT^{-1/2}$ for $T\ge T_0$.

\emph{The difference.} $I_1-I_0=\int(\cdots)e^{-itj}(e^{-it}-1)dt$. On the local arc, $e^{-isx}-1=-isx+\omega(x)$ with
$|\omega(x)|\le s^2x^2/2$. The term $-isx\,G(x)$ is odd, so its integral over $|x|\le\delta$ vanishes. The remaining local
contributions are
\[
  s\int_{|x|\le\delta}G|\omega|\le Cs^3T^{-3/2},\qquad s\int_{|x|\le\delta}|\widetilde G-G|\,s|x|\le Cs^2T^{-3/2},
\]
by \eqref{eq:H-G} and $\int|x|(|x|+T|x|^3)e^{-c_0Tx^2}dx\le CT^{-3/2}$; and
$s\int|\mathcal E'_s|\,s|x|\,dx\le Cs^2e^{-cT}T^{-1}$. Off the local arc, $|e^{-it}-1|\le|t|$, and
Lemma~\ref{lem:mid} and \eqref{eq:far} with $r=1$ give at most $Cs^2e^{-cT}$. As $s\le1$ and $e^{-cT}\le CT^{-3/2}$,
\[
  |I_1-I_0|\le Cs^2T^{-3/2}.
\]
Dividing by $I_0\ge c_5sT^{-1/2}$ gives $|I_1/I_0-1|\le C_*s/T$. Every constant depends only on the fixed choices above,
not on $n,s,j$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:moderate}(b)]
By Lemma~\ref{lem:mean}, $s\mapsto\mu(e^{-s})$ is a continuous strictly decreasing bijection of $(0,\infty)$ onto itself; $a>0$
by the choice of $s_0$. Let $n\ge1$ and let $j$ be an integer with $Mn\le j\le\alpha n^{3/2}$. Let $s>0$ solve
$n\mu(e^{-s})=j$ exactly. Since $\mu(e^{-s})=j/n\ge M=\mu(e^{-s_0})$, $s\le s_0$. Since $j=n\mu(e^{-s})\ge nas^{-1/3}$,
$s^{1/3}\ge an/j$, so $T=ns^{2/3}\ge a^2n^3/j^2\ge a^2/\alpha^2=T_0$. Part (a) applies with $\theta=0$:
$e^{-s}b_n(j+1)/b_n(j)\ge1-C_*s/T\ge1-C_*s/T_0>1-s/2\ge e^{-s}$, using $T_0>2C_*$ and $e^{-s}\le1-s/2$ on $[0,1]$.
Hence $b_n(j+1)>b_n(j)$.
\end{proof}

\begin{remark}
The constants are not effective: $s_0$ comes from the qualitative convergence in Theorem~\ref{thm:airy} and
Lemmas~\ref{lem:blocks-real} and~\ref{lem:blocks-complex} (a compactness argument), and $L$ is enormous because $c_1$ in
Theorem~\ref{thm:cf} is tiny. On the real axis, (a) is consistent with exact computation: with $j=\lfloor n\mu\rfloor$ and
$\mu$ computed to high precision, $(T/s)(e^{-s}b_n(j+1)/b_n(j)-1)$ equals $-3.249$ at $n=400$, $s=0.01$ ($T=18.6$) and
$-3.777$ at $n=400$, $s=0.001$ ($T=4$), and $b_n(j+1)>b_n(j)$ in both cases; at $T\approx2.5$ ($n=400$, $s=0.0005$) the
sign fails, which shows that some lower bound on $T$ is needed. (Ancillary computation; the saddle is a
floating-point diagnostic, the coefficients exact.)
\end{remark}

\section{Large area}\label{sec:large}

This section proves that $b_n$ decreases strictly from $\beta n^{3/2}$ up to $N/2$. We tilt towards large area
with the product law of Section~\ref{sec:product} and compare two adjacent coefficients through a Fourier
integral. Three inputs control that integral: a smoothing estimate for sums of independent Bernoulli variables
(Lemma~\ref{lem:smoothing}), a bound on the tilted characteristic function at high frequency obtained from the
untilted bound of Theorem~\ref{thm:cf} by Hadamard's three-lines theorem (Lemma~\ref{lem:threelines}), and a
bound on paths that become negative away from their endpoints (Lemma~\ref{lem:violations}).

Exponential tilts of this kind are classical for areas of order $n^2$: Dobrushin and Hryniv
\cite{DobrushinHryniv1996} used inhomogeneous tilts and a uniform Gaussian local limit theorem for walks enclosing a
large area, and Perfilev and Wachtel \cite[Prop.~7]{PerfilevWachtel2018} prove a local limit theorem for the area
of a positive walk at fixed macroscopic area $y\approx n^2I$. Melczer, Panova and Pemantle
\cite{MelczerPanovaPemantle2020} obtain consecutive-difference asymptotics for partitions in a rectangle (bridges
without the positivity constraint) through tilted measures, and Ott and Velenik \cite{OttVelenik2025} give
non-asymptotic local limit and positivity estimates for walks with independent non-identical increments. None
of these controls the ratio of adjacent coefficients uniformly down to the scale $n^{3/2}$, which is what
Theorem~\ref{thm:large} needs.

\begin{theorem}\label{thm:large}
There are constants $S_1,C_*,n_1$ with the following property. Let $n\ge n_1$ and let $s$ satisfy
$S:=sn^{3/2}\ge S_1$ and $s\le 4/n$. Then for every integer $j$ with $|j-M_n(s)|\le1$, where $M_n(s)$ is the
product saddle \eqref{eq:saddle}, we have $b_n(j)>0$ and
\[
  \Big|e^{s}\,\frac{b_n(j+1)}{b_n(j)}-1\Big|\le C_*\,n^{-3/2}.
\]
Consequently, with $\beta:=S_1/6$, for every $n\ge n_1$ we have $b_n(j+1)<b_n(j)$ for all integers $j$ with
$\beta n^{3/2}\le j\le N/2$.
\end{theorem}

\subsection{Setting}\label{sec:large-setting}
Throughout this section $s>0$, $h=n+\frac12$, and $\mathbb P_s,\mathbb E_s$ denote the product law of
Section~\ref{sec:product}: $U_1,\dots,U_{2n}$ are independent, $\mathbb P_s(U_k=1)=p_k=(1+e^{s(k-h)})^{-1}$,
$X_k=2U_k-1$, $S_k=X_1+\dots+X_k$ ($S_0=0$), $C=\sum_kU_k$ and $W=\sum_kkU_k$. The \emph{logit} of $p_k$ is
$\log(p_k/(1-p_k))=s(h-k)$. We use the scalings
\[
  \lambda:=sn,\qquad S:=sn^{3/2}=\lambda\sqrt n,\qquad t:=\theta n^{3/2},
\]
and always assume $\lambda\le4$. Since $|k-h|\le n-\frac12$ for $1\le k\le 2n$, every logit has absolute value
less than $\lambda\le4$, so
\begin{equation}\label{eq:eta}
  \eta\le p_k\le 1-\eta\quad(1\le k\le 2n),\qquad \eta:=(1+e^4)^{-1}.
\end{equation}
The logits are antisymmetric, $s(h-k)=-s(h-(2n+1-k))$, hence
\begin{equation}\label{eq:psym}
  p_k+p_{2n+1-k}=1\qquad(1\le k\le 2n).
\end{equation}

Let $f(z):=B_n(e^z)=\sum_{j=0}^Nb_n(j)e^{zj}$, an entire function, and
$\varphi_s(\theta):=f(s+i\theta)/f(s)$, the characteristic function of the area under the law on Dyck paths
proportional to $e^{sJ}$. Let $\mathcal D:=\{S_k\ge0\text{ for }0\le k\le 2n\}$ and, for every integer $j$,
\[
  D_j:=\mathbb P_s(C=n,\ \mathcal D,\ W=n^2-j)=\mathbb P_s(C=n,\ \mathcal D,\ J=j),
\]
using \eqref{eq:area-W}. By \eqref{eq:product}, $D_j=Z_se^{s(j+n/2)}b_n(j)$, so $D_j>0$ if and only if
$b_n(j)>0$, and
\begin{equation}\label{eq:D-ratio}
  \frac{D_{j+1}}{D_j}=e^s\,\frac{b_n(j+1)}{b_n(j)}\qquad\text{whenever }D_j>0
\end{equation}
(formalised: \texttt{ProductLaw}). Put
\[
  \Psi(\theta):=\sum_jD_je^{i\theta j}=\mathbb E_s\big[e^{i\theta J};\,C=n,\ \mathcal D\big].
\]
Since $D_j=Z_se^{sn/2}\,b_n(j)e^{sj}$ we have $\Psi(\theta)=Z_se^{sn/2}f(s+i\theta)$, and therefore
\begin{equation}\label{eq:Psi-phi}
  \Psi(\theta)=\mathbb P_s(C=n,\ \mathcal D)\,\varphi_s(\theta).
\end{equation}

\emph{Blocks and events.} Let $K:=\lfloor n/4\rfloor$ and assume $n\ge8$, so that $n/8\le K\le n/4$. The boundary
sites are $B:=\{1,\dots,K\}\cup\{2n-K+1,\dots,2n\}$ and the central sites $I:=\{K+1,\dots,2n-K\}$, a block of
$m:=2n-2K\ge 3n/2$ consecutive integers whose midpoint is $h$. Write $C_B=\sum_{k\in B}U_k$,
$W_B=\sum_{k\in B}kU_k$, and similarly $T_I=\sum_{k\in I}U_k$, $Z_I=\sum_{k\in I}kU_k$. The \emph{reversed walk} is
$U'_i:=1-U_{2n+1-i}$, $X'_i=2U'_i-1=-X_{2n+1-i}$, $S'_i=X'_1+\dots+X'_i$. Define
\[
\begin{aligned}
  E'_K&:=\{S_k\ge0\text{ for }0\le k\le K\}, & E''_K&:=\{S'_i\ge0\text{ for }0\le i\le K\},\\
  V_L&:=\{S_k<0\text{ for some }K<k\le n\}, & V_R&:=\{S'_i<0\text{ for some }K<i\le n\},
\end{aligned}
\]
$E'_K$ depends only on $U_1,\dots,U_K$, $E''_K$ only on $U_{2n-K+1},\dots,U_{2n}$, and $V_L$ only on
$U_1,\dots,U_n$. Put $E_K:=E'_K\cap E''_K$ and $V:=V_L\cup V_R$.

\begin{lemma}[Reversal]\label{lem:reversal}
The map $\rho\colon u\mapsto u'$, $u'_i=1-u_{2n+1-i}$, is an involution of $\{0,1\}^{2n}$ that preserves
$\mathbb P_s$. On $\{C=n\}$ it preserves $C$ and $W$, it satisfies $S'_i=S_{2n-i}$ for $0\le i\le 2n$, and it
exchanges $E'_K$ with $E''_K$ and $V_L$ with $V_R$. Moreover
\begin{equation}\label{eq:dyck-split}
  \{C=n\}\cap\mathcal D=\{C=n\}\cap E_K\cap V^{c}.
\end{equation}
\end{lemma}

\begin{proof}
(Formalised: \texttt{Reversal}.)
$\mathbb P_s(U'_i=1)=1-p_{2n+1-i}=p_i$ by \eqref{eq:psym}, and the $U'_i$ are independent, so $\rho$ preserves
$\mathbb P_s$. The number of up steps of $u'$ is $2n-C$, which is $n$ on $\{C=n\}$, and
$\sum_ii\,u'_i=\sum_ii-\sum_k(2n+1-k)u_k=n(2n+1)-(2n+1)C+W=W$ on $\{C=n\}$. Next
$S'_i=-\sum_{l=2n+1-i}^{2n}X_l=S_{2n-i}-S_{2n}=S_{2n-i}$ on $\{C=n\}$, where $S_{2n}=2C-2n=0$. So
$\{S'_i\ge0,\ i\le K\}=\{S_k\ge0,\ 2n-K\le k\le 2n\}$, and $V_R=\{S_k<0$ for some $n\le k<2n-K\}$, on
$\{C=n\}$. Since $\rho$ is an involution with $S'_i=S_{2n-i}$, it exchanges the two events in each pair. The
time ranges $[0,K]$, $(K,n]$, $[n,2n-K)$, $[2n-K,2n]$ cover $[0,2n]$, which gives \eqref{eq:dyck-split}.
\end{proof}

\subsection{The product saddle}
The product saddle is
\begin{equation}\label{eq:saddle}
  M_n(s):=n^2-\mathbb E_sW=\mathbb E_s\big[n^2-W\big].
\end{equation}
In this section $M_n(s)$ always denotes this product saddle, the mean of $J$ under the product law $\mathbb P_s$,
and not the mean of $J$ under the tilted Dyck law of Section~\ref{sec:prelim}.

\begin{lemma}\label{lem:saddle}
\textup{(a)} $M_n$ is continuously differentiable on $\mathbb R$ with
$M_n'(s)=\sum_{k=1}^{2n}(k-h)^2p_k(1-p_k)>0$, and $M_n(0)=-n/2$.
\textup{(b)} For $s\ge0$, $M_n(s)+n/2\le sn^3/6$.
\textup{(c)} $M_n(s)=-\frac n2+\sum_{k=1}^n(h-k)\tanh\big(\tfrac{s(h-k)}2\big)$, and $M_n(4/n)>N/2$ for
every $n\ge15$.
\end{lemma}

\begin{proof}
(Formalised: \texttt{Saddle}.)
(a) $\frac{d}{ds}p_k=-(k-h)p_k(1-p_k)$, so $M_n'(s)=\sum_kk(k-h)p_k(1-p_k)$. The weights $p_k(1-p_k)$ are
invariant under $k\mapsto 2n+1-k$ by \eqref{eq:psym}, while $k-h$ changes sign, so
$\sum_kh(k-h)p_k(1-p_k)=0$; subtracting gives the formula, and every term is positive. At $s=0$ all
$p_k=\frac12$ and $\mathbb E_0W=n(2n+1)/2$, so $M_n(0)=-n/2$.

(b) $p_k(1-p_k)\le\frac14$ and $\sum_{k=1}^{2n}(k-h)^2=2n\big((2n)^2-1\big)/12$, so
$M_n(s)+n/2=\int_0^sM_n'\le\frac s4\cdot\frac{n(4n^2-1)}{6}\le\frac{sn^3}6$.

(c) $\sum_kp_k=n$ by \eqref{eq:psym}, so $M_n=n^2-hn-\sum_k(k-h)p_k=-\frac n2+\sum_k(h-k)p_k$. Pairing $k$
with $2n+1-k$ for $1\le k\le n$ gives $(h-k)p_k+(k-h)(1-p_k)=(h-k)(2p_k-1)$ and
$2p_k-1=\tanh(s(h-k)/2)$. At $s=4/n$ every term is nonnegative. For $k\le q:=\lfloor n/2\rfloor$ we have
$s(h-k)/2\ge(2/n)(n/2)=1$ and $\tanh1>\frac34$ (equivalent to $e^2>7$, which follows from $e>8/3$). Since
$x\mapsto xh-x(x+1)/2$ is increasing for $x<n$ and $q\ge(n-1)/2$,
\[
\begin{aligned}
  M_n(4/n)&\ge-\frac n2+\frac34\Big(qh-\frac{q(q+1)}2\Big)\\
  &\ge-\frac n2+\frac{3(n-1)(3n+1)}{32}=\frac{9n^2-22n-3}{32},
\end{aligned}
\]
and this exceeds $N/2=(8n^2-8n)/32$ when $n^2-14n-3>0$, in particular for $n\ge15$.
\end{proof}

\subsection{Fourier smoothing for independent Bernoulli sums}

\begin{lemma}\label{lem:smoothing}
Fix $\eta\in(0,\frac12)$. There are $c,C>0$ depending only on $\eta$ with the following properties. Let $m\ge2$,
$a\in\mathbb Z$, and let $V_{a+1},\dots,V_{a+m}$ be independent $\{0,1\}$-valued with
$\pi_k:=\mathbb P(V_k=1)\in[\eta,1-\eta]$. Put $T=\sum_kV_k$, $Z=\sum_kkV_k$, $\bar k=a+\frac{m+1}2$ and
$\Phi(u,t)=\mathbb E\,e^{i(uT+tZ)}$.
\begin{enumerate}
\item[(a)] If $|t|\le1/m$ then $|\Phi(u,t)|\le\exp\big(-c(mv^2+m^3t^2)\big)$, where $v\in[-\pi,\pi)$ and
$v\equiv u+\bar kt\pmod{2\pi}$. If $1/m\le|t|\le\pi$ then $|\Phi(u,t)|\le e^{-cm}$.
\item[(b)] $\int_{-\pi}^{\pi}|\Phi(u,t)|\,du\le Cm^{-1/2}e^{-cm^3t^2}$ for $|t|\le1/m$, and
$\le2\pi e^{-cm}$ for $1/m\le|t|\le\pi$.
\item[(c)] $\sup_c\mathbb P(T=c)\le Cm^{-1/2}$ and $\sup_{c,w}\mathbb P(T=c,\,Z=w)\le Cm^{-2}$.
\item[(d)] For every $R>0$ there are $c_R>0$ and $m_R$, depending only on $\eta$ and $R$, such that for
$m\ge m_R$ and all integers $c,w$ with
\begin{equation}\label{eq:llt-window}
  |c-\mathbb ET|\le R\sqrt m,\qquad \big|w-\bar kc-\mathbb E(Z-\bar kT)\big|\le Rm^{3/2},
\end{equation}
we have $\mathbb P(T=c,\,Z=w)\ge c_Rm^{-2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $p\in[0,1]$ and real $x$, $|1-p+pe^{ix}|^2=1-4p(1-p)\sin^2(x/2)\le\exp(-4p(1-p)\sin^2(x/2))$, and
$\pi_k(1-\pi_k)\ge\eta(1-\eta)$. Hence
\begin{equation}\label{eq:Phi-sin}
\begin{aligned}
  |\Phi(u,t)|&\le\exp\Big(-2\eta(1-\eta)\sum_k\sin^2\tfrac{u+kt}2\Big),\\
  \sum_k\sin^2\tfrac{u+kt}2&=\tfrac12\big(m-D_m(t)\cos v\big),
\end{aligned}
\end{equation}
where $D_m(t):=\sum_ke^{i(k-\bar k)t}=\sum_k\cos((k-\bar k)t)$ (real, because the offsets $k-\bar k$ are
symmetric about $0$); the identity uses $\sum_k\cos(u+kt)=\operatorname{Re}\big(e^{i(u+\bar kt)}D_m(t)\big)$.

Let $|t|\le1/m$. Then $|(k-\bar k)t|\le\frac12$, so $D_m(t)\ge m\cos\frac12\ge m/2$, and
$m-D_m(t)=\sum_k\big(1-\cos((k-\bar k)t)\big)\ge\frac13\sum_k(k-\bar k)^2t^2=\frac{m(m^2-1)}{36}t^2\ge\frac{m^3t^2}{48}$,
using $1-\cos x\ge x^2/3$ for $|x|\le1$ and $m^2-1\ge\frac34m^2$. With $1-\cos v\ge 2v^2/\pi^2$ on $[-\pi,\pi]$,
\[
  m-D_m(t)\cos v=(m-D_m(t))+D_m(t)(1-\cos v)\ge\frac{m^3t^2}{48}+\frac{m v^2}{\pi^2},
\]
and \eqref{eq:Phi-sin} gives the first claim.

Let $1/m\le|t|\le\pi$; it suffices to show $m-|D_m(t)|\ge c'm$ for some $c'>0$ depending on nothing, since
$m-D_m\cos v\ge m-|D_m|$. Expanding $|D_m(t)|^2=\sum_{k,l}e^{i(k-l)t}$ gives
$m^2-|D_m(t)|^2=4\sum_{r=1}^{m-1}(m-r)\sin^2(rt/2)$. If $m\ge8$ and $|t|\le2\pi/m$, keep the terms
$1\le r\le\lfloor m/4\rfloor$: there $|rt/2|\le\pi/4$, so $\sin^2(rt/2)\ge(8/\pi^2)(rt/2)^2$, and $m-r\ge 3m/4$;
since $\lfloor m/4\rfloor\ge m/8$, $\sum_{r\le m/4}r^2\ge(m/8)^3/3$, and so $m^2-|D_m|^2\ge c''m^4t^2$. Then
$m-|D_m|=(m^2-|D_m|^2)/(m+|D_m|)\ge c''m^3t^2/2\ge c''m/2$. If $m\ge8$ and $2\pi/m\le|t|\le\pi$, then
$|D_m(t)|=|\sin(mt/2)|/|\sin(t/2)|\le1/\sin(|t|/2)\le\pi/|t|\le m/2$. Finally, for each of the finitely many
$m\in\{2,\dots,7\}$, $m-|D_m(t)|$ is continuous and positive on the compact set $1/m\le|t|\le\pi$ (equality
$|D_m(t)|=m$ forces $t\in2\pi\mathbb Z$), hence bounded below by a positive constant.

(b) For fixed $t$, $u\mapsto v$ is a translation of the circle $\mathbb R/2\pi\mathbb Z$ and $|\Phi(\cdot,t)|$ is
$2\pi$-periodic, so for $|t|\le1/m$ the integral is at most
$e^{-cm^3t^2}\int_{\mathbb R}e^{-cmv^2}dv=(\pi/(cm))^{1/2}e^{-cm^3t^2}$. The second bound follows from (a), since $|\Phi|\le e^{-cm}$ on the whole range $1/m\le|t|\le\pi$.

(c) By Fourier inversion on $\mathbb Z$ and $\mathbb Z^2$,
$\mathbb P(T=c)\le\frac1{2\pi}\int_{-\pi}^{\pi}|\Phi(u,0)|du$ and
$\mathbb P(T=c,Z=w)\le\frac1{4\pi^2}\int_{-\pi}^{\pi}\int_{-\pi}^{\pi}|\Phi(u,t)|\,du\,dt$. Part (b) bounds the
first by $Cm^{-1/2}$ and the second by
$Cm^{-1/2}\int_{\mathbb R}e^{-cm^3t^2}dt+e^{-cm}\le Cm^{-2}$.

(d) Write $\mu_T=\mathbb ET$, $\tilde Z=Z-\bar kT$, $\mu_{\tilde Z}=\mathbb E\tilde Z$, $\tilde w=w-\bar kc$, and
$z_0=(x_0,y_0):=\big((c-\mu_T)/\sqrt m,\ (\tilde w-\mu_{\tilde Z})/m^{3/2}\big)$, so that \eqref{eq:llt-window}
says $|x_0|,|y_0|\le R$. By Fourier inversion,
$\mathbb P(T=c,Z=w)=\frac1{4\pi^2}\int\!\!\int_{[-\pi,\pi]^2}\Phi(u,t)e^{-i(uc+tw)}\,du\,dt$. For fixed $t$ the
integrand is $2\pi$-periodic in $u$ (as $T,c\in\mathbb Z$), so we may substitute $u=v-\bar kt$ with $v$ ranging
over $[-\pi,\pi]$; the integrand becomes $\mathbb E\exp\big(iv(T-c)+it(\tilde Z-\tilde w)\big)$. By (a) the part
$|t|>1/m$ contributes at most $e^{-cm}$ in absolute value. On $|t|\le1/m$ substitute $x=v\sqrt m$,
$y=tm^{3/2}$ ($dv\,dt=m^{-2}dx\,dy$):
\begin{equation}\label{eq:llt-inv}
  \Big|m^2\mathbb P(T=c,Z=w)-\frac1{4\pi^2}\int_{Q_m}\psi_m(\xi)e^{-i\xi\cdot z_0}\,d\xi\Big|\le m^2e^{-cm},
\end{equation}
where $Q_m=[-\pi\sqrt m,\pi\sqrt m]\times[-\sqrt m,\sqrt m]$ and
$\psi_m(x,y)=\mathbb E\exp\big(i x(T-\mu_T)/\sqrt m+iy(\tilde Z-\mu_{\tilde Z})/m^{3/2}\big)$ is the characteristic
function of the centred and scaled vector $Y_m$. By (a), $|\psi_m(\xi)|\le e^{-c|\xi|^2}$ on $Q_m$.

The covariance matrix $\Sigma_m$ of $Y_m$ satisfies
$\xi^{\mathsf T}\Sigma_m\xi=\frac1m\sum_k\pi_k(1-\pi_k)\big(x+y\frac{k-\bar k}m\big)^2$, which lies between
$\eta(1-\eta)$ and $\frac14$ times $x^2+y^2\frac{m^2-1}{12m^2}$ (the cross term vanishes as
$\sum_k(k-\bar k)=0$). Since $\frac{m^2-1}{12m^2}\in[\frac1{16},\frac1{12}]$, the eigenvalues of $\Sigma_m$ lie in
$[\lambda_-,\lambda_+]:=[\eta(1-\eta)/16,\ 1/4]$.

Fix $A\ge1$ and let $|\xi|\le A$, $m\ge 16A^2$. Write $\psi_m(\xi)=\prod_k\mathbb E e^{i\theta_k(V_k-\pi_k)}$ with
$\theta_k=x/\sqrt m+y(k-\bar k)/m^{3/2}$, so $|\theta_k|\le 2A/\sqrt m\le\frac12$. Taylor's theorem gives
$\mathbb Ee^{i\theta_k(V_k-\pi_k)}=1+\zeta_k$ with $\zeta_k=-\frac12\theta_k^2\pi_k(1-\pi_k)+r_k$,
$|r_k|\le|\theta_k|^3/6$, so $|\zeta_k|\le\theta_k^2\le\frac14$. With the principal logarithm,
$|\log(1+\zeta)-\zeta|\le|\zeta|^2$ for $|\zeta|\le\frac12$, hence
$\log\psi_m(\xi)=-\frac12\xi^{\mathsf T}\Sigma_m\xi+\varepsilon$ with
$|\varepsilon|\le\sum_k(|r_k|+\theta_k^4)\le m\big((2A)^3m^{-3/2}+(2A)^4m^{-2}\big)\le 32A^4m^{-1/2}$. For
$m\ge(64A^4)^2$ this gives $|\varepsilon|\le\frac12$ and
$|\psi_m(\xi)-e^{-\xi^{\mathsf T}\Sigma_m\xi/2}|\le2|\varepsilon|\le64A^4m^{-1/2}$.

Let $g_\Sigma(z)=\frac1{4\pi^2}\int_{\mathbb R^2}e^{-\xi^{\mathsf T}\Sigma\xi/2-i\xi\cdot z}d\xi
=(2\pi)^{-1}(\det\Sigma)^{-1/2}e^{-z^{\mathsf T}\Sigma^{-1}z/2}$. Splitting at $|\xi|=A$ (and noting $\{|\xi|\le
A\}\subset Q_m$ for $m\ge A^2$), \eqref{eq:llt-inv} and the two Gaussian majorants give, uniformly in $(c,w)$ and in
the probabilities $\pi_k\in[\eta,1-\eta]$,
\[
\begin{aligned}
  \big|m^2\mathbb P(T=c,Z=w)-g_{\Sigma_m}(z_0)\big|&\le
  \frac{\pi A^2\cdot64A^4}{4\pi^2\sqrt m}+m^2e^{-cm}\\
  &\quad+\frac1{4\pi^2}\int_{|\xi|>A}\big(e^{-c|\xi|^2}+e^{-\lambda_-|\xi|^2/2}\big)d\xi .
\end{aligned}
\]
For $|z_0|\le\sqrt2R$ we have $g_{\Sigma_m}(z_0)\ge(2\pi\lambda_+)^{-1}e^{-R^2/\lambda_-}=:2c_R$. Choose $A$ so that
the integral term is at most $c_R/2$, then $m_R$ so that the other two are at most $c_R/2$ together for $m\ge m_R$.
Then $m^2\mathbb P(T=c,Z=w)\ge c_R$.
\end{proof}

\subsection{Endpoint survival and conditional concentration}

\begin{lemma}\label{lem:survival}
\textup{(a)} Let $(S_k)$ be the walk with independent steps $\pm1$, $\mathbb P(X=1)=p=(1+e^{-a})^{-1}$, $a\ge0$.
If $a>0$ then $\mathbb P(S_k\ge0\ \forall k\ge0)=1-e^{-a}$. For every $K\ge1$,
$\mathbb P(S_k\ge0,\ 0\le k\le K)\le a+4K^{-1/2}$.

\textup{(b)} Let $0<\lambda\le4$ and $1\le K\le n/2$ (here $K$ need not equal $\lfloor n/4\rfloor$). Then $E'_K$
and $E''_K$ are independent under $\mathbb P_s$, have the same probability, and
$\lambda/5\le\mathbb P_s(E'_K)\le\lambda+4K^{-1/2}$. If $\lambda\sqrt K\ge1$, then
$\lambda^2/25\le\mathbb P_s(E_K)\le25\lambda^2$.
\end{lemma}

\begin{proof}
(Formalised: \texttt{Survival}, \texttt{SurvivalB}; the lower bound is proved there by the finite-horizon
form of the argument below, $\mathbb P(S_k\ge0,\,k\le K)\ge1-e^{-a}$, without the infinite walk.)
(a) Let $r=(1-p)/p=e^{-a}$. Then $\mathbb E r^{X}=pr+(1-p)r^{-1}=1$, so $r^{S_k}$ is a martingale. For $L\ge1$
let $\tau_L$ be the hitting time of $\{-1,L\}$; it is almost surely finite (a run of $L+1$ consecutive up steps
forces exit, and such runs occur almost surely), and $r^{S_{k\wedge\tau_L}}$ is bounded. Optional stopping gives
$1=q_Lr^{-1}+(1-q_L)r^L$ with $q_L=\mathbb P(S\text{ hits }-1\text{ before }L)$, so
$q_L=(1-r^L)/(r^{-1}-r^L)\to r$ as $L\to\infty$. The events $\{-1$ is hit before $L\}$ increase to $\{-1$ is
hit$\}$ as $L\to\infty$: if $-1$ is first hit at time $\tau<\infty$, it is hit before $L$ for every
$L>\max_{k\le\tau}S_k$. Hence
$\mathbb P(\text{hit }-1)=r$.

For the finite horizon, let $z\ge0$ with $z\equiv K\pmod2$. Reflecting in the level $-1$ the part of the walk
after its first visit to $-1$ maps the walks of length $K$ from $0$ to $z$ that visit $-1$ bijectively onto all
walks of length $K$ from $0$ to $-2-z$ (each of which visits $-1$); so the number of nonnegative walks ending at $z$ is
$\binom K{(K+z)/2}-\binom K{(K+z)/2+1}=\frac{z+1}{(K+z)/2+1}\binom K{(K+z)/2}$. All walks with endpoint $z$ have
the same probability, hence
$\mathbb P(S_k\ge0\ \forall k\le K,\ S_K=z)\le\frac{2(z+1)}{K+2}\mathbb P(S_K=z)$, and summing over $z\ge0$,
\[
  \mathbb P(S_k\ge0\ \forall k\le K)\le\tfrac2{K+2}\big(\mathbb E|S_K|+1\big)
  \le\tfrac2{K+2}\big(dK+\sqrt K+1\big)\le a+4K^{-1/2},
\]
with $d=2p-1=\tanh(a/2)\le a/2$, using $\mathbb E|S_K|\le|\mathbb ES_K|+(\operatorname{Var}S_K)^{1/2}\le dK+\sqrt K$.

(b) For $1\le k\le K\le n/2$ the logit $s(h-k)$ lies in $[\lambda/2,\lambda)$, because $n/2<h-k<n$. Realise
$U_k=\mathbf 1\{\xi_k\le p_k\}$ with independent uniform $\xi_k$; then the walk with the homogeneous logit
$\lambda/2$ lies below $(S_k)_{k\le K}$, which lies below the walk with homogeneous logit $\lambda$. As $E'_K$ is
increasing in the steps, part (a) gives $1-e^{-\lambda/2}\le\mathbb P_s(E'_K)\le\lambda+4K^{-1/2}$, and
$1-e^{-x}\ge\frac{1-e^{-2}}2x\ge\frac25x$ on $[0,2]$ gives the lower bound $\lambda/5$. By
Lemma~\ref{lem:reversal}, $(U'_1,\dots,U'_K)$ has the same law as $(U_1,\dots,U_K)$, so
$\mathbb P_s(E''_K)=\mathbb P_s(E'_K)$; and $E'_K,E''_K$ depend on disjoint sets of sites, as $K<2n-K+1$. If
$\lambda\sqrt K\ge1$ then $4K^{-1/2}\le4\lambda$, and the last claim follows.
\end{proof}

\begin{lemma}\label{lem:concentration}
Let $0<\lambda\le4$, $1\le K\le n/2$ and $\lambda\sqrt K\ge1$.
\textup{(a)} For real weights $(w_k)_{k\in B}$ with $|w_k|\le1$, put $Y=\sum_{k\in B}w_k(U_k-p_k)$. Then for
$|t|\le\lambda$,
\[
  \mathbb E_s\big[e^{tY}\,\big|\,E_K\big]\le900\,e^{Kt^2/4}.
\]
\textup{(b)} Let $L:=(\log7200)^{1/2}$ and
\[
  G:=\Big\{|C_B-\mathbb E_sC_B|\le L\sqrt K,\ \ \big|(W_B-hC_B)-\mathbb E_s(W_B-hC_B)\big|\le nL\sqrt K\Big\}.
\]
If $\lambda\sqrt K\ge2L$, then $\mathbb P_s(G\mid E_K)\ge\frac12$.
\end{lemma}

\begin{proof}
(Formalised: \texttt{Concentration}.)
(a) Let $\mathbb Q$ be the law with $d\mathbb Q/d\mathbb P_s=e^{tY}/\mathbb E_se^{tY}$. Under $\mathbb Q$ the $U_k$
are still independent; for $k\in B$ the logit of $U_k$ becomes $s(h-k)+tw_k$, and the others are unchanged. By
Hoeffding's lemma \cite{Hoeffding1963} ($\mathbb Ee^{u(X-\mathbb EX)}\le e^{u^2(b-a)^2/8}$ for $a\le X\le b$)
applied to $U_k\in[0,1]$, $\mathbb E_se^{tY}=\prod_{k\in B}\mathbb E_se^{tw_k(U_k-p_k)}\le e^{2K\cdot t^2/8}$. Under
$\mathbb Q$ the first $K$ logits are less than $\lambda+|t|$, and so are the logits of the reversed variables
$U'_i=1-U_{2n+1-i}$, $i\le K$ (these are $s(h-i)-tw_{2n+1-i}$). The coupling and Lemma~\ref{lem:survival}(a) used
in the proof of Lemma~\ref{lem:survival}(b) therefore give
$\mathbb Q(E_K)=\mathbb Q(E'_K)\mathbb Q(E''_K)\le(\lambda+|t|+4K^{-1/2})^2\le36\lambda^2$. Hence
$\mathbb E_s[e^{tY};E_K]=\mathbb E_s[e^{tY}]\,\mathbb Q(E_K)\le36\lambda^2e^{Kt^2/4}$, and dividing by
$\mathbb P_s(E_K)\ge\lambda^2/25$ proves (a).

(b) Apply (a) with the weights $w_k=\pm1$ and $w_k=\pm(k-h)/n$ (note $|k-h|<n$); the corresponding $Y$ are
$\pm(C_B-\mathbb E_sC_B)$ and $\pm\big((W_B-hC_B)-\mathbb E_s(W_B-hC_B)\big)/n$. With $t=2L/\sqrt K\le\lambda$,
Markov's inequality gives $\mathbb P_s(Y>L\sqrt K\mid E_K)\le900e^{-tL\sqrt K+Kt^2/4}=900e^{-L^2}$ for each of
the four choices. So $\mathbb P_s(G^c\mid E_K)\le3600e^{-L^2}=\frac12$.
\end{proof}

\subsection{Height tail and exponential moment of the area}

\begin{lemma}[Lemma A]\label{lem:height}
Let $M$ be the maximal height of a uniform Dyck path of semilength $n\ge1$, and $C_A:=18432$. Then
\begin{equation}\label{eq:height-tail}
  \mathbb P(M\ge h)\le C_A\,e^{-h^2/(8n)}\qquad(h\ge1),
\end{equation}
and for every $t\ge0$ and $\sigma\ge0$, with $\Sigma:=\sigma n^{3/2}$,
\begin{equation}\label{eq:exp-moment}
  \mathbb Ee^{tM}\le(1+C_A)e^{4nt^2},\qquad \mathbb Ee^{\sigma J}\le(1+C_A)e^{4\Sigma^2}.
\end{equation}
\end{lemma}

\begin{proof}
Write $c_x:=\binom{2n}{n+x}$ for $x\in\mathbb Z$ (zero for $|x|>n$), so $c_{-x}=c_x$, and $C_n=c_0-c_1=c_0/(n+1)$.

\emph{Reflection count} (formalised: \texttt{Reflection}). Let $d:=h+1$. For $L\ge0$ and integers $0\le a,x\le h-1$
let $N_L(a,x)$ be the number of $\pm1$ walks of length $L$ from $a$ to $x$ staying in $[0,h-1]$, and
$F_L(y)=\binom L{(L+y)/2}$ (zero unless $L+y$ is even and $|y|\le L$), the number of unrestricted walks of length
$L$ with displacement $y$. Put $R_L(a):=\sum_{k\in\mathbb Z}\big(F_L(x-a+2kd)-F_L(x+a+2+2kd)\big)$, a finite sum,
defined for all integers $a$. Since $F_{L+1}(y)=F_L(y-1)+F_L(y+1)$, we have $R_{L+1}(a)=R_L(a+1)+R_L(a-1)$.
Moreover $R_L(-1)=0$ term by term, and $R_L(h)=\sum_k\big(F_L(y+2kd)-F_L(y+2(k+1)d)\big)=0$ with $y=x-h$, a
telescoping sum. For $L=0$ and $0\le a\le h-1$: $|x-a|\le h-1<2d$ forces $k=0$ in the first sum, and
$2\le x+a+2\le 2h<2d$ makes the second sum empty, so $R_0(a)=\mathbf 1\{a=x\}$. The counts $N_L(a,x)$ satisfy the
same recurrence for $0\le a\le h-1$ with $N_L(-1,x)=N_L(h,x)=0$ and the same initial values, so $N_L=R_L$ on
$[0,h-1]$ by induction on $L$. With $L=2n$, $a=x=0$ and $F_{2n}(2y)=c_y$:
$\#\{M\le h-1\}=\sum_{k\in\mathbb Z}(c_{kd}-c_{kd+1})$. The term $k=0$ is $C_n$; using $c_{-x}=c_x$ to rewrite
the terms $k<0$,
\begin{equation}\label{eq:height-reflection}
  \#\{M\ge h\}=C_n-\#\{M\le h-1\}=\sum_{k\ge1}T(kd),\qquad T(x):=c_{x-1}-2c_x+c_{x+1}.
\end{equation}

\emph{Per-term bound} (formalised: \texttt{Binomial}, \texttt{TailBound}). We show $T(x)\le2048\,C_ne^{-x^2/(4n)}$
for all $x\ge1$. Two facts: first, for $0\le x\le n$,
$c_x/c_0=\prod_{i=1}^x\frac{n-i+1}{n+i}=\prod_{i=1}^x\big(1-\frac{2i-1}{n+i}\big)\le\exp\big(-\sum_{i=1}^x\frac{2i-1}{2n}\big)=e^{-x^2/(2n)}$.
Second, for $1\le x\le n-1$, from $c_{x-1}=c_x\frac{n+x}{n-x+1}$ and $c_{x+1}=c_x\frac{n-x}{n+x+1}$,
\[
  T(x)=c_x\,\frac{4x^2-2n-2}{(n+1)^2-x^2}.
\]
\emph{Case $2x\le n$.} The denominator is at least $\frac34(n+1)^2$ and the numerator at most $4x^2$, so
$T(x)\le\frac{16}3\frac{x^2}{n+1}C_ne^{-x^2/(2n)}$; with $u=x^2/(4n)$ and $ue^{-u}\le1$,
$\frac{x^2}{n+1}e^{-x^2/(4n)}\le4$, so $T(x)\le\frac{64}3C_ne^{-x^2/(4n)}$.
\emph{Case $n<2x$, $x\le n$.} If $x\le n-1$ the denominator is at least $(n+1)^2-(n-1)^2=4n\ge n+1$, so
$T(x)\le4x^2C_ne^{-x^2/(2n)}$. If $x=n$ then $T(n)=c_{n-1}-2c_n=2n-2$; the first fact gives $1=c_n\le c_0e^{-n/2}=(n+1)C_ne^{-n/2}$, so
$T(n)\le\frac{4n^2}{n+1}\le4n^2C_ne^{-n/2}$. In both sub-cases $x^2/(4n)>n/16$, so
$4x^2e^{-x^2/(4n)}\le4n^2e^{-n/16}=1024\,(n/16)^2e^{-n/16}\le2048$ (as $y^2e^{-y}\le2$), and
$T(x)\le2048\,C_ne^{-x^2/(4n)}$.
\emph{Case $x=n+1$.} $T(n+1)=c_n=1$. Since $\binom{2n}n\ge4^n/(2n+1)$ and $(2n+1)(n+1)\le4\cdot2^n$ (induction on
$n$), $C_n\ge2^n/4$; and $(n+1)^2/(4n)\le n/4+3/4$. As $e^{1/4}<2$,
$2048\,C_ne^{-(n+1)^2/(4n)}\ge512\,(2e^{-1/4})^ne^{-3/4}\ge512e^{-3/4}>1$.
\emph{Case $x\ge n+2$.} All three binomials vanish and $T(x)=0$.

\emph{Summation.} If $d^2<n$ then $h^2<n$ and $C_Ae^{-h^2/(8n)}\ge C_Ae^{-1/8}>1$, so \eqref{eq:height-tail} holds
because its left side is a probability. If $d^2\ge n$, then for $k\ge1$, $\frac{k^2d^2}{4n}\ge\frac{d^2}{8n}+\frac{kd^2}{8n}\ge\frac{d^2}{8n}+\frac
k8$ (because $\frac{k^2}4\ge\frac18+\frac k8$ for $k\ge1$), so by \eqref{eq:height-reflection}
\[
  \mathbb P(M\ge h)=\frac1{C_n}\sum_{k\ge1}T(kd)\le2048\,e^{-d^2/(8n)}\sum_{k\ge1}e^{-k/8}\le2048\cdot9\,e^{-h^2/(8n)},
\]
using $e^{-1/8}\le8/9$ and $d>h$. This is \eqref{eq:height-tail}.

\emph{Exponential moment} (formalised: \texttt{ExpMoment}, and for the uniform Dyck law, with $J\le nM$,
\texttt{HighFreq}). Let $q_k=\mathbb P(M=k)$, $0\le k\le n$, and
$a_k:=e^{k^2/(16n)}$. Since $tk\le4nt^2+k^2/(16n)$ (arithmetic and geometric means),
$\mathbb Ee^{tM}\le e^{4nt^2}\sum_kq_ka_k$. Abel summation gives
$\sum_kq_ka_k=a_0+\sum_{k\ge1}(a_k-a_{k-1})\mathbb P(M\ge k)$, with $a_0=1$, $a_k\ge a_{k-1}$ and, by
\eqref{eq:height-tail}, $\mathbb P(M\ge k)\le C_A/a_k^2$. Since
$\frac{a_k-a_{k-1}}{a_k^2}\le\frac{a_k-a_{k-1}}{a_ka_{k-1}}=\frac1{a_{k-1}}-\frac1{a_k}$, the sum telescopes and is
at most $C_A/a_0$. So $\mathbb Ee^{tM}\le(1+C_A)e^{4nt^2}$. Finally $\sum_kS_k\le2nM$ gives $J\le nM$, and the
first bound with $t=\sigma n$ gives $\mathbb Ee^{\sigma J}\le(1+C_A)e^{4\sigma^2n^3}$.
\end{proof}

\subsection{The tilted characteristic function at high frequency}
We use Theorem~\ref{thm:cf} in the form: there are $C_1\ge1$ and $c_1>0$ such that for all $n\ge1$ and real $y$,
\begin{equation}\label{eq:I1}
  |f(iy)|\le C_1C_n\exp\big(-c_1n\|y\|^{2/3}\big),\qquad \|y\|:=\operatorname{dist}(y,2\pi\mathbb Z);
\end{equation}
this is Theorem~\ref{thm:cf} for $|y|\le\pi$, since $f(iy)=C_n\mathbb Ee^{iyJ}$, and extends to all $y$ because
$f(iy)$ is $2\pi$-periodic in $y$.

\begin{lemma}[Lemma B]\label{lem:threelines}
For all $n\ge1$, $s>0$ and $\theta_0$ with $4s\le|\theta_0|\le\pi$,
\[
  |\varphi_s(\theta_0)|\le\sqrt{C_1}\,\big(\mathbb Ee^{2sJ}\big)^{1/2}\exp\Big(-\frac{c_1}4\,n\Big(\frac{|\theta_0|}2\Big)^{2/3}\Big).
\]
\end{lemma}

\begin{proof}
The coefficients of $f$ are real, so $f(\bar z)=\overline{f(z)}$, hence $|\varphi_s(-\theta)|=|\varphi_s(\theta)|$, and we may
assume $\theta_0>0$. Put $\sigma=2s$, $\alpha:=4c_1n(\theta_0/2)^{2/3}/\theta_0^2$ and
$F(z):=f(z)\exp\big(\alpha(z-i\theta_0)^2\big)$. For $z=x+iy$,
\[
  |\exp(\alpha(z-i\theta_0)^2)|=\exp\big(\alpha(x^2-(y-\theta_0)^2)\big),
\]
and $|f(z)|\le f(x)$ because $f$ has
nonnegative coefficients. So $F$ is entire and $|F|\le f(\sigma)e^{\alpha\sigma^2}$ on the closed strip
$0\le\operatorname{Re}z\le\sigma$. By Hadamard's three-lines theorem \cite{Conway1978}
applied to $F$ (holomorphic on the open strip, continuous and bounded on its closure), with
$\mathcal M_x:=\sup_y|F(x+iy)|$, we get $|F(s+i\theta_0)|\le\mathcal M_0^{1/2}\mathcal M_\sigma^{1/2}$.

\emph{The line $x=0$.} If $|y-\theta_0|\le\theta_0/2$ then $y\in[\theta_0/2,3\theta_0/2]\subset[0,3\pi/2]$, so
$\|y\|\ge\min(\theta_0/2,\,2\pi-3\theta_0/2)=\theta_0/2$ (as $\theta_0\le\pi$), and \eqref{eq:I1} gives
\[
  |F(iy)|\le|f(iy)|\le C_1C_n\exp\big(-c_1n(\theta_0/2)^{2/3}\big).
\]
If $|y-\theta_0|>\theta_0/2$ then
$|F(iy)|\le C_ne^{-\alpha\theta_0^2/4}=C_n\exp(-c_1n(\theta_0/2)^{2/3})$. As $C_1\ge1$,
$\mathcal M_0\le C_1C_n\exp(-c_1n(\theta_0/2)^{2/3})$.

\emph{The line $x=\sigma$.} $\mathcal M_\sigma\le f(2s)e^{4\alpha s^2}$.

\emph{Conclusion.} $|F(s+i\theta_0)|=|f(s+i\theta_0)|e^{\alpha s^2}$, so
\[
  |f(s+i\theta_0)|\le(C_1C_nf(2s))^{1/2}\exp\Big(-\frac{c_1}2n(\theta_0/2)^{2/3}+\alpha s^2\Big).
\]
Since
$s\le\theta_0/4$, $\alpha s^2\le\frac{c_1}4n(\theta_0/2)^{2/3}$. Finally $f(s)\ge f(0)=C_n$ and
$f(2s)=C_n\mathbb Ee^{2sJ}$ give $(C_nf(2s))^{1/2}/f(s)\le(\mathbb Ee^{2sJ})^{1/2}$. The lemma is formalised as stated, with the
constants of Theorem~\ref{thm:cf} (\texttt{TiltedCF.lemma\_threelines}, which composes \texttt{CFBound.cf\_bound} with
the three-lines step of \texttt{ThreeLines}); the facts $0\le J\le n^2$ and the $2\pi$-periodicity it needs are proved
there.
\end{proof}

\begin{corollary}\label{cor:highfreq}
Let $c_2:=c_1 2^{-8/3}$, $C_3:=(C_1(1+C_A))^{1/2}$ and, for $S\ge1$,
\[
  t_S:=\max\big((16S^2/c_2)^{3/2},\,4S\big)\le C_2S^3,\qquad C_2:=\max\big((16/c_2)^{3/2},4\big).
\]
For $n\ge1$, $s>0$ and $t_S\le|t|\le\pi n^{3/2}$ (with $\theta=tn^{-3/2}$),
$|\varphi_s(\theta)|\le C_3\exp\big(-\frac{c_2}2|t|^{2/3}\big)$.
\end{corollary}

\begin{proof}
(Formalised: \texttt{HighFreq}.)
$|t|\ge4S$ means $|\theta|\ge4s$, and $|\theta|\le\pi$. By Lemma~\ref{lem:height} with $\sigma=2s$, i.e.
$\Sigma=2S$, $\mathbb Ee^{2sJ}\le(1+C_A)e^{16S^2}$. Also $n(|\theta|/2)^{2/3}=2^{-2/3}|t|^{2/3}$, so
Lemma~\ref{lem:threelines} gives $|\varphi_s(\theta)|\le C_3\exp(8S^2-c_2|t|^{2/3})$, and $8S^2\le\frac{c_2}2|t|^{2/3}$
because $|t|\ge(16S^2/c_2)^{3/2}$.
\end{proof}

\subsection{Interior violations}

\begin{lemma}[Lemma C]\label{lem:violations}
Let $n\ge8$, $K=\lfloor n/4\rfloor$, $0<\lambda\le4$, and $c_3:=1/2304$. Then
\[
  \mathbb P_s(V_L)\le4\,e^{-c_3S^2}.
\]
If moreover $S\ge3$, then $\mathbb P_s(E'_K\cap V_L)\le\mathbb P_s(E'_K)\,\mathbb P_s(V_L)\le20\,\lambda\,e^{-c_3S^2}$.
The same bounds hold with $(E''_K,V_R)$ in place of $(E'_K,V_L)$.
\end{lemma}

\begin{proof}
(Formalised: \texttt{Violations}, including Harris's inequality.)
Let $\ell:=\lfloor n/2\rfloor$ and $a:=\lambda/4\le1$. For $k\le\ell$ the logit of $p_k$ is $s(h-k)\ge\lambda/2=2a$,
so $2p_k-1=\tanh(s(h-k)/2)\ge\tanh a$ and
\[
  \mathbb E_se^{-aX_k}=p_ke^{-a}+(1-p_k)e^{a}\le e^{-a^2/3}=e^{-\lambda^2/48}
\]
(formalised: \texttt{StepIneq}; the proof is $p e^{-a}+(1-p)e^a=\cosh a-(2p-1)\sinh a\le\cosh a-\tanh a\sinh a
=1/\cosh a$ and $\cosh a\ge1+a^2/2\ge(1-a^2/3)^{-1}\ge e^{a^2/3}$ for $a^2\le1$). Hence $Y_k:=e^{-aS_k}$,
$0\le k\le\ell$, is a nonnegative supermartingale for the filtration of the steps, with
$\mathbb E_sY_k\le e^{-\lambda^2k/48}$. Note $S_k<0$ if and only if $S_k\le-1$.

(i) Let $\tau$ be the first $k\in[K,\ell]$ with $Y_k\ge e^{a}$, and $\tau=\ell$ if there is none. By optional
stopping for the bounded stopping times $K\le\tau\le\ell$ \cite{Williams1991},
$\mathbb E_sY_\tau\le\mathbb E_sY_K$, so $\mathbb P_s(S_k\le-1\text{ for some }K\le k\le\ell)\le
e^{-a}\mathbb E_sY_K\le e^{-\lambda^2K/48}$.

(ii) With $y:=\lambda n/48$, Markov's inequality gives
$\mathbb P_s(S_\ell\le y)\le e^{ay}\mathbb E_sY_\ell\le\exp\big(\frac{\lambda^2n}{192}-\frac{\lambda^2(n-1)}{96}\big)
=\exp\big(-\frac{\lambda^2n}{192}+\frac{\lambda^2}{96}\big)$.

(iii) For $\ell<k\le n$ the logit $s(h-k)$ is positive, so $\mathbb E_sX_k\ge0$. Let $Y'_k:=S_k-S_\ell$ and
$N_k:=Y'_k-\mathbb E_sY'_k$ for $\ell\le k\le n$, a martingale; for $u>0$, $e^{-uN_k}$ is a nonnegative submartingale.
Doob's submartingale inequality \cite{Williams1991}
and Hoeffding's lemma \cite{Hoeffding1963} (each $X_k\in[-1,1]$) give
$\mathbb P_s(\min_{\ell\le k\le n}N_k\le-y)\le e^{-uy}\mathbb E_se^{-uN_n}\le e^{-uy+u^2(n-\ell)/2}$. With
$u=y/(n-\ell)$ and $n-\ell\le(n+1)/2$ this is at most $\exp(-y^2/(n+1))\le\exp\big(-\frac{\lambda^2(n-1)}{2304}\big)$.
Since $\mathbb E_sY'_k\ge0$, $\{Y'_k\le-y\}\subset\{N_k\le-y\}$.

If $S_k\le-1$ for some $K<k\le n$, then either this happens for some $k\le\ell$ (event (i)), or $S_\ell\le y$
(event (ii)), or $S_\ell>y$ and $Y'_k=S_k-S_\ell<-y$ for some $\ell<k\le n$ (event (iii)). Using $K\ge(n-3)/4$,
$\lambda^2n=S^2$ and $\lambda^2\le16$, the three bounds are at most $e^{1/4}e^{-S^2/192}$, $e^{1/6}e^{-S^2/192}$ and
$e^{1/144}e^{-S^2/2304}$, whose sum is at most $4e^{-c_3S^2}$.

The event $E'_K$ is increasing and $V_L$ is decreasing in $(U_1,\dots,U_n)$, which are independent under
$\mathbb P_s$. Harris's inequality \cite{Harris1960}
gives $\mathbb P_s(E'_K\cap V_L)\le\mathbb P_s(E'_K)\mathbb P_s(V_L)$. If $S\ge3$ then
$\lambda\sqrt K\ge\lambda\sqrt{n/8}\ge S/3\ge1$, so Lemma~\ref{lem:survival}(b) gives
$\mathbb P_s(E'_K)\le5\lambda$. The last sentence follows from Lemma~\ref{lem:reversal}: $\rho$ preserves
$\mathbb P_s$ and maps $E'_K$, $V_L$ to $E''_K$, $V_R$ (the definitions of $E''_K,V_R$ through $U'$ are exactly
those of $E'_K,V_L$ through $U$, so this holds without restricting to $\{C=n\}$).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:large}}
Fix the constants of Lemmas~\ref{lem:smoothing} (with $\eta=(1+e^4)^{-1}$), \ref{lem:concentration}
($L=(\log7200)^{1/2}$) and Corollary~\ref{cor:highfreq}, and put $R:=L+1$. Let $n\ge8$, $0<s\le4/n$ (so
$0<\lambda\le4$), $S\ge3$ and $K=\lfloor n/4\rfloor$; then $\lambda\sqrt K\ge S/3\ge1$, and
Lemma~\ref{lem:survival}(b) gives
\begin{equation}\label{eq:EK}
  \lambda^2/25\le\mathbb P_s(E_K)\le25\lambda^2 .
\end{equation}
All constants $c,C$ below depend only on these fixed choices, not on $n$, $s$ or $j$. By \eqref{eq:eta} every
block of consecutive sites satisfies the hypothesis of Lemma~\ref{lem:smoothing}.

\emph{Fourier inversion.} $D_j$ is supported on $0\le j\le N$ and $\Psi(\theta)=\sum_jD_je^{i\theta j}$. By Fourier
inversion on $\mathbb Z$, $D_j=\frac1{2\pi}\int_{-\pi}^{\pi}\Psi(\theta)e^{-ij\theta}d\theta$ for every integer
$j$, so $D_{j+1}-D_j=\frac1{2\pi}\int_{-\pi}^{\pi}\Psi(\theta)e^{-ij\theta}(e^{-i\theta}-1)d\theta$ and, since
$|e^{-i\theta}-1|\le|\theta|$,
\begin{equation}\label{eq:fourier-diff}
  |D_{j+1}-D_j|\le\frac1{2\pi}\int_{-\pi}^{\pi}|\theta|\,|\Psi(\theta)|\,d\theta
\end{equation}
(formalised: \texttt{Fourier}).

\emph{Step 1 (normaliser).} By \eqref{eq:dyck-split}, $\mathbb P_s(C=n,\mathcal D)\le\mathbb P_s(C=n,E_K)$.
Conditionally on the boundary variables, $\{C=n\}$ requires $T_I=n-C_B$, and the central block has $m\ge3n/2$
sites; by Lemma~\ref{lem:smoothing}(c), $\mathbb P_s(T_I=c)\le Cm^{-1/2}$ for every $c$. As $E_K$ depends only on the
boundary,
\begin{equation}\label{eq:normaliser}
  \mathbb P_s(C=n,\mathcal D)\le Cn^{-1/2}\,\mathbb P_s(E_K)\le C_4\lambda^2n^{-1/2}.
\end{equation}

\emph{Step 2 (main term).} By \eqref{eq:dyck-split}, $\Psi=\Psi_1-\Psi_2$ with
$\Psi_1(\theta):=\mathbb E_s[e^{i\theta J};C=n,E_K]$ and $\Psi_2(\theta):=\mathbb E_s[e^{i\theta J};C=n,E_K,V]$. On
$\{C=n\}$, $J=n^2-W_B-Z_I$. Conditionally on the boundary variables,
\[
\begin{aligned}
  \big|\mathbb E_s\big[e^{-i\theta Z_I}\mathbf 1\{T_I=n-C_B\}\,\big|\,U_B\big]\big|
  &=\Big|\frac1{2\pi}\int_{-\pi}^{\pi}\Phi_I(u,-\theta)e^{-iu(n-C_B)}du\Big|\\
  &\le\frac1{2\pi}\int_{-\pi}^{\pi}|\Phi_I(u,-\theta)|\,du,
\end{aligned}
\]
where $\Phi_I$ is the joint characteristic function of $(T_I,Z_I)$. Lemma~\ref{lem:smoothing}(b) and
\eqref{eq:EK}, with $m^3\theta^2\ge t^2$ and $e^{-cm}\le e^{-cn}$, give for all $|\theta|\le\pi$
\begin{equation}\label{eq:Psi1}
  |\Psi_1(\theta)|\le\mathbb P_s(E_K)\,\frac1{2\pi}\int_{-\pi}^{\pi}|\Phi_I(u,-\theta)|\,du
  \le C_5\lambda^2n^{-1/2}\exp\big(-c_5\min(t^2,n)\big).
\end{equation}

\emph{Step 3 (violation term).} $|\Psi_2(\theta)|\le\mathbb P_s(C=n,E_K,V_L)+\mathbb P_s(C=n,E_K,V_R)$. The events
$E'_K$ and $V_L$ depend on $U_1,\dots,U_n$ and $E''_K$ on $U_{2n-K+1},\dots,U_{2n}$. Conditionally on these
variables, $\{C=n\}$ requires the sum over the block $\{n+1,\dots,2n-K\}$ of $n-K\ge3n/4$ consecutive sites to take
a prescribed value, which has probability at most $Cn^{-1/2}$ by Lemma~\ref{lem:smoothing}(c). With
Lemma~\ref{lem:violations} and Lemma~\ref{lem:survival}(b),
\[
  \mathbb P_s(C=n,E_K,V_L)\le Cn^{-1/2}\,\mathbb P_s(E'_K\cap V_L)\,\mathbb P_s(E''_K)\le Cn^{-1/2}\cdot20\lambda e^{-c_3S^2}\cdot5\lambda .
\]
By Lemma~\ref{lem:reversal} ($\rho$ preserves $\mathbb P_s$ and $\{C=n\}$, and maps $E_K\cap V_L$ to
$E_K\cap V_R$) the second probability is equal to the first. Hence for all $\theta$,
\begin{equation}\label{eq:Psi2}
  |\Psi_2(\theta)|\le C_6\lambda^2n^{-1/2}e^{-c_3S^2}.
\end{equation}

\emph{Step 4 (integration).} Substitute $\theta=tn^{-3/2}$ in \eqref{eq:fourier-diff}:
$\int_{-\pi}^{\pi}|\theta||\Psi(\theta)|d\theta=n^{-3}\int_{|t|\le\pi n^{3/2}}|t||\Psi(tn^{-3/2})|dt$. On
$|t|\le t_S$ use $|\Psi|\le|\Psi_1|+|\Psi_2|$ with \eqref{eq:Psi1}, \eqref{eq:Psi2}; on
$t_S<|t|\le\pi n^{3/2}$ use \eqref{eq:Psi-phi}, \eqref{eq:normaliser} and Corollary~\ref{cor:highfreq}. This gives
\[
\begin{aligned}
  \int_{-\pi}^{\pi}|\theta||\Psi(\theta)|d\theta\le\lambda^2n^{-7/2}\Big[&C_5\int_{|t|\le t_S}|t|e^{-c_5\min(t^2,n)}dt
  +C_6t_S^2e^{-c_3S^2}\\
  &+C_4C_3\int_{\mathbb R}|t|e^{-c_2|t|^{2/3}/2}dt\Big].
\end{aligned}
\]
The first integral is at most $\int_{\mathbb R}|t|e^{-c_5t^2}dt+t_S^2e^{-c_5n}$, and $t_S\le C_2S^3\le
C_2(4\sqrt n)^3$ because $S=\lambda\sqrt n\le4\sqrt n$; so it is bounded by a constant. The second term is at most
$C_6C_2^2\sup_{S\ge1}S^6e^{-c_3S^2}<\infty$, and the third is a finite constant. Hence, for every integer $j$,
\begin{equation}\label{eq:adjdiff}
  |D_{j+1}-D_j|\le C_7\lambda^2n^{-7/2}.
\end{equation}

\emph{Step 5 (local lower bound).} Let $|j-M_n(s)|\le1$ and $T_j:=\mathbb P_s(E_K,\ C=n,\ W=n^2-j)$.
Conditionally on the boundary variables, the event $\{C=n,W=n^2-j\}$ is $\{T_I=c,Z_I=w\}$ with $c=n-C_B$ and
$w=n^2-j-W_B$. The central block has midpoint $\bar k=h$. Since $\mathbb E_sC=n$, $c-\mathbb E_sT_I=-(C_B-\mathbb E_sC_B)$;
and since $\mathbb E_sW=n^2-M_n(s)$ and $hn=h\,\mathbb E_sC$,
\[
  w-hc-\mathbb E_s(Z_I-hT_I)=\big(M_n(s)-j\big)-\big[(W_B-hC_B)-\mathbb E_s(W_B-hC_B)\big].
\]
On the event $G$ of Lemma~\ref{lem:concentration}(b), using $K\le m$ and $n\le\frac23m$, the first deviation is at
most $L\sqrt K\le R\sqrt m$ and the second at most $1+nL\sqrt K\le(L+1)m^{3/2}=Rm^{3/2}$. Lemma~\ref{lem:smoothing}(d)
applies for $m\ge m_R$; with Lemma~\ref{lem:concentration}(b) (which needs $\lambda\sqrt K\ge2L$, guaranteed by
$S\ge6L$) and \eqref{eq:EK},
\[
  T_j\ge c_Rm^{-2}\,\mathbb P_s(E_K\cap G)\ge\tfrac12c_Rm^{-2}\,\mathbb P_s(E_K)\ge c_8\lambda^2n^{-2}.
\]
By \eqref{eq:dyck-split}, $0\le T_j-D_j=\mathbb P_s(E_K,V,C=n,W=n^2-j)$. Exactly as in Step 3, conditioning on
$U_1,\dots,U_n$ and the last $K$ variables leaves the free block $\{n+1,\dots,2n-K\}$, whose count and weighted sum
are both prescribed; Lemma~\ref{lem:smoothing}(c) bounds the conditional probability by $C(n-K)^{-2}\le Cn^{-2}$.
With Lemma~\ref{lem:violations}, Lemma~\ref{lem:survival}(b) and the reversal for the $V_R$ part,
$T_j-D_j\le C_9\lambda^2n^{-2}e^{-c_3S^2}$. If $S\ge S_1''$, where $C_9e^{-c_3(S_1'')^2}\le c_8/2$, then
\begin{equation}\label{eq:Dlower}
  D_j\ge\tfrac12c_8\lambda^2n^{-2}>0 .
\end{equation}

\emph{Step 6.} By \eqref{eq:D-ratio}, $b_n(j)>0$ and, dividing \eqref{eq:adjdiff} by \eqref{eq:Dlower},
\[
  \Big|e^s\frac{b_n(j+1)}{b_n(j)}-1\Big|=\frac{|D_{j+1}-D_j|}{D_j}\le\frac{2C_7}{c_8}\,n^{-3/2}=:C_*n^{-3/2}.
\]
This proves the first statement with $S_1:=\max(3,\,6L,\,S_1'',\,C_*+1)$ and $n_1$ so large that $n_1\ge15$ and
$2n_1-2\lfloor n_1/4\rfloor\ge m_R$. The constant $C_*$ does not depend on $S_1$, so including $C_*+1$ in $S_1$ is
not circular.

\emph{Step 7 (decrease and covering).} Let $n\ge n_1$ and let $j$ be an integer with $\beta n^{3/2}\le j\le N/2$,
$\beta=S_1/6$. By Lemma~\ref{lem:saddle}, $M_n$ is continuous and strictly increasing with $M_n(0)=-n/2<j$ and
$M_n(4/n)>N/2\ge j$, so there is a unique $s\in(0,4/n)$ with $M_n(s)=j$. By Lemma~\ref{lem:saddle}(b),
$S=sn^{3/2}\ge6(j+n/2)/n^{3/2}\ge6\beta=S_1$. The first statement applies at this $j$, and as $S>C_*$,
\[
  e^s\frac{b_n(j+1)}{b_n(j)}\le1+C_*n^{-3/2}<1+Sn^{-3/2}=1+s\le e^s,
\]
that is, $b_n(j+1)<b_n(j)$. \qed

\begin{remark}
Every constant in this section is explicit: $\eta$, $L$ and $C_A$ are given numbers, and $c,C,c_R,m_R$ in
Lemma~\ref{lem:smoothing} can be read off from its proof (part (d) is proved with an explicit error term). The
resulting values of $S_1$, $C_*$ and $n_1$ inherit the size of $C_1$ and $c_1$ from Theorem~\ref{thm:cf} and
are astronomically large.
\end{remark}

\section{The tail beyond half the maximal area}\label{sec:tail}   

Beyond $j=N/2$ we use the complementary description $a_n(k)=b_n(N-k)$ and an injection argument of
Livingstone--Wagner type, in the form given by Pouzet and Rosenberg \cite{PouzetRosenberg1986}
for principal ideals of relational structures. The statement is therefore not new: weak decrease of $b_n$
beyond $N/2$ follows from their theorem through the staircase description. We give a short self-contained proof,
which is also formalised.

\begin{theorem}\label{thm:tail}
Let $m\ge1$ and $N=m(m+1)/2$. For $1\le k$ and $2k<N$, the number of partitions of $k$ inside the staircase
$(m,m-1,\dots,1)$ is at most the number of partitions of $k+1$ inside it. Consequently (with $m=n-1$)
$b_n(j)\ge b_n(j+1)$ for $N/2\le j\le N-2$, and $b_n(N-1)=b_n(N)=1$.
\end{theorem}

Let $X$ be a set of $N$ points split into classes $X_1,\dots,X_m$ with $|X_i|=i$. For $A\subseteq X$ let
$\tau(A)$ be the multiset $\{|A\cap X_i|: 1\le i\le m\}$, the \emph{type} of $A$.

\begin{lemma}\label{lem:types}
The types of $k$-subsets of $X$ are in bijection with the partitions of $k$ inside the staircase
$(m,\dots,1)$.
\end{lemma}

\begin{proof}
Sorting a type in decreasing order gives a partition $\lambda_1\ge\dots\ge\lambda_m\ge0$ of $k$; sorted
sequences are determined by their multisets, so the map is injective. It lands inside the staircase: if
$\lambda_j>m+1-j$ for some $j$ then at least $j$ of the sizes $|A\cap X_i|$ exceed $m+1-j$, but only the $j-1$
classes $X_i$ with $i>m+1-j$ are large enough. Conversely, given $\lambda$ inside the staircase, place
$\lambda_j$ points in the class $X_{m+1-j}$, which has $m+1-j\ge\lambda_j$ points.
\end{proof}

\begin{lemma}[Hereditary counting]\label{lem:hered}
If $Y,Y'$ are $(k+1)$-subsets of $X$ of the same type, then for every type $t$ the number of $k$-subsets of
$Y$ of type $t$ equals the number of $k$-subsets of $Y'$ of type $t$.
\end{lemma}

\begin{proof}
Equal multisets give a permutation $\sigma$ of $\{1,\dots,m\}$ with $|Y'\cap X_{\sigma(i)}|=|Y\cap X_i|$, and
then a bijection $f\colon Y\to Y'$ mapping $Y\cap X_i$ onto $Y'\cap X_{\sigma(i)}$ for each $i$. For $A\subseteq Y$
we have $|f(A)\cap X_{\sigma(i)}|=|A\cap X_i|$, so $\tau(f(A))=\tau(A)$; and $A\mapsto f(A)$ is a bijection
between the subsets of $Y$ and those of $Y'$.
\end{proof}

\begin{lemma}[Up-map]\label{lem:up}
Let $1\le k$, $2k<N$, and for $f\colon\binom Xk\to\mathbb R$ put $(Uf)(Y)=\sum_{A\subset Y,|A|=k}f(A)$ on
$(k+1)$-sets, $(Df)(C)=\sum_{A\supset C,|A|=k}f(A)$ on $(k-1)$-sets. Then
\[
  \sum_{|Y|=k+1}(Uf)(Y)^2=\sum_{|C|=k-1}(Df)(C)^2+(N-2k)\sum_{|A|=k}f(A)^2 ,
\]
so $U$ is injective.
\end{lemma}

\begin{proof}
Expanding both squares, the coefficient of $f(A)f(B)$ on the left is the number of $(k+1)$-sets containing
$A\cup B$, and on the right the number of $(k-1)$-sets inside $A\cap B$ plus $(N-2k)[A=B]$. For $A=B$ these are
$N-k$ and $k+(N-2k)$. For $|A\cap B|=k-1$ both are $1$; otherwise both are $0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tail}]
Let $T_k$ be the set of types of $k$-subsets. Choose a representative $Y_{t'}$ for each $t'\in T_{k+1}$, and
let $M$ be the $T_{k+1}\times T_k$ matrix with entries $M_{t',t}=\#\{A\subset Y_{t'}:|A|=k,\tau(A)=t\}$. If
$Mg=0$, the function $f(A)=g(\tau(A))$ satisfies $(Uf)(Y)=\sum_t g(t)M_{\tau(Y),t}=0$ for every $(k+1)$-set
$Y$, by Lemma~\ref{lem:hered}. Lemma~\ref{lem:up} gives $f=0$, hence $g=0$. So $M$ has full column rank and
$|T_k|\le|T_{k+1}|$; Lemma~\ref{lem:types} translates this into partitions. The last statement is the
complement $a_n(k)=b_n(N-k)$.
\end{proof}

Every step of this section is formalised (Appendix~\ref{app:lean}, files \texttt{Boolean}, \texttt{Pouzet},
\texttt{StairTypes}); the bijection between area words and Dyck paths and the complement bijection are cited.

\section{Proof of Theorem~\ref{thm:main} and what remains}\label{sec:assembly}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
(The order-theoretic step is formalised in \texttt{Assembly}: a positive sequence on $[0,N]$ that increases
strictly on $[0,A]$, is log-concave on $[A,B_2]$, decreases strictly on $[B,D]$ and does not increase on $[D,N]$
is unimodal, for integers $A\le B\le B_2\le N$ with $B+1\le D$.) Fix the constants in the order in which they are produced. Theorem~\ref{thm:large} gives $\beta>0$ and $n_1$
such that $b_n(j+1)<b_n(j)$ for all integers $\beta n^{3/2}\le j\le N/2$ when $n\ge n_1$. Theorem~\ref{thm:moderate}
gives $M$ and $\alpha_0>0$ such that $b_n(j+1)>b_n(j)$ for all integers $Mn\le j\le\alpha_0n^{3/2}$, for every $n$;
put $\alpha:=\min(\alpha_0,\beta)$, for which this still holds. Theorem~\ref{thm:linear} with this $M$ gives
$b_n(j+1)>b_n(j)$ for all integers $n/3\le j\le Mn$ when $n\ge n_3$, and Proposition~\ref{prop:v15} gives it for
$j<n/3$ (there $2j+2<n$ once $n\ge6$). Theorem~\ref{thm:bulk}, applied with $\alpha$ and $2\beta$ (note $\alpha<2\beta$),
gives $b_n(j)^2>b_n(j-1)b_n(j+1)$ for all integers $\alpha n^{3/2}\le j\le2\beta n^{3/2}$ when $n\ge n_4$.
Theorem~\ref{thm:tail} gives $b_n(j)\ge b_n(j+1)$ for $N/2\le j<N$, for every $n$. Put
${A=\lfloor\alpha n^{3/2}\rfloor}$, ${B=\lceil\beta n^{3/2}\rceil}$, ${B_2=\lfloor2\beta n^{3/2}\rfloor}$ and
${D=\lfloor N/2\rfloor+1}$. As $N=\binom n2$, there is $n_5$ such that $\beta n^{3/2}\ge1$, $2\beta n^{3/2}\le N$ and
$\beta n^{3/2}+1\le\lfloor N/2\rfloor$ for $n\ge n_5$; then $A\le B\le B_2\le N$ (using $\alpha\le\beta$ and
$\lceil x\rceil\le\lfloor2x\rfloor$ for $x\ge1$) and $B+1\le D$. For $n\ge n_0:=\max(n_1,n_3,n_4,n_5,6)$, $b_n$ is
positive on $[0,N]$ (Lemma~\ref{lem:positive}), strictly increasing on $[0,A]$, log-concave on $[A,B_2]$, strictly
decreasing on $[B,D]$ and non-increasing on $[D,N]$, so $b_n$ is unimodal.
\end{proof}

\subsection*{What remains}
The conjecture is open for $400<n<n_0$. Exact rows for $n\le400$ were computed (exact integer arithmetic,
row sums equal to $C_n$) and every row is unimodal. The rows were computed twice, by an area-word transfer and,
independently, by the first-return recurrence $B_{n+1}(q)=\sum_kq^kB_k(q)B_{n-k}(q)$; both find every
row unimodal, with the same mode for every $n\le400$ (ancillary files). The
proofs give no effective bound for the threshold $n_0$: the bulk theorem rests on weak convergence
without a rate \cite{Takacs1991}, and Theorems~\ref{thm:linear} and~\ref{thm:moderate} use compactness.
Where constants are explicit they are far too large: the characteristic-function bound of
Theorem~\ref{thm:cf} is proved with $c=2^{-805306718}$, while the exact rows suggest
$|\mathbb E e^{i\theta J}|\le 1.52\,e^{-0.3n|\theta|^{2/3}}$. An effective proof would need a quantitative
version of each of these steps.

\appendix
\section{Formal verification}\label{app:lean}
The following statements are proved in Lean~4 (v4.34.0) with Mathlib, with no \texttt{sorry}, no added axioms and
no \texttt{native\_decide}. Each file has a mutation suite: stated results are replaced by stronger false
claims, and each such mutant is checked to fail. The Lean project, the mutation suites, the verification programs
and the source of this paper are in the folder \texttt{q-catalan-eventual-unimodality} of
\url{https://github.com/jvvk/mathematics} (tag \texttt{q-catalan-eventual-unimodality-v1}). The archived copy is
\href{https://doi.org/10.5281/zenodo.24626604}{doi:10.5281/zenodo.24626604}.

\begin{center}\small
\begin{tabular}{p{3.2cm}p{9.3cm}}
file & content \\ \hline
\texttt{V15} & Proposition~\ref{prop:v15}, on area words \\
\texttt{Boolean} & the norm identity of Lemma~\ref{lem:up} and injectivity of $U$ \\
\texttt{Pouzet} & type monotonicity under hereditary counting \\
\texttt{StairTypes} & Lemmas~\ref{lem:types},~\ref{lem:hered} and Theorem~\ref{thm:tail} \\
\texttt{ProductLaw} & \eqref{eq:area-W}, \eqref{eq:product}, \eqref{eq:ratio} \\
\texttt{Reflection} & reflection count in a strip; Dyck count; exact height tail \\
\texttt{Binomial}, \texttt{TailBound} & $\mathbb P(M\ge h)\le 18432\,e^{-h^2/(8n)}$ \\
\texttt{ExpMoment} & $\mathbb E e^{tM}\le(1+C)e^{4nt^2}$ from a sub-Gaussian tail \\
\texttt{ThreeLines} & the three-lines transfer, abstract form \\
\texttt{Fourier} & Fourier inversion on $\mathbb Z$ and the adjacent-difference bound \eqref{eq:fourier-diff} \\
\texttt{StepIneq} & the one-step supermartingale bound in Lemma~\ref{lem:violations} \\
\texttt{BinomBounds}, \texttt{BridgeReflection}, \texttt{TwoBarrier} & the binomial and bridge estimates of Section~\ref{sec:cf} \\
\texttt{Swap}, \texttt{ListSwap} & Lemma~\ref{lem:swap} \\
\texttt{QChain}, \texttt{QJump}, \texttt{QCompare} & Lemma~\ref{lem:Q} \\
\texttt{ChunkTube}, \texttt{Tube} & Proposition~\ref{prop:tube} \\
\texttt{Useful} & Lemma~\ref{lem:useful} and its constants \\
\texttt{BlockProd} & the conditioning on block heights in the proof of Theorem~\ref{thm:cf} \\
\texttt{Nice} & Lemma~\ref{lem:nice} \\
\texttt{SmallFreq}, \texttt{LargeFreq}, \texttt{CFBound} & the two frequency ranges and Theorem~\ref{thm:cf} \\
\texttt{TiltedCF} & Lemma~\ref{lem:threelines}: Theorem~\ref{thm:cf} fed into the three-lines transfer \\
\texttt{Positive} & Lemma~\ref{lem:positive}, on Dyck words \\
\texttt{JacobiPath} & Lemma~\ref{lem:jacobi}(b), for the truncation of $K_w$ to heights $\le H$, $H\ge2n$ \\
\texttt{Reversal} & Lemma~\ref{lem:reversal} and \eqref{eq:dyck-split} \\
\texttt{Saddle} & Lemma~\ref{lem:saddle} \\
\texttt{Survival}, \texttt{SurvivalB} & Lemma~\ref{lem:survival}, with the finite-horizon bound
$\mathbb P(S_k\ge0,\,k\le K)\ge1-e^{-a}$ in place of the identity for the infinite walk, which is not formalised \\
\texttt{Concentration} & Lemma~\ref{lem:concentration} \\
\texttt{HighFreq} & Lemma~\ref{lem:height} for the uniform Dyck law ($\mathbb Ee^{tM}$, $J\le nM$,
$\mathbb Ee^{\sigma J}$) and Corollary~\ref{cor:highfreq} \\
\texttt{Violations} & Lemma~\ref{lem:violations}, with Harris's inequality \\
\texttt{Assembly} & the order-theoretic step of the proof of Theorem~\ref{thm:main}, for integer endpoints
$A\le B\le B_2\le N$, $B+1\le D$ \\
\end{tabular}
\end{center}
In the Lean proofs of Lemmas~\ref{lem:survival} and~\ref{lem:violations}, optional stopping and Doob's
inequality are replaced by the corresponding finite statements (a walk whose steps satisfy
$pe^{-u}+(1-p)e^u\le\rho$, $\rho\ge1$, reaches $-1$ from height $x$ within $m$ steps with probability at most
$e^{-u(x+1)}\rho^m$), proved by induction on the first step; Hoeffding's lemma is used in Mathlib's
measure-theoretic form. Not formalised: Lemma~\ref{lem:smoothing}, Theorem~\ref{thm:large}, the identity for the infinite walk in
Lemma~\ref{lem:survival}(a), and the
analytic core (Theorems~\ref{thm:linear}, \ref{thm:airy}, \ref{thm:moderate} and~\ref{thm:bulk}). Cited rather than formalised: the bijections
between area words, Dyck paths and staircase partitions; Takács's weak convergence, the log-concavity of the Airy
area density \cite{BaslingkerKrishnapurMadiman2024}, spectral perturbation theory \cite{Kato}.

\section*{Acknowledgements and use of AI}
This work was carried out with AI systems, which originated much of the mathematics; we record exactly which.
OpenAI Codex (CLI 0.163.0) produced the proofs of Proposition~\ref{prop:v15}, Theorems~\ref{thm:linear},
\ref{thm:airy}, \ref{thm:moderate}, the elementary tube estimate used in Section~\ref{sec:cf}, an earlier
large-area theorem superseded by Theorem~\ref{thm:large}, and the exact rows for $n\le400$; it found and
repaired a false inequality in the first version of the proof of Theorem~\ref{thm:cf}, it line-checked
Theorems~\ref{thm:linear}, \ref{thm:airy}, \ref{thm:tail}, \ref{thm:bulk} and~\ref{thm:large}, and it refereed the
paper. Claude Fable~5.2 (Anthropic) produced
Theorems~\ref{thm:cf} and~\ref{thm:bulk} and the proof of Theorem~\ref{thm:large}. Claude Opus~5.5 (Anthropic)
led the work, proved Theorem~\ref{thm:tail} along the lines of \cite{PouzetRosenberg1986}, checked every proof
(Theorems~\ref{thm:linear} and~\ref{thm:airy} in separate cold line-checks), wrote the Lean formalisation, and
drafted this paper. The author is responsible for the content of this preprint, which has not yet been
independently reviewed.

\bibliographystyle{amsplain}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}